\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{xcolor,booktabs,enumitem}
\usepackage[pdfdisplaydoctitle]{hyperref}
\hypersetup{bookmarksdepth=2,colorlinks=true,linkcolor={red!45!black},citecolor={blue!45!black},
 urlcolor={blue!75!black},pdfauthor={Jiarui Fei},pdftitle={Current representations of quivers and geometric fusion}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{example}[thm]{Example}
\newtheorem{question}[thm]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks
\setlist[enumerate]{label=\textup{(\roman*)},topsep=4pt,itemsep=2pt}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathsf A}
\newcommand{\Rep}{\mathcal R_B}
\newcommand{\VV}{\mathcal V}
\newcommand{\eps}{\epsilon}
\newcommand{\tr}{\mathsf t}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\alt}{\operatorname{Alt}}
\newcommand{\opp}{\mathrm{op}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\art}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\title[Current representations and geometric fusion]{Current representations of quivers\\ and geometric fusion}
\author{Jiarui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
We construct a monoidal category of graded representations for each finite quiver without loops or oriented two-cycles. The raising and lowering operators act through the spherical cohomological Hall algebra and its opposite. Current relations couple the two actions. Specializing the images of pushforwards from varieties of ordered flags in framed quiver representations gives a biexact product, which we call fusion. If one of two simple objects has simple square, their product in either order has simple head and simple socle. We determine all homogeneous morphisms between the two products. The proof compares the filtrations associated with the two ways of grouping three factors and applies even in the absence of duals. For each integral weight we construct a simple representation using the image of compactly supported cohomology in ordinary cohomology. Up to degree shifts and charge translations, the finite-dimensional members of this family are precisely the simple objects of the category. The category is rigid if and only if the elementary sources are finite dimensional. We describe self-extensions of simples by deforming a contravariant form. For one vertex we compute the dimensions of all graded extension groups between simples and prove that each block is strictly wild.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section*{Introduction}

We construct a monoidal product on \emph{current representations} of a quiver by specializing the images of flag pushforwards in equivariant cohomology. We call this product \emph{fusion}. The order in which the framing lines enter a flag determines the order of the factors. Even for the quiver with one vertex and no arrows, the two orders can give nonsplit extensions in opposite directions.

Let $Q$ be a finite quiver on $n$ vertices without loops or oriented two-cycles. We consider representations of $Q$ generated by their framing. The quotient by a one-dimensional subrepresentation at vertex $i$ is generated by the same framing. Forgetting the subrepresentation and taking the quotient define a correspondence between the moduli spaces for dimension vectors $d+e_i$ and $d$, where $e_i$ is the $i$-th standard basis vector. Inserting powers of the first Chern class of the line gives families of raising and lowering operators on cohomology.

Write $B_{ij}$ for the number of arrows $i\to j$ minus the number $j\to i$. In Definition~\ref{def:cat} we associate to $B=(B_{ij})$ the category $\Rep$ of finite-dimensional current representations over $\CC$. For each $g\in\ZZ^n$, the weight-$g$ space of a representation carries two gradings, a \emph{charge} $d\in\ZZ^n$ extending the dimension vector and a degree $s\in\ZZ$ coming from cohomology. The raising operators act through the spherical cohomological Hall algebra of $Q$ with zero potential, and the lowering operators act through its opposite. The mixed commutators are determined by $g+Bd$ and by commuting operators $H_{i,r}$ that represent the power sums of the tautological Chern roots.

\subsection*{Order and specialization}
Theorem~\ref{main} makes $\Rep$ a monoidal category with fusion exact in each variable. The example of a single vertex illustrates why we take the image of the flag pushforward before specializing the framing parameters. Take an arrow from a framing line to the vertex and an arrow from the vertex to a second framing line. Write $u,v$ for the equivariant parameters of the source and sink frames, respectively. In dimension one we normalize the incoming map to one. If the source frame precedes the sink frame, the flag condition forces the outgoing map to vanish. The resulting image in equivariant cohomology is the ideal $(u-v)$ in $S=\CC[u,v]$. The opposite order gives all of $S$. The fiber
\[ (u-v)S\big/(u,v)(u-v)S \]
is a line, although its map to $S/(u,v)$ is zero. When the source comes first, the raising operator sends the generator in dimension zero to the class of $u-v$, and the lowering operator vanishes. When the sink comes first, only the lowering operator survives. Section~\ref{sec:rc-examples} computes both actions.

For an ordered list of frames, we specialize the submodule spanned by the flag pushforwards (Definition~\ref{image}). When the parameters of two groups of frames are separated, normalized restriction to direct sums identifies this submodule with the tensor product of the corresponding submodules for the two groups. The filtration by total charge of the first group extends across the diagonal where the parameters coincide. In the special fiber its associated graded gives an upper bound on the dimension of an intersection of subspaces. Semicontinuity gives the same number as a lower bound. This equality (Theorem~\ref{intersection}) lets us extend fusion to arbitrary subquotients and their intertwiners, including maps that exist only after specialization. In Section~\ref{all} we prove that these subquotients exhaust $\Rep$. A companion paper uses the functoriality of the specialized product to transport current representations and their extensions under quiver mutation.

\subsection*{Simple representations}
For a fixed weight $g$, we construct a simple representation $S_g$ generated by a vector of charge and degree zero, its \emph{vacuum}. Each charge space is finite dimensional, though the sum of their dimensions can be infinite. Up to translation of charge and shift of degree, the simple objects of $\Rep$ are exactly the finite-dimensional $S_g$ (Theorem~\ref{prop:current-simple}).

Choose $a,b\in\N^n$ with $a-b=g$, where $0\in\N$. Let $X_{a,b}(d)$ parametrize representations of dimension $d$ generated by a framing line, with $b_i$ arrows from the line to $i$ and $a_i$ arrows back. Theorem~\ref{prop:current-thom} identifies the charge-$d$ space of $S_g$ with
\[ \im\bigl(H_c^*(X_{a,b}(d))\longrightarrow H^*(X_{a,b}(d))\bigr), \]
where we subtract the complex dimension of $X_{a,b}(d)$ from the cohomological degree. If the variety is empty, the charge space is zero. In particular this graded image depends only on $a-b$ and $d$.

For acyclic $Q$, let $M_a$ and $M_b$ be the sums of the vertex projectives with multiplicities $a_i$ and $b_i$. Theorem~\ref{thm:rc-acyclic} identifies the charges of $S_g$ with the dimension vectors of quotients of the cokernel of a general map $M_a\to M_b$. For arbitrary $Q$ we compute the charge spaces recursively using a contravariant form (Proposition~\ref{prop:rc-recursion}). The recursion stops at the first empty level, if one exists. Example~\ref{ex:rc-cycles} compares two directed triangles, one with a single arrow on each side and the other with four parallel arrows on each side. In the first case every $S_g$ is finite dimensional. In the second a single arrow from the framing line gives an infinite-dimensional simple. Question~\ref{q:rc-decision} asks whether one can decide finite dimensionality for arbitrary $B$ and $g$.

\subsection*{Duality and intertwiners}
We call $P_{e_i}=S_{-e_i}$ the \emph{elementary source} at $i$. A category in which every object has left and right duals is called \emph{rigid}. By Theorem~\ref{thm:rc-rigid}, $\Rep$ is rigid if and only if the $n$ elementary sources for $Q$ are finite dimensional. Under this hypothesis $\Rep$ has no nonzero projective or injective objects by Theorem~\ref{thm:rc-projectives}.

The two duals of the \emph{elementary sink} $L(e_i)=S_{e_i}$ involve sources for opposite quivers. It suffices to test one orientation because simultaneous finiteness of the elementary sources is invariant under reversal of all arrows. To prove this symmetry, we use the greatest charge $p(g)$ in the support of a finite-dimensional $S_g$, taken in the componentwise order. Reversing the quiver and translating the new least charge to zero changes the weight to $g+Bp(g)$. When all elementary sources are finite dimensional, this map is defined on the whole lattice and is injective. We prove subadditivity of $p$ by comparing the extremal constituents of a product (Theorem~\ref{thm:rc-character}). This makes the change of weight Lipschitz. We extend the map to real weights by interpolation and use topological degree to prove surjectivity on the lattice (Theorem~\ref{thm:rc-opposite}).

The \emph{head} of an object is its largest semisimple quotient and its \emph{socle} its largest semisimple subobject. A simple $M$ is \emph{real} if its square is simple. For such an $M$ and any simple $N$, Theorem~\ref{thm:rc-head} identifies the head of $MN$ with the socle of $NM$ up to a grading shift, and both are simple. The same holds with the factors interchanged. We construct rational intertwiners satisfying the Yang--Baxter equation. Every nonzero homogeneous intertwiner $MN\to NM$ is a scalar multiple of the leading Laurent coefficient of the rational intertwiner along the diagonal. In particular $MN$ is simple if and only if reversing the order of the factors changes the product by at most a grading shift (Corollary~\ref{cor:rc-defect}).

The essential step concerns three simple factors $U,V,W$. If $T$ is a nonzero subobject of $VW$ and $X$ a subobject of $UV$, then
\[ UT\subseteq XW\quad\Longrightarrow\quad X=UV . \]
We compare the filtrations obtained by cutting the ordered product after $U$ and after $UV$. At the extreme charges, this comparison shows that $X$ contains a generator of $UV$. The argument works even in the absence of duals. For example, the elementary sinks of the four-arrow triangle are real but admit neither left nor right duals (Corollary~\ref{cor:rc-examples} and Example~\ref{ex:rc-nonrigid}).

\subsection*{Power sums and extensions}
Theorem~\ref{thm:rc-pbw} gives a triangular decomposition of the current algebra with a polynomial algebra on the $H_{i,r}$ between its two Hall algebras. Each Hall algebra acts faithfully on the direct sum of all source representations (Corollary~\ref{cor:rc-geometric-halves}). When $B$ is singular, the mixed commutators do not determine all the power sums. For the one-vertex quiver at weight and charge zero, the first power sum can map a line in degree zero isomorphically onto a line in degree two while all other operators vanish. This nonsplit extension has the same mixed commutators as the direct sum.

Let $\mathbf1$ be the monoidal unit and let $q$ shift degree up by one. For every positive integer $r$ we have
\[ \operatorname{Ext}^1_{\Rep}(\mathbf1,q^{2r}\mathbf1)\simeq\ker(B:\CC^n\to\CC^n) . \]
For $S_g$ finite dimensional the same formula holds with $S_g$ in place of $\mathbf1$ whenever $r>\max_i|g_i|$ (Theorem~\ref{thm:rc-self}). At smaller shifts a deformation of the framing polynomial gives the remaining classes for a source. When $B$ is nonsingular, their total dimension for $P_b$ is $\sum_i b_i$ (Corollary~\ref{cor:rc-selfdims}). For mixed weights we obtain linear equations from the contravariant form (Proposition~\ref{prop:rc-tangent} and Example~\ref{ex:rc-mixed}).

For one vertex we use the action of a finite-dimensional Clifford algebra to compute the dimensions of all graded Ext groups between simple objects (Theorem~\ref{thm:rc-rank-ext}). At each weight there are two blocks. Each admits a fully faithful exact embedding of the category of finite-dimensional vector spaces equipped with two arbitrary endomorphisms (Propositions~\ref{prop:rc-rank-blocks} and~\ref{prop:rc-rank-wild}). For every nonempty quiver such an embedding exists already in a subcategory supported at one charge (Corollary~\ref{cor:rc-wild}). Question~\ref{q:rc-blocks} asks for a description of the blocks and their extension groups in higher rank.

\subsection*{Related work}
We use the cohomological Hall product of Kontsevich and Soibelman \cite{KS} and the description of framed Hall modules due to Franzen \cite{Fr} and Franzen and Mozgovoy \cite{FM}. Gaiotto, Grygoryev and Li \cite[Section~1.2]{GGL} ask whether representations of a double of a cohomological Hall algebra could describe ordered products of line defects. They conjecture an interchange of Hall bimodules after inverting the separation parameter and treat the one-vertex case in \cite[(8.3) and Section~8.1]{GGL}. Proposition~\ref{prop:rc-interchange} constructs such an interchange for arbitrary objects of $\Rep$. We do not assume an equivalence with a category of line defects.

The mixed relations have the form of shifted quiver Yangian relations \cite{GLY}. In Section~\ref{sec:rc-algebra} we give the sign change that identifies the positive half with Xing's restricted positive half at zero arrow weights \cite{Xing}.

For Theorem~\ref{thm:rc-head} we follow the argument of Kang, Kashiwara, Kim and Oh for quiver Hecke modules \cite[Lemma~3.1 and Theorem~3.2]{KKKO}. Cautis and Williams formulate the relevant condition on subobjects as \emph{separability of triple products} and deduce analogous results for renormalized intertwiners \cite[Definition~4.8 and Propositions~4.12, 4.14]{CW}. We prove the case of three simple factors directly from the two filtrations of fusion.

\section{The current category}\label{sec:rc-def}

We work over $\CC$ and take $\N=\{0,1,\ldots\}$. Let $Q$ be a quiver on $1,\ldots,n$, where $n\ge1$, without loops or oriented two-cycles. Let $P_{ij}$ count the arrows from $i$ to $j$, and write $P=(P_{ij})$ and $B=P-P^{\tr}$. Write $e_i$ for the $i$-th standard basis vector. For $d,e\in\ZZ^n$ we use
\[ h(d,e)=d^{\tr}Pe,\qquad |d|=\sum_i d_i,\qquad \eps_i(d)=(-1)^{d_i+h(d,e_i)} . \]
In particular $|d|$ is a signed sum when $d$ has negative entries. Inequalities between vectors are componentwise unless indicated otherwise.

\subsection*{The spherical Hall algebra}

We use the spherical cohomological Hall algebra $\HH=\bigoplus_{d\in\N^n}\HH_d$ of $Q$ with zero potential, with the subrepresentation first in the Hall product. We specify the relations by a polynomial realization. A \emph{color} is a vertex. In dimension $d$ take $d_i$ variables $x_{i,1},\ldots,x_{i,d_i}$ of color $i$ and consider polynomials alternating in each color separately. For two such polynomials $f(X)$ and $g(Y)$, let $X_i$ and $Y_i$ be the respective lists of variables of color $i$. To multiply $f$ and $g$, we sum the following polynomial over all shuffles of $X_i$ and $Y_i$ in each color, weighting each term by the product of the shuffle signs.
\[ f(X)g(Y)\prod_{i,j}\prod_{x\in X_i,\ y\in Y_j}(x-y)^{P_{ij}} . \]
A shuffle preserves the orders within each of the two lists. The algebra $\HH$ is the subalgebra generated by the unit and the elements $u_{i,k}=x_{i,1}^k$ in dimension $e_i$, $k\ge0$. We call $u_{i,k}$ a \emph{mode} of color $i$ and index $k$. The product above follows from \cite[Theorem~2]{KS} by sending a symmetric class $f(x)$ to $\prod_i\prod_{r<s}(x_{i,r}-x_{i,s})f(-x)$. Thus $u_{i,k}$ corresponds to $(-c_1)^k$, with $c_1$ the first Chern class of the universal line.

\subsection*{The current relations}

Fix a \emph{weight} $g\in\ZZ^n$. Let $M=\bigoplus_{d,s}M_{d,s}$ be a finite-dimensional vector space graded by \emph{charge} $d\in\ZZ^n$ and \emph{degree} $s\in\ZZ$. Write $M_d=\bigoplus_s M_{d,s}$. For $1\le i\le n$ and $r\ge1$ let $H_{i,r}$ be mutually commuting operators of charge zero and degree $2r$, called the \emph{power sums}. For $k\ge0$ the \emph{raising} and \emph{lowering} operators
\[ E_{i,k}:M_d\longrightarrow M_{d+e_i},\qquad F_{i,k}:M_{d+e_i}\longrightarrow M_d \]
both have degree $2k+1+g_i+(Bd)_i$. Thus we use the lower of the two charges to compute the degree in either direction.

By a \emph{current} we mean a formal Laurent series at infinity with coefficients in $\operatorname{End}(M)$. The raising and lowering currents at vertex $i$ are
\[ \mathsf E_i(z)=\sum_{k\ge0} E_{i,k}z^{-k-1},\qquad \mathsf F_i(z)=\sum_{k\ge0} F_{i,k}z^{-k-1}. \]
The coefficients $E_{i,k}$ and $F_{i,k}$ are their modes. The power sums define a third current
\begin{equation}\label{R}
 R_i(z)|_{M_d}=\eps_i(d)z^{g_i+(Bd)_i}
 \exp\left(-\sum_{j=1}^n\sum_{r\ge1}\frac{B_{ij}H_{j,r}}{rz^r}\right).
\end{equation}
We write $[z^m]$ for coefficient extraction. The coefficients of the negative powers of $z$ in $R_i(z)$ determine the commutators between the lowering and raising modes at $i$.

\begin{defn}\label{def:cat}
A \emph{current representation} of weight $g$ consists of $M$ and the operators above, subject to the following conditions. The assignments $u_{i,k}\mapsto E_{i,k}$ and $u_{i,k}\mapsto F_{i,k}$ define actions of $\HH$ and its opposite algebra $\HH^{\opp}$, respectively. They satisfy the ordinary commutator relations
\begin{equation}\label{mixed}
\begin{aligned}
 [H_{i,r},E_{j,k}]&=\delta_{ij}E_{j,k+r},&
 [H_{i,r},F_{j,k}]&=-\delta_{ij}F_{j,k+r},\\
 [F_{i,l},E_{j,k}]&=\delta_{ij}[z^{-k-l-1}]R_i(z).
\end{aligned}
\end{equation}
Here $k,l\ge0$, $r\ge1$ and $\delta_{ij}$ is the Kronecker delta. An object of $\Rep$ is a finite direct sum of current representations of possibly different weights. Morphisms in $\Rep$ preserve weight, charge and degree and commute with all operators. The shift $q$ raises degree by one, so $(qM)_{d,s}=M_{d,s-1}$.
\end{defn}

We call a product of raising operators a \emph{raising word} and define a \emph{lowering word} similarly. To check homogeneity, consider the raising word $E_{i_1,k_1}\cdots E_{i_m,k_m}$. It has charge $\alpha=\sum_a e_{i_a}$ and polynomial degree $L=\sum_a k_a+\sum_{a<b}P_{i_ai_b}$ in alternating coordinates. Acting on $M_d$, it has degree
\[ 2L+|\alpha|+(g+Bd)\cdot\alpha-h(\alpha,\alpha), \]
since the pair $a<b$ contributes $B_{i_ai_b}$ to the sum of the operator degrees. Thus every Hall relation splits into homogeneous relations. If we reverse a word and interchange raising and lowering operators, the degree along the reversed path is unchanged. In the second line of \eqref{mixed} the two composite maps have equal degrees by skew-symmetry. For $i=j$ this degree is $2(k+l+1+g_i+(Bd)_i)$, as required by \eqref{R}.

The category $\Rep$ is abelian, with kernels and cokernels computed in each graded space. The \emph{graded transpose} $M^\dagger$ has the same weight as $M$ and graded spaces $(M^\dagger)_{d,s}=(M_{d,-s})^*$. Its operators $E,F,H$ are $F^{\tr},E^{\tr},H^{\tr}$, respectively. Transposition reverses products, and interchanging $E$ and $F$ restores \eqref{mixed}.

We also use \emph{auxiliary representations}, allowing infinite total dimension provided each charge space is finite dimensional and all charges lie in a translate of $\N^n$. We take the transpose separately in each charge. For a fixed total charge only finitely many decompositions into charges of two such representations can contribute to a tensor product.

\subsection*{Fusion}

\begin{thm}[Geometric fusion]\label{main}
Ordered framing flags define a graded biexact monoidal product $M\diamond N$ on $\Rep$. Its unit $\mathbf1$ is the line of weight, charge and degree zero, with all operators zero. There is a natural isomorphism $(M\diamond N)^\dagger\simeq N^\dagger\diamond M^\dagger$.

If $M,N$ have weights $g,g'$, respectively, then $M\diamond N$ has weight $g+g'$. In each charge $c$ it has a natural finite filtration of graded vector spaces with associated graded
\[ \bigoplus_{d+e=c} q^{\omega((g,d),(g',e))} M_d\otimes N_e , \]
where the summands are grouped by $|d|$ and the skew form $\omega$ is given by
\begin{equation}\label{shift}
 \omega((g,d),(g',e))=d^{\tr}Be+g'\cdot d-g\cdot e .
\end{equation}
\end{thm}

We call this product \emph{fusion} and usually write $MN$ for $M\diamond N$. The tensor symbol $\otimes$ denotes the ordinary tensor product of vector spaces unless a base ring or a product of morphisms is specified.

The proof occupies Sections~\ref{geom}--\ref{all}. We first construct the representations associated with lists of framing lines. A single source gives a cyclic Hall module (Section~\ref{one}). Restriction to direct sums gives a basis for an ordered list and the filtration in the theorem (Section~\ref{cut}). Reversing the list gives the graded transpose (Section~\ref{duality}). We then extend fusion to subquotients, construct the associator and prove that every object of $\Rep$ is a subquotient of a finite direct sum of shifted word representations (Sections~\ref{descent} and~\ref{all}).

\section{Ordered flags and Hecke operators}\label{geom}

A \emph{word} $W$ is a finite ordered list of one-dimensional framing spaces, called \emph{frames}. We add one vertex for each frame, keeping the vertices of $Q$ as the \emph{original vertices}. A letter $P_b$ is a \emph{source} with $b_i$ arrows from its frame to $i$, and a letter $L(a)$ is a \emph{sink} with $a_i$ arrows from $i$ to its frame. Here $a,b\in\N^n$. At position $t$ write $a^t,b^t$ for the two multiplicity vectors, one of which is zero. For the whole word write $a=\sum_t a^t$, $b=\sum_t b^t$ and $g=a-b$.

Let $T$ be the torus scaling the frames independently. Its equivariant coefficient ring is $S=H_T^*(\mathrm{pt})=\CC[\xi_t:t\in W]$, where $\xi_t$ is the first Chern class of the line at position $t$ and has degree two. We use the framing polynomials
\[ A_{W,i}(z)=\prod_t(z-\xi_t)^{a_i^t},\qquad B_{W,i}(z)=\prod_t(z-\xi_t)^{b_i^t}. \]

For $d\in\N^n$, let $X_W(d)$ be the moduli space of framed representations of dimension $d$ at the original vertices, up to changes of basis at those vertices. We require \emph{generation} by the sources. This means that the images of paths starting at source frames span each original vertex space. Maps into sink frames are arbitrary. They make $X_W(d)$ the total space of a vector bundle over the noncommutative Hilbert scheme of generated representations \cite[Section~2]{FM}. Where a fixed list of paths gives bases at the vertices, choosing these bases defines a section of the quotient map. The action is free, so $X_W(d)$, when nonempty, is smooth of complex dimension
\[ D_W(d)=h(d,d)+(a+b)\cdot d-\sum_i d_i^2 . \]
We write $\VV_i$ for the tautological bundle with fiber the space at $i$. All cohomology has complex coefficients. We use $H_T^*$ for equivariant cohomology, $H^*$ for ordinary cohomology and $H_c^*$ for cohomology with compact support. The \emph{corrected degree} on $X_W(d)$ is the cohomological degree minus $D_W(d)$.

\subsection*{The flag image}

An \emph{ordered flag} is an increasing complete flag in the direct sum of the spaces at all vertices. Each step is a direct sum of subspaces at the vertices, each arrow sends that step into the preceding step, and the frames occur in the order $W$. The one-dimensional successive quotients specify a list $\rho$ interleaving the frames with $d_i$ occurrences of each color $i$. Let $p_\rho$ denote the map forgetting a flag of this type. It is proper because the flag conditions are closed in a product of flag bundles. Before restriction to the generated locus and passage to the free quotient, the conditions on the matrix entries of the arrow maps for a fixed flag are independent linear equations. In particular the incidence variety is smooth when nonempty.

\begin{defn}\label{image}
The \emph{flag image} $\mathcal M_W(d)\subset H_T^*(X_W(d))$ is the $S$-submodule spanned by the pushforwards $p_{\rho *}(f)$, where $f$ is a polynomial in the first Chern classes of the flag quotients and the parameters. Write $\mathcal M_W=\bigoplus_d\mathcal M_W(d)$. Its fiber at the origin is the \emph{word representation}
\[ V_W=\mathcal M_W\otimes_S S/(\xi_t:t\in W). \]
The natural map from this fiber to ordinary cohomology can have a kernel, as we will see in Section~\ref{sec:rc-examples}.
\end{defn}

For the polynomial description we label the $d_i$ occurrences of color $i$ by $(i,1),\ldots,(i,d_i)$. Write $x_{i,u}$ for the corresponding Chern roots of $\VV_i$ and $x_t=\xi_t$ for a frame. For two labels $u,v$, write $u<_{\rho}v$ if the first occurs earlier in the flag. For each arrow from the vertex of $u$ to that of $v$, we draw an arrow $u\to v$. Define
\[ \Delta_d=\prod_i\prod_{r<s}(x_{i,s}-x_{i,r}),\qquad \Phi_\rho=\prod_{u\to v,\ u<_{\rho}v}(x_v-x_u). \]
Let $\alt$ denote the signed sum over permutations within each original color. The flag image is spanned by the evaluations of
\begin{equation}\label{flag}
 \frac{\alt(\Phi_\rho f)}{\Delta_d},\qquad f\in S[x_{i,u}] .
\end{equation}
Indeed the quotient of the bundle of arrow maps by the subbundle of maps strictly lowering the flag has a filtration whose successive quotients correspond to the matrix entries that must vanish. The given arrow maps define a regular section by the independence of the equations. The Euler class of this quotient bundle is $\Phi_\rho$. Successive projective bundle integrations alternate the numerator and divide by $\Delta_d$, up to an overall sign. In \eqref{flag} we evaluate the symmetric quotient on the actual Chern roots. In $\Delta_d$ we have reversed each difference in the Vandermonde product of Section~\ref{sec:rc-def}. This absorbs the sign from integration over the bundle of sublines in the raising formula below.

\subsection*{Adding and removing a line}
Fix $i$ and $d$. Let $Z$ parametrize a point of $X_W(d+e_i)$ together with a line $\ell$ at $i$ which all outgoing maps annihilate. Then $\ell$ is a subrepresentation, and the quotient is generated. Forgetting the line and taking the quotient by it define the maps $p$ and $\pi$, respectively, in the correspondence
\[ X_W(d)\ \xleftarrow{\ \pi\ }\ Z\ \xrightarrow{\ p\ }\ X_W(d+e_i). \]
The map $p$ is projective. To describe $\pi$, write $\CC_{\xi_t}$ for the equivariant line at the frame $t$. The incoming map at $i$ on $X_W(d)$ is surjective by generation. Denote its kernel by
\[ K_i=\ker\left(\bigoplus_t \CC_{\xi_t}^{\oplus b_i^t}\oplus\bigoplus_j\VV_j^{\oplus P_{ji}}\longrightarrow\VV_i\right). \]
We claim that $\pi$ is the bundle of quotient lines of $K_i$. Push out the incoming exact sequence along a quotient $K_i\twoheadrightarrow\ell$, and let the outgoing maps factor through the original space at $i$. Since $Q$ has no loops, this specifies all the modified arrow maps. The subrepresentation generated by the frames projects onto the original representation. If it were proper, it would be complementary to $\ell$, forcing the quotient map on $K_i$ to vanish. Conversely the incoming maps of any generated extension restrict to a surjection $K_i\to\ell$. These constructions are inverse in families. If $K_i$ has rank zero then $Z$ is empty.

Let $X_j$ be the list of roots of $\VV_j$ and $z=c_1(\ell)$ on $Z$. We let $H_{j,r}$ act by multiplication by $\sum_{x\in X_j}x^r$, and define
\begin{align*}
 E_{i,k}&=(-1)^{a_i+h(e_i,d)}p_*(z^k\pi^*(-)),\\
 F_{i,k}&=(-1)^{h(d,e_i)}\pi_*(z^k p^*(-)).
\end{align*}
Write $\kappa_i=b_i+h(d,e_i)-d_i$ for the rank of $K_i$. When $Z$ is nonempty, $\dim Z=D_W(d)+\kappa_i-1$. Before insertion of $z^k$ the two operators therefore have the same corrected degree, namely
\[ D_W(d+e_i)+D_W(d)-2\dim Z=1+g_i+(Bd)_i . \]
For the equivariant analogue of \eqref{R} we replace $z^{g_i}$ by $A_{W,i}(z)/B_{W,i}(z)$. Written in the Chern roots, the resulting series is
\begin{equation}\label{rootR}
 R_i^W(z)=\eps_i(d)\frac{A_{W,i}(z)}{B_{W,i}(z)}
                    \prod_j\prod_{x\in X_j}(z-x)^{B_{ij}} .
\end{equation}

\begin{lem}\label{operators}
The three families of operators preserve $\mathcal M_W$. They satisfy \eqref{mixed} with the series \eqref{rootR}, and the raising operators define an action of $\HH$.
\end{lem}
\begin{proof}
We perform all alternations and divisions by Vandermonde polynomials before evaluating on the tautological Chern roots. Write $w=\Delta_d f$ for the alternating numerator of a symmetric representative $f$.

\emph{Raising.} To compute $E_{i,k}$, insert a new root $z$ first in color $i$, multiply $w$ by
\[ z^k A_{W,i}(z)\prod_j\prod_{x\in X_j}(z-x)^{P_{ij}} \]
and sum over the possible positions of $z$ in its color with the corresponding permutation signs. To see this, extend $f$ to the bundle of sublines by evaluating on the quotient by the tautological line. By the same linear calculation as for flags, the restrictions of the outgoing maps to the line define a regular section. The Euler class of the corresponding bundle gives the factors in the formula after multiplication by $(-1)^{a_i+h(e_i,d)}$. The denominator $\prod_{x\in X_i}(x-z)$ from subline integration cancels against $\Delta_{d+e_i}/\Delta_d$ with $z$ in first position.

For a flag class the operation adds one step at the beginning of the flag. In a sequence of insertions the factors between new roots are precisely those of the Hall product. The factors between new and old roots depend only on the two lists. Thus we may first form the Hall polynomial on the inserted roots, multiply by their symmetric framing factor $\prod_{i,z} A_{W,i}(z)$, and then take the Hall product with the old numerator. This proves all the raising relations.

\emph{Lowering.} Now place $z$ last in its color. With $X=(X_j)_j$ denoting the remaining roots, the alternating numerator of $F_{i,k}$ applied to $w(X,z)$ is
\begin{equation}\label{delete}
 [z^{-k-1}]\frac{w(X,z)}
 {B_{W,i}(z)\prod_j\prod_{x\in X_j}(x-z)^{P_{ji}}}.
\end{equation}
For a bundle $A$ write $C_A(z)=\prod_x(z-x)$ for its monic Chern polynomial, with $x$ ranging over its roots. Integration on the bundle of quotient lines of $K_i$ sends a polynomial $p(z)$ to $[z^{-1}]p(z)/C_{K_i}(z)$. In the reciprocal of $C_{K_i}$, the numerator $\prod_{x\in X_i}(z-x)$ cancels the extra Vandermonde, and the sign of $F_{i,k}$ reverses the incoming differences. If $K_i$ has rank zero, the expansion for a symmetric representative contains no negative powers of $z$.

Fix the position assigned to $z$ in \eqref{flag}. All factors of $\Phi_\rho$ for the remaining order survive the deletion. The expansion of the reciprocal denominator in \eqref{delete} has coefficients symmetric in the remaining roots. All other factors involving $z$ are polynomial. Extracting the coefficient and alternating in the remaining roots therefore gives a flag class for the shorter order. Multiplication by power sums also preserves the flag image.

\emph{Commutators.} Inserting a root of color $i$ adds $z^r$ to its $r$-th power sum, and deleting it subtracts $z^r$. This gives the first line of \eqref{mixed}. In $F_{i,l}E_{j,k}$, every term deleting an old root occurs also in $E_{j,k}F_{i,l}$. Indeed the factor $(x-z)^{P_{ji}}$ from the new $j$-root $x$ cancels the extra denominator for the deleted $i$-root $z$ in \eqref{delete}. For $i=j$ the deleted old root is last, so insertion signs on the remaining positions are unchanged. Deleting the new root is possible only for equal colors. Moving it to the last position contributes $(-1)^{d_i}$, and reversing the incoming differences adds $(-1)^{h(d,e_i)}$. The remaining term is $[z^{-k-l-1}]R_i^W(z)$.
\end{proof}

We will deduce the opposite Hall relations for the lowering operators from the perfect pairing in Proposition~\ref{pairprop}.

\section{One source and the first frame}\label{one}

For a single source we use $P_b$ also for $V_{P_b}$, writing $P_b(d)$ for its charge-$d$ space. The class $1$ at charge zero is its \emph{vacuum}. The algebra endomorphism $\sigma_b$ of $\HH$ multiplies each polynomial by $\prod_{i,u}x_{i,u}^{b_i}$, so it sends $u_{i,k}$ to $u_{i,k+b_i}$. Over $\CC[\xi]$ we use $\sigma_{b,\xi}$, with multiplier $\prod_{i,u}(x_{i,u}-\xi)^{b_i}$. Write $\HH_+=\bigoplus_{d\ne0}\HH_d$. For a polynomial $f(z)=\sum_k f_kz^k$ we abbreviate $\sum_k f_k E_{i,k}$ to $E_i(f)$, and use the same convention for $F_i(f)$.

\begin{prop}[One source]\label{source}
In each charge $d$, the natural map identifies $P_b(d)$ with the image of compactly supported cohomology in $H^*(X_{P_b}(d))$. There is a perfect pairing in each charge, with $E_{i,k}$ adjoint to $F_{i,k}$ and $H_{i,r}$ self-adjoint. The vacuum generates $P_b$ as a left Hall module, with presentation
\begin{equation}\label{quotient}
 P_b\simeq \HH/\HH\sigma_b(\HH_+).
\end{equation}
The equivariant version is free over $\CC[\xi]$, with the same presentation using $\sigma_{b,\xi}$.
\end{prop}
\begin{proof}
\emph{The compactly supported image.} For one frame the torus scaling that frame acts trivially on the moduli space and shifts each tautological root by $\xi$. Translating the roots by $-\xi$ identifies the equivariant flag image with the ordinary flag image extended by scalars to $\CC[\xi]$. Thus the natural map from the special fiber to ordinary cohomology is injective. We may work at $\xi=0$.

Let $X=X_{P_b}(d)$. Assume $X\ne\varnothing$ for the geometric argument. Consider the separate $\CC^*$-action scaling every arrow simultaneously. The variety $X$ is smooth and quasi-projective. Every point has a limit at zero. To see this, choose a path basis adapted to the increasing filtration by path length, counting the frame as length zero. In this chart an arrow entry from a basis path of length $m$ to one of length $l$ scales with exponent $m+1-l$. This is nonnegative whenever the entry is nonzero, and the chosen paths remain a basis at the limit.

A limit at infinity forces sufficiently long paths to act by zero. Indeed the charts defined by path bases are invariant under scaling. In a chart containing the limit, a path of length $m$ from the frame has coordinates scaling with exponents $m-l$. For $m$ greater than every basis length all these coordinates must vanish. Generation gives the assertion for paths in $Q$.

Call such a representation \emph{nilpotent}. Conversely, in a nilpotent representation the filtration by the images of paths of length at least $l$ admits a refinement to a complete flag strictly lowered by the arrows. Generation forces the frame to occur last. For each order, the variety of pairs consisting of a generated representation and such a flag is empty or an iterated projective bundle over a point. In fact quotienting by the first line preserves generation. Conversely we can reconstruct the flag by adding lines in reverse order, starting at charge zero and using the projective bundles of quotient lines from Section~\ref{geom}. Thus the nilpotent locus is proper and stable under scaling, so all its points have limits at infinity. It contains the fixed locus. This proves that $X$ is \emph{semiprojective}, meaning that the fixed locus is proper and all limits at zero exist. Its \emph{core}, the locus admitting limits at infinity, is the nilpotent locus.

Restriction to the core induces an isomorphism in cohomology, and this cohomology is pure \cite[Theorem~1.3.1 and Corollary~1.3.2]{HRV}. The disjoint union of the smooth projective flag spaces maps properly and surjectively to the core. By \cite[Proposition~8.2.5]{Del}, the kernel of pullback in degree $k$ is the part of weight at most $k-1$, hence zero. Dualizing shows that proper pushforwards from the flag spaces span the ordinary homology of $X$. By the projective bundle formula, the first Chern classes of the successive line quotients generate the cohomology of each flag space. Under Poincar\'e duality the map from ordinary to Borel--Moore homology corresponds to $H_c^*(X)\to H^*(X)$. Its image is therefore exactly the flag image.

For two classes in the image, lift the first to compactly supported cohomology, take its cup product with the second, and integrate over $X$, multiplying by $(-1)^{h(d,d)}$. By Poincar\'e duality the kernel of $H_c^*(X)\to H^*(X)$ is exactly the radical of the resulting pairing on compactly supported classes. Hence the pairing descends to a perfect pairing between opposite corrected degrees. The projection formula for $p$ and $\pi$ proves adjointness. In fact $a=0$, and adding a line changes the pairing sign by $(-1)^{h(e_i,d)+h(d,e_i)}$, the ratio of the raising and lowering signs.

\emph{The kernel for the full Hall algebra.} Let $\mathcal L$ consist of the root indices in \eqref{flag} and a symbol $*$ for the frame. Write $R$ for the polynomial ring in the roots at the original vertices. For $S\subseteq\mathcal L$ let $R_S$ be the polynomial ring in the variables of $S$, with $x_*=0$. Let $I_S\subset R_S$ be the ideal generated by the products $\Phi_\rho$ for all orders of $S$, using only arrows with both ends in $S$. For disjoint $S,T$, let $\Phi_{S,T}$ be the product of $x_v-x_u$ over arrows $u\to v$ from $S$ to $T$. Write $I=I_{\mathcal L}$, and define two ideals of $R$ by
\[ J=\sum_{*\in S,\ T=S^c\ne\varnothing}\Phi_{S,T}R,\qquad I^-=\sum_{*\in S,\ T=S^c\ne\varnothing}\Phi_{S,T}I_S I_T . \]
Concatenating orders, or cutting immediately after the frame, shows that $I^-$ is generated by the polynomials $\Phi_\rho$ for orders in which the frame is not last.

Write $K^{\sgn}$ for the alternating part of any permutation-stable subspace $K\subset R$. The map $R^{\sgn}\to H^*(X)$ that divides by $\Delta_d$ and evaluates on the tautological roots has kernel $J^{\sgn}$. We use the presentation of Franzen \cite[Theorem~3.2]{Fr} in the cohomological form of \cite[Theorems~5.3 and~5.5, (61)--(62)]{FM}, extended to $\CC$. To see the correspondence, choose $T$ to index the roots of a nonzero quotient. Its framing Euler class supplies the factors from $*$ to $T$. The numerator of the Hall product supplies the remaining factors of $\Phi_{S,T}$, and multiplication by $\Delta_d$ clears its denominator. Alternating within each part and then across the parts gives exactly $J^{\sgn}$, since polynomial multipliers are sums of products of polynomials on the two parts. Simultaneous negation of the variables and a change of Vandermonde sign preserve the homogeneous ideals involved.

\emph{Intersection with the spherical algebra.} To restrict the kernel calculation to the spherical algebra we need the ideal identity $I\cap J=I^-$ before alternation. Concatenation proves $I^-\subseteq I\cap J$. Write an element of $I\cap J$ as $\sum_S\Phi_{S,T} f_S$, with $T=S^c$. Choose a nonzero summand with $|S|$ maximal. Reduce the $S$-variables modulo the ideal $J_S$ defined by the same cuts within $S$. For every other nonzero summand indexed by $S'$, maximality of $|S|$ implies that $S\cap S'$ is a proper subset of $S$ containing the frame. Thus $\Phi_{S', (S')^c}$ contains a generator of $J_S$ as a factor. Write $H=R_S/J_S$ and $U=\im(I_S\to H)$. Restriction of orders to $S$ and $T$ gives $I\subseteq I_S I_T$. Consequently
\[ \overline\Phi_{S,T}\,\overline f_S\ \in U\otimes I_T\ \subseteq H\otimes R_T . \]
Each difference $x_v-x_u$ in $\Phi_{S,T}$ acts injectively on $(H\otimes R_T)/(U\otimes I_T)$. Indeed this space has an invariant subspace $U\otimes(R_T/I_T)$ with quotient $(H/U)\otimes R_T$. Choose $x_v$ and $x_w-x_v$ for $w\in T\setminus\{v\}$ as coordinates on $T$. Since $T$ contains no frame, the generators of $I_T$ depend only on differences. Both the subspace and the quotient therefore consist of polynomials in $x_v$ with coefficients independent of $x_v$. Multiplication by the monic polynomial $x_v-x_u$ is injective on each.

After cancellation, lift $\overline f_S$ to an element of $I_S I_T$. Subtracting its product with $\Phi_{S,T}$ changes our element by an element of $I^-$ and leaves a multiplier in $J_S R$. For $*\in S'\subsetneq S$, the product $\Phi_{S,T}\Phi_{S',S\setminus S'}$ is divisible by $\Phi_{S',(S')^c}$. We have thus replaced the chosen summand by terms indexed by proper subsets of $S$. Repetition proves the claim.

Placing the frame last gives $I^{\sgn}=\HH_d$. Indeed a monomial multiplier assigns an index to each letter of a Hall word, and a frame in any earlier position only adds polynomial factors. With a nonempty list after the frame, the same calculation gives $(I^-)^{\sgn}=(\HH\sigma_b(\HH_+))_d$. Hence the evaluation kernel on $\HH_d$ is $(I^-)^{\sgn}$. Its image is the flag image by \eqref{flag}, and evaluation is the action on the vacuum by Lemma~\ref{operators}. This proves \eqref{quotient}, also when $X$ is empty. Translating the roots back gives the presentation with $\sigma_{b,\xi}$ and extends the pairing by scalars.

\end{proof}

For a single sink, generation forces $d=0$. Its word representation $L(a)$ is the line of weight $a$ and degree zero with the usual pairing.

\subsection*{Generation at the first frame}
Write $W=IY$, where $I$ is the first letter and $Y$ is the remaining word. We define $j_I:\mathcal M_Y\to\mathcal M_W$ after adjoining $\xi_I$ to the coefficient ring of $\mathcal M_Y$.

For $I=P_b$, setting all arrows from the first frame equal to zero gives a closed embedding $X_Y(d)\to X_W(d)$. Its Gysin map $j_I$ acts on tautological polynomials by multiplication by $\prod_i\prod_{x\in X_i}(x-\xi_I)^{b_i}$. The arrow coordinates form a regular section, and each tautological polynomial extends to the ambient bundles. This map places the first frame before every other step of a flag.

For $I=L(a)$, take pullback along the vector bundle forgetting the maps into the first sink. This induces an isomorphism of flag images. Removing the sink from any order leaves a flag polynomial for $Y$ with extra polynomial factors, while placing the sink first recovers every flag polynomial for $Y$.

For $I=P_b$, every flag class is a sum of raising words applied to $j_I(\mathcal M_Y)$. Indeed, cut the order immediately after the first frame. The steps before the frame arise from inserting roots as in Lemma~\ref{operators}, and each later root carries the factor contributed by the first source. Expanding the multiplier into monomials proves the claim. With $H$ denoting any power sum, the root formulas also give
\begin{equation}\label{vac}
 E_i((z-\xi_I)^{b_i}f)\, j_I=j_I E_i^Y(f),\qquad
 F_i(f)\,j_I=j_I F_i^Y(f),\qquad H\,j_I=j_I H^Y .
\end{equation}
For a sink only the first formula changes, to $E_i(f)j_I=j_I E_i^Y((z-\xi_I)^{a_i} f)$.

Choose homogeneous representatives in $\HH$ of a basis of the quotient \eqref{quotient}, including $1$ at charge zero. For the source $I=P_b$ translate these polynomials by substituting $x-\xi_I$ for each $x$. We call them \emph{Hall lifts}. They span the Hall algebra over the shifted subalgebra $\sigma_{b,\xi_I}(\HH)$ on the right, with scalars extended throughout. Indeed after subtracting a combination of lifts, the remainder is a sum of products whose right factors have positive charge in the shifted algebra. The left factors have smaller total charge, so induction applies.

Write $E(x)$ for the action of a Hall element $x$. By \eqref{vac} the classes
\begin{equation}\label{basis}
 E(x)j_I(y),\qquad x\text{ a Hall lift},\quad y\text{ a basis vector for }\mathcal M_Y,
\end{equation}
span $\mathcal M_W$ whenever $\mathcal M_Y$ is free. For a sink we take only $j_I(y)$. Starting with the empty word and iterating gives a spanning family. We next prove its independence.

\section{Restriction to separated groups of frames}\label{cut}

A \emph{cut} $W=UV$ divides the word into two consecutive lists. We say the groups are \emph{separated} when all \emph{mixed differences} $\xi_t-\xi_p$, $t\in U$, $p\in V$, are invertible. Throughout this section we localize only at these differences. In particular two parameters in the same group may coincide.

For $r+s=d$, direct sum embeds $X_U(r)\times X_V(s)$ in $X_W(d)$. The fixed locus for the torus scaling the two groups separately is the disjoint union of these products. Indeed paths from the sources span the representation, so the only weights on the original vertex spaces are the two frame weights. The two weight spaces then give the required direct sum.

Write $X,Y$ for the respective lists of roots. We define the \emph{normalized restriction} $s_{U,V}$ by restricting to each product and dividing by
\begin{equation}\label{cross}
 c_{U,V}(X,Y)=
 \frac{\displaystyle
 \prod_{i,x\in X_i} A_{V,i}(x)
 \prod_{j,y\in Y_j} B_{U,j}(y)
 \prod_{i,j}\prod_{x\in X_i,y\in Y_j}(x-y)^{P_{ij}}}
 {\displaystyle\prod_i\prod_{x\in X_i,y\in Y_i}(y-x)} .
\end{equation}
All factors in \eqref{cross} are units after localization. To see this, observe that paths from the sources of length at most $|d|+1$ span a generated representation. The span increases in dimension at every step until it stabilizes. Thus each tautological bundle is a quotient of a sum $A$ of equivariant source lines in its group, with one summand per path. Since $C_A=C_{\ker(A\to\VV_i)} C_{\VV_i}$, every Chern root of $\VV_i$ is annihilated by $C_A$, a product of powers of $z-\xi_t$ in that group. The annihilating polynomials for the two groups are relatively prime, so the difference of roots in different groups is a unit. Pullback to the flag bundles is injective, so we may verify these identities there, where each tautological bundle has a filtration with line bundle quotients.

We call the components of $s_{U,V}$ the \emph{split coordinates}. We first compute the operators in these coordinates and then prove that $s_{U,V}$ is an isomorphism on flag images.

\begin{lem}\label{splitform}
Normalized restriction intertwines each power sum with the sum of the two power sums and each series \eqref{rootR} with the product of the two series. For a polynomial $f$, the raising and lowering operators in split coordinates are
\begin{equation}\label{coproduct}
\begin{aligned}
 E_i(f)&= E_i^U(f)\otimes1+E_i^V(f R_i^U),\\
 F_i(f)&=1\otimes F_i^V(f)+F_i^U(f R_i^V).
\end{aligned}
\end{equation}
Here $E_i^V(fR_i^U)$ means that we evaluate the argument at the line class on the correspondence for $V$, with coefficients acting on the $U$ factor. The same convention applies to $F_i^U(fR_i^V)$.
\end{lem}
\begin{proof}
The tautological bundles split as direct sums, proving the first two assertions. For raising, let $A,A'$ be the two summands at $i$ in the larger representation. We decompose the subline integral by partial fractions. Write $\widetilde C_A(z)=\prod_{x\in A}(x-z)$, where $x$ runs over the roots of $A$, and similarly for $A'$. The subline integral of a polynomial $p(z)$ is
\[ -[z^{-1}]\frac{p(z)}{\widetilde C_A(z)\widetilde C_{A'}(z)} . \]
The two polynomials are relatively prime. Thus the integral is the sum of integrals on the two subline bundles, with $p/\widetilde C_{A'}$ reduced modulo $\widetilde C_A$ on the first and $p/\widetilde C_A$ reduced modulo $\widetilde C_{A'}$ on the second. A zero summand contributes nothing.

Apply this formula to the product of the outgoing Euler class and the extension of the class on the smaller representation to the quotient bundles. We write $X+z$ for insertion of $z$ in color $i$. If the new root comes from the first summand, the ratio $c_{U,V}(X+z,Y)/c_{U,V}(X,Y)$ cancels the outgoing factors to $V$ and the same-color denominator from $Y$. If the root comes from the second summand, the remaining factors from $X$ are
\[ \frac{A_{U,i}(z)}{B_{U,i}(z)} \frac{\prod_{j,x\in X_j}(z-x)^{P_{ij}}}{\prod_{j,x\in X_j}(x-z)^{P_{ji}}} \prod_{x\in X_i}\frac{z-x}{x-z}=R_i^U(z). \]
In each integral the Euler factors for outgoing maps within the chosen summand impose the invariant-line condition there. On that incidence variety the quotient is again a direct sum, which justifies evaluating the class on the smaller representation by restriction. The argument works with repeated roots within either group.

For lowering, the incoming kernel over the smaller direct sum is $K_i^U\oplus K_i^V$. Write $C_U,C_V$ for the monic Chern polynomials of these two summands. The incoming exact sequence gives
\[ C_U(z)=B_{U,i}(z)\frac{\prod_{j,x\in X_j}(z-x)^{P_{ji}}}{\prod_{x\in X_i}(z-x)} . \]
We obtain $C_V$ in the same way. For quotient lines we integrate $p$ by extracting the coefficient of $z^{-1}$ in $p/(C_U C_V)$. As before, partial fractions give the two integrals with numerators $p/C_V$ modulo $C_U$ and $p/C_U$ modulo $C_V$. A rank-zero summand contributes nothing. For each term the larger representation is obtained by extending the selected summand alone. For $U$ the multiplier, including the change of the lowering sign, is
\[ (-1)^{h(s,e_i)}\frac{c_{U,V}(X+z,Y)}{c_{U,V}(X,Y)C_V(z)}=R_i^V(z). \]
For $V$ it is $(-1)^{h(r,e_i)}c_{U,V}(X,Y+z)/(c_{U,V}(X,Y)C_U(z))=1$. This proves \eqref{coproduct}.
\end{proof}

\subsection*{Evaluation of the rational factors}
For fixed charges, the line class on the correspondence for $V$ is annihilated by $D(z)=\prod_{t\in V}(z-\xi_t)^N$ for $N$ sufficiently large. We therefore evaluate $fR_i^U$ by its polynomial remainder modulo $D$. Indeed, the root annihilators allow us to clear the poles of $R_i^U$ by a power of $\prod_{t\in U}(z-\xi_t)$. This polynomial is invertible modulo $D$. The expansion at infinity of the resulting numerator expresses all its coefficients in the power sums and parameters of $U$.

Consequently \eqref{coproduct} preserves the tensor product of the flag images. It is natural for maps intertwining the currents with the same framing factors. These identities hold on the image modules before base change. We may therefore specialize them when parameters within one group coincide, even if the specialized flag images no longer embed in ordinary cohomology.

\subsection*{Freeness and triangularity}
Iterating \eqref{basis} gives a spanning family indexed by tuples of basis vectors, one for each frame. For $W=UV$ let $r$ be the sum of the charges of the vectors corresponding to the frames in $U$. We order the family by increasing $|r|$.

\begin{thm}[Triangular restriction]\label{flat}
In each charge the family obtained from \eqref{basis} is a basis of $\mathcal M_W$ over $S$. After localization at the mixed differences, $s_{U,V}$ identifies $\mathcal M_W$ with the localization of $\mathcal M_U\otimes_\CC\mathcal M_V$. Its matrix in these bases has identity diagonal blocks, and every off-diagonal term strictly decreases $|r|$. The maps for several consecutive groups agree under refinement of the cuts.
\end{thm}
\begin{proof}
Start with independent parameters. The Borel construction of a direct-sum component is the product of the two Borel constructions. By the K\"unneth isomorphism over $\CC$, the tensor product of the two image modules embeds in the equivariant cohomology of this component. Localization at the mixed differences preserves the inclusion.

We argue by induction on the length of $W$, starting with the empty word, which has only its charge-zero vacuum. For the cut after the first letter $I$ of $IY$, normalized restriction sends $j_I(y)$ to $1\otimes y$. For a source the embedding defining $j_I$ misses every component with nonzero first charge, since a positive-dimensional summand cannot be generated if all its framing maps vanish. On the component of first charge zero the Euler factor cancels \eqref{cross}. For a sink only the latter component occurs.

Now apply a Hall lift as in \eqref{basis}. By Lemma~\ref{splitform}, the term in which all raising operators act on the first factor gives the chosen basis vector of $I$ tensored with $y$. Every other term has smaller total charge in the first factor. This triangular matrix is invertible after localization. Any relation over the original polynomial ring would give a relation there, and the polynomial ring embeds in its localization. The spanning family is therefore a basis.

For a longer prefix $U=IU'$ we have $s_{U,V} j_I=(j_I\otimes1)s_{U',V}$.
For a source, the Euler factors on the $V$-roots cancel the extra factors $B_{I,j}$ in \eqref{cross}. For a sink, $j_I$ is pullback. Apply \eqref{coproduct} to the raising words representing the lift. Assigning all raising operators to $U$ gives the basis vector of $U$ on the diagonal. A term using any raising operator in $V$ has smaller total charge in $U$. Induction on the length of $U$ proves triangularity. For three groups either sequence of restrictions divides by the product of the same three pairwise factors. Transitivity of restriction proves compatibility with refinement.
\end{proof}

\subsection*{The filtration and its degree}
In each charge we define the \emph{prefix filtration} by letting $\mathrm{Fil}_p$ be the span of the basis vectors with $|r|\le p$. By Theorem~\ref{flat}, after localization this is exactly the inverse image of the corresponding filtration of the tensor product. The filtration before localization is independent of the Hall lifts as well. Each step is spanned by part of a basis and hence is the intersection of its localization with the original free module.

Write $a_U,b_U,g_U$ for the framing sums and weight of $U$, and similarly for $V$. The homogeneous rational function \eqref{cross} has polynomial degree $a_V\cdot r+b_U\cdot s+h(r,s)-r\cdot s$. Twice this degree minus $\bigl(D_{UV}(r+s)-D_U(r)-D_V(s)\bigr)$ equals $\omega((g_U,r),(g_V,s))$. This is the degree shift on the corresponding associated graded summand. All charge spaces of the specialized word representations are finite dimensional.

\subsection*{Induction at the first frame}
For a source $P_b$, let $\HH$ act on itself on the right by $x\cdot u=x\sigma_b(u)$.

\begin{cor}\label{cor:rc-induction}
For this right action there is an isomorphism of left $\HH$-modules
\begin{equation}\label{induction}
 \HH\otimes_{\sigma_b,\HH}V_Y\longrightarrow V_{P_bY},\qquad
  x\otimes y\longmapsto E(x)j_{P_b}(y).
\end{equation}
Over the parameter ring the same formula holds for $\mathcal M_Y,\mathcal M_{P_bY}$ with $\sigma_b$ replaced by $\sigma_{b,\xi}$, where $\xi$ is the first frame parameter.
\end{cor}
\begin{proof}
The balancing relation $x\sigma_b(u)\otimes y=x\otimes E^Y(u)y$ follows from \eqref{vac}. The reduction preceding \eqref{basis} shows that the chosen lifts tensored with a basis of $V_Y$ span the balanced tensor product. Their images are independent by Theorem~\ref{flat}. Both arguments apply over the parameter ring.
\end{proof}

For a sink $L(a)$ in first position, $j_I$ identifies the underlying spaces and shifts the raising indices by $a_i$.

\section{Reversing orders and translating charges}\label{duality}

Let $W^\vee$ be the reverse of $W$, with each parameter attached to its original frame. When all frames are separated, we pair $\mathcal M_W$ with $\mathcal M_{W^\vee}$ in split coordinates. On matching charge summands we take the product of the one-letter pairings from Section~\ref{one}. Distinct charge assignments to the frames are orthogonal. By \eqref{coproduct}, the pairing makes $E_{i,k}$ adjoint to $F_{i,k}$ and $H_{i,r}$ self-adjoint. Indeed $R_i$ is self-adjoint coefficient by coefficient, and reversing the factors changes the two raising terms into the two lowering terms.

\begin{prop}\label{pairprop}
The pairing has polynomial entries and is perfect at every specialization. At the origin it identifies $V_{W^\vee}$ with $V_W^\dagger$. In particular the operators $F_{i,k}$ define an action of $\HH^{\opp}$.
\end{prop}
\begin{proof}
In the bases of Theorem~\ref{flat} the determinant is a nonzero constant. The matrices of normalized restriction are unitriangular up to a permutation of summands, and each one-frame pairing is constant in translated bases.

We prove that the entries have no poles by induction on the length of $W=IY$. Let $\pi_I$ be the composite of $s_{Y^\vee,I}$ with the projection onto the summand of charge zero at $I$, identifying the last factor with the scalars via the vacuum. This composite is polynomial. Indeed, at fixed total charge, a basis vector with positive last charge has smaller total charge in the prefix than any basis vector with last charge zero, so triangularity makes its projection zero. On the remaining basis vectors projection gives the corresponding vector of $Y^\vee$ with coefficient one.

The restriction of $j_I(y)$ is $1\otimes y$, so $\pair{j_I(y)}{v}_{IY}=\pair{y}{\pi_I(v)}_Y$ is polynomial by induction. We now move the raising operators of \eqref{basis} to the other side as lowering operators. These operators have polynomial entries on the reversed word by Lemma~\ref{operators} and Theorem~\ref{flat}. Hence the pairing is polynomial and its constant nonzero determinant makes it perfect.

Since \eqref{shift} changes sign on reversal, the specialized pairing is zero unless the corrected degrees add to zero. Adjointness transfers the Hall relations to the lowering operators in opposite order. At any cut the product formula for the pairing continues to hold when the mixed differences are invertible. Indeed both sides are regular there by Theorem~\ref{flat} and agree when all parameters are distinct.
\end{proof}

\subsection*{Charge translations}
The spaces of an ordinary word have charges in $\N^n$. To realize arbitrary charges, we adjoin \emph{translation lines} $D_c$, $c\in\ZZ^n$. At parameter zero, $D_c$ is the line of charge $c$, weight $-Bc$ and degree zero with all operators zero. The exponent in \eqref{R} vanishes, so the mixed relation holds. We give the signs for products involving these lines because a morphism may relate presentations with different translations.

Suppose that removing all translation lines from $W$ leaves the word $U$. For each position $t$ let $g_t$ be the weight of the letter, and let $c^t$ be its translation vector, zero for an ordinary letter. Write $c=\sum_t c^t$. Extend scalars on $\mathcal M_U$ by the parameters of the omitted lines. Replace charge $r$ by $r+c$, weight $g_U$ by $g_U-Bc$, and increase degree by
\[ \sum_{t<p}\omega((g_t,c^t),(g_p,c^p)). \]
Indeed a translation by $c'$ contributes $g'\cdot c'$ if it precedes an ordinary letter of weight $g'$ and $-g'\cdot c'$ if it follows that letter. Two translations $c',c''$ in that order contribute $-(c')^{\tr}Bc''$. All these contributions are independent of the original charges.

Multiply $E_{i,k}$ by $\eps_i(c)$, leave $F_{i,k}$ unchanged, and add the scalar $\sum_t c_i^t\xi_t^k$ to $H_{i,k}$ for $k\ge1$. In the power-sum expression for the series, the framing ratio acquires the factor $\prod_t (z-\xi_t)^{-(Bc^t)_i}$. This cancels the change in the power of $z$ and the exponential from the added scalars. Thus $R_i^W=\eps_i(c)R_i^U$, as required by \eqref{mixed}.

Write $\eps(r,c)=\prod_i\eps_i(c)^{r_i}$. For a cut, let $r$ be the unshifted charge in the first group and $c_2$ the sum of translation vectors in the second. We multiply the normalized restriction of the ordinary word by $\eps(r,c_2)$ on this summand. For the reversal pairing on the whole word we multiply by $\eps(r_{\rm tot},c)$, where $r_{\rm tot}$ is the total unshifted charge.

To verify \eqref{coproduct}, observe that changing $r$ by $\pm e_i$ multiplies the restriction sign by $\eps_i(c_2)$, whereas a change in the second group leaves the sign fixed. These are exactly the changes needed for the two terms of each operator. Multiplicativity of $\eps$ in each variable proves compatibility with refinement and the product formula for the pairing. We incorporate the diagonal signs in the identification of the associated graded with the tensor product. The prefix filtration now uses the total charge of the prefix including translations.

Expanding \eqref{shift} gives the same degree correction for the new charges and weights. In particular $D_cD_{-c}$ and $D_{-c}D_c$ both specialize to the unit. For finite direct sums we take the direct sum pairing, and for shifts we set $(q^sW)^\vee=q^{-s}W^\vee$.

\section{Fusion of subquotients}\label{descent}

We call a graded subspace \emph{invariant} if it is preserved by all current operators. A \emph{presentation} of a current representation is an identification with $C/A$, where $A\subseteq C\subseteq W$ are invariant graded subspaces and $W$ is a finite sum of grading shifts of word representations. We allow translation lines and auxiliary representations. A morphism of presented objects is any current intertwiner of the subquotients. In particular we do not require a lift to the ambient word spaces.

We use a letter such as $W$ for a word, its representation, or a finite direct sum of shifted word representations when the meaning is clear. Concatenation, written $WZ$, distributes over these sums. We work separately in each weight. Our aim is to extend concatenation to the presented objects and their morphisms. We first multiply on one side by a word, then take an intersection to treat two subobjects at once.

\subsection*{Families of maps}
Give every letter of $W$ a common parameter $u$ by base change of the free flag image. We denote the resulting family by $W(u)$ and call it the \emph{translate} of $W$. Simultaneously translating the roots by $x\mapsto x+u$ gives the operators
\begin{equation}\label{translate}
 E_i^u(f)=E_i(f(z+u)),\quad F_i^u(f)=F_i(f(z+u)),\quad
 H_{i,r}^u=\sum_{k=0}^r\binom rk u^{r-k}H_{i,k},\qquad H_{i,0}|_d=d_i .
\end{equation}
In particular $R_i^u(z)=R_i(z-u)$. The identities in \eqref{translate} hold on image modules because simultaneous translation of roots and frame parameters is defined before base change. Geometrically this amounts to factoring out the diagonal torus, which acts trivially on the moduli spaces. Invariant subspaces therefore extend to constant subbundles, and intertwiners extend by the same constant matrices.

We also use families with several groups of frames, with one independent parameter per group. All bundles in the proof have finite rank in each charge. By a \emph{subbundle} we mean a submodule which in each charge is locally a direct summand. Fix the weight of each group. For a group of weight $g$ at $u$ the framing factor in the power-sum formula is $(z-u)^{g_i}$, and for several groups the factors multiply. The rational evaluations of \eqref{coproduct} are therefore natural for maps of families with these framing factors.

We allow regular maps of subquotient bundles commuting with the operators over the parameter ring. In particular a map within a group can depend on its internal parameters. A filtered map is \emph{strict} if the image of each step equals the intersection of the image with the corresponding step in the codomain.

\begin{lem}\label{oneside}
Multiplication by a word on either side defines an exact functor on presented objects. The induced maps of families are regular and strict for the prefix filtration. In the split coordinates of separated groups, and on the associated graded at all parameters, they are the ordinary tensor maps with the signs of Section~\ref{duality} included in the coordinates.
\end{lem}
\begin{proof}
\emph{Multiplication on the left.} For a source $I=P_b$ and a map $f:Y\to Y'$, we use the prescription
\[ E(x)j_I(y)\longmapsto E(x)j_I(fy). \]
Here the raising action in \eqref{basis} is that of the entire word, including the translation sign. If the remaining word has translation vector $c$, a lift of charge $r$ acquires the factor $\eps(r,c)$. This cancels the diagonal sign in the first cut. Equation~\eqref{vac} continues to hold since the first source does not change $c$.

In these bases the prescribed map applies $f$ to the coefficient of each lift, even if the presentations use different translation lines. By Corollary~\ref{cor:rc-induction} the only relations needed to extend from $j_I(Y)$ are the balancing relations. The map therefore intertwines the raising operators. It intertwines the power sums and lowering operators on $j_I(Y)$ by \eqref{vac} and on all raising words by \eqref{mixed}.

For an invariant subspace of $Y$ we take the sum of its copies indexed by the lifts. This is invariant because the reduction to the chosen lifts uses only raising operators on $Y$, and \eqref{vac} and \eqref{mixed} control the other operators. For a quotient we take the quotient of the corresponding copies. The same lifts span the balanced tensor product with the subquotient and their images are independent in this direct sum. Hence \eqref{induction} holds on subquotients, and the prescription defines a regular exact functor on them without choosing a lift of $f$.

For a sink $I$ the map under $j_I$ is $f$ by the shifted raising formula. For a translation line it is $f$ with the prescribed regrading. Iterating gives left multiplication by a word. At separated parameters the map is $1\otimes f$. For one letter this holds on the vacuum summand by restriction and on all raising words by \eqref{coproduct}. For a longer word, first separate all its letters, use refinement, and then specialize the internal parameters by regularity.

\emph{Multiplication on the right.} Define $YW=(W^\vee Y^\dagger)^\dagger$ and act on maps by transposition. If $Y=C/A$ in $W_0$, present $Y^\dagger$ by $C^\perp\subseteq A^\perp\subseteq W_0^\vee$ using the reversal pairing. Proposition~\ref{pairprop} identifies the construction on words with concatenation. Its product formula gives $f\otimes1$ for a separated cut. Since the pairing is perfect, this construction is regular and exact.

\emph{Strictness.} In the bases~\eqref{basis} normalized restriction and its inverse preserve the prefix filtration and induce the identity in the signed coordinates of the associated graded. For the right construction we use the complementary filtrations at total charge $d$. In the pairing of $WZ$ with $Z^\vee W^\vee$ we have
\[ \bigl(\mathrm{Fil}_p(WZ)_d\bigr)^\perp=\mathrm{Fil}_{|d|-p-1}(Z^\vee W^\vee)_d . \]
Indeed in split coordinates the two prefixes of a matching pair have total charges adding to $|d|$. Thus the two steps pair to zero, and at complementary indices $p,|d|-p$ the graded pieces have the product pairing. These identities extend from separated parameters by regularity. Since the graded pairings are perfect, the asserted equality holds in every fiber.

For strictness over the parameter ring, the left construction is a direct sum of copies of $f$ indexed by the prefix basis. Each copy preserves its filtration index. The right construction uses the transposes of these maps in the dual bases with the complementary filtration. In both descriptions the image of each step is the intersection of the image with that step, even for maps of varying rank.
\end{proof}

\begin{thm}[Intersections under specialization]\label{intersection}
For invariant subspaces $C\subseteq W$, $D\subseteq Z$, translate the two words with independent parameters. The intersection
\[ C D=(C Z)\cap(W D)\quad\text{inside } W Z \]
is a subbundle and commutes with specialization. Its associated graded for the prefix filtration is $C\otimes D$ with degree shift \eqref{shift}. We may also use several parameters within each group and invariant subbundles of fixed ranks in each charge, with the two sets of parameters independent before specialization.
\end{thm}
\begin{proof}
Fix the charge of the product and a point of the parameter space. Filter $WZ$ by the total charge of $W$. By Lemma~\ref{oneside} the two subspaces have associated graded $C\otimes Z$ and $W\otimes D$. Because the two filtrations are induced from the same ambient space, there is a natural inclusion
\begin{equation}\label{upper}
 \gr\big((C Z)\cap(W D)\big)\ \lhook\joinrel\longrightarrow\
 (C\otimes Z)\cap(W\otimes D)=C\otimes D .
\end{equation}
The equality on the right is ordinary linear algebra in each charge summand, in the same signed coordinates. Hence $\dim(C\otimes D)$ in the chosen charge bounds the dimension of the intersection from above in every fiber.

When the groups are separated the two subspaces are the ordinary tensor subspaces in split coordinates, so equality holds. On the entire parameter space the intersection is the kernel of the difference map $CZ\oplus WD\to WZ$ between bundles. Kernel dimension is upper semicontinuous, hence at least the generic dimension. The bounds agree. The difference map has constant rank, so its kernel is locally a direct summand and commutes with arbitrary base change. Thus \eqref{upper} is an isomorphism at every point.

The dimension of each filtration step is now a sum of fixed graded dimensions. Apply the same constant-rank argument to the maps from the intersection to the quotients by these steps. The induced filtration consists of subbundles and commutes with base change. The proof applies with internal parameters in both groups since we inverted only differences across the cut.
\end{proof}

\subsection*{The product on presentations}
For $A\subseteq C\subseteq W$ and $B_0\subseteq D\subseteq Z$ as above, let $M=C/A$ and $N=D/B_0$. We form the intersections of Theorem~\ref{intersection} in the family with two parameters and take the fiber at the origin of their quotient.
\begin{equation}\label{product}
 M\diamond N=\left.\frac{CD}{AD+CB_0}\right|_{(0,0)} .
\end{equation}
\begin{prop}\label{prop:rc-product}
Formula~\eqref{product} defines a biexact monoidal product on presented objects. The product of two morphisms is induced by a regular map of families that agrees with the ordinary tensor product of the maps in split coordinates. Graded transpose reverses the product.
\end{prop}
\begin{proof}
\emph{The quotient.} The inclusions in each variable give $AD\cap CB_0=AB_0$. All three intersections have constant rank, so $AD+CB_0$ is a subbundle. Its associated graded contains $A\otimes D+C\otimes B_0$ and has the same rank. The associated graded of the quotient is therefore $(C/A)\otimes(D/B_0)$ with the degree correction \eqref{shift}. Intersections, sums and quotients preserve invariance under the operators.

\emph{Morphisms.} For $f:M\to M'$, first take $fZ$ by Lemma~\ref{oneside}. Inside $MZ=CZ/AZ$, the images of $CD$ and $CB_0$ are $CD/AD$ and $CB_0/AB_0$, respectively. Indeed the kernels are $CD\cap AZ=AD$ and $CB_0\cap AZ=AB_0$ in every fiber, so both images are subbundles. The map $fZ$ carries these two subbundles into the corresponding ones for $M'$. Indeed this is true of $f\otimes1$ after separation. Composing with the projections to the quotient bundles gives regular maps vanishing on a dense open set, hence everywhere. Passing to the quotient of the two subbundles gives $f\diamond N$ at the origin. We construct maps in the second variable using left multiplication by $W$.

The two orders of applying maps agree by separation and regularity. The same argument shows that the product preserves identities and composition. Lemma~\ref{oneside} and \eqref{upper} identify the associated graded maps with the ordinary tensor maps. A short exact sequence therefore gives an exact sequence on associated graded spaces. The filtration is finite in each charge, so the original sequence remains exact after multiplication. For short exact sequences of bundles this argument applies in every fiber, giving locally split exact sequences of the underlying bundles in each charge. Applying functoriality to identity maps between different presentations of the same object gives canonical comparison isomorphisms compatible with composition.

\emph{The associator.} Work over independent parameters for three groups. For subobjects $C\subseteq W$, $D\subseteq Z$ and $G\subseteq T$, both $(CD)G$ and $C(DG)$ are subbundles of the same word $WZT$. For instance we first form $CD\subseteq WZ$, then apply Theorem~\ref{intersection} with two internal parameters in the first group. Where the three parameters are distinct, refinement identifies both subbundles with $C\otimes D\otimes G$ in the same coordinates. Each map from one subbundle to the locally free quotient by the other vanishes on this dense open set, so the subbundles coincide everywhere.

For a third subquotient $G/G_0$, exactness shows that both parenthesizations use the single quotient
\[ \frac{CDG}{ADG+CB_0G+CDG_0} . \]
Indeed multiplying $CD\to CD/(AD+CB_0)$ by $G$ gives a map with kernel $ADG+CB_0G$. Passing from $G$ to $G/G_0$ adds $CDG_0$ to the kernel. Either iterated construction shows that the quotient is a bundle. These operations commute with base change. In particular, restricting two parameters to the diagonal gives the common translate of the specialized product. Simultaneous translation preserves the induction bases in translated variables, the reversal pairing and the two subspaces whose intersection defines the product. Hence \eqref{translate} applies to the quotient.

The identity on the common quotient defines the associator. To check naturality, apply the family version of Lemma~\ref{oneside} to the regular map of the first two groups. That map may depend on both parameters. The induction bases, transpose pairings and constant-rank quotients commute with specialization. Thus the two iterated maps on three groups are specializations of regular maps which agree on the separated locus. They agree everywhere. With four groups the same argument identifies every parenthesization with the same subquotient, proving the pentagon. Concatenation with the empty word gives the unit constraints. Its representation is the line $\mathbf1$.

\emph{Transpose.} The reversal pairing between the original and reversed presentations makes the denominator of each quotient orthogonal to the numerator of the other. This holds on the separated locus and extends by regularity. By Theorem~\ref{intersection}, the induced pairing on the associated graded spaces is the product pairing and hence perfect. Since the filtrations are finite, the pairing on the quotients is also perfect. Compatibility with the associator follows by refinement.
\end{proof}

\section{Presentations of finite-dimensional representations}\label{all}

It remains to obtain a presentation for every finite-dimensional current representation. For sufficiently large weights we first realize arbitrary commuting power sums on a space concentrated in one charge. Induction will then restore the raising and lowering operators in two steps. The source letters in the presentations may have infinite total dimension.

\begin{lem}\label{large}
Let $U$ be a finite-dimensional graded space of charge $c$ with commuting operators $H_{i,r}$ of degrees $2r$. For every sufficiently large weight $w$ in the componentwise order, these data with zero raising and lowering operators define a current representation of weight $w$ admitting a presentation.
\end{lem}
\begin{proof}
We can assume $U\ne0$. Since all power sums have strictly positive degree, the exponential in \eqref{R} is a polynomial in $z^{-1}$ on $U$. Thus for $w$ sufficiently large no negative powers occur in $R_i(z)$, and the mixed relations hold.

Choose $D\ge1$ greater than half the difference between the largest and smallest degrees of $U$, and take $d_i=D$ for all $i$. We need a homogeneous nonzero polynomial $v\in\HH_d$. For a single color the product of the modes with indices $0,\ldots,D-1$ is a Vandermonde up to sign. Take the Hall product of these Vandermondes in a fixed color order. The factors between different colors are nonzero, so we can take this product for $v$.

Choose $r\in\N^n$ with each $r_i$ larger than the polynomial degree of $v$ plus $D$. The smallest possible degree of a nonzero term of the ideal in \eqref{quotient} for $P_r$ is at least $\min_i r_i$. The first $D$ power sums in $D$ variables are algebraically independent in each color by Newton's identities. Thus the products of $v$ with power-sum monomials of polynomial degree at most $D$ remain linearly independent in the quotient.

Give $H_{i,k}$ polynomial degree $k$. The cyclic module generated by $v$, truncated above polynomial degree $\deg v+D$, is a shift of the regular module of the polynomial algebra truncated above degree $D$. All monomials above this bound annihilate $U$. Sending the generator of one shifted copy to each homogeneous basis vector of $U$ gives a surjection of power-sum modules.

In $L(l)P_r L(m)$, multiplication by the left sink shifts raising indices by $l_i$ and multiplication by the right sink shifts lowering indices by $m_i$, by transposition. Choose $l,m$ large enough that both families of operators vanish on the charge-$d$ space. This uses only the finite-dimensional charge spaces of $P_r$ at $d,d\pm e_i$. The power sums are unchanged. The cyclic subspace, its truncation and its quotients thus give subquotients of current representations.

Left multiplication by $D_{c-d}$ moves the charge to $c$ and gives weight $l-r+m-B(c-d)$. Fix a sufficiently large $m$ and choose $l=w+r-m+B(c-d)$. For all sufficiently large $w$ this meets the required bounds. An overall grading shift compensates for the translation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $M$ be finite dimensional of weight $g$. By the degree bounds we can choose $t\in\N^n$ with $F^M_{i,k+t_i}=0$ for all $i,k$. On the vector space of $M$, define $Y$ to have weight $g+t$ and degree $s+t\cdot d$ on $M_{d,s}$. Keep the raising operators and power sums, and set all lowering operators equal to zero. This regrading increases the degree of $E_{i,k}$ by $t_i$, as required. Moreover $R_i^Y=z^{t_i}R_i^M$ is polynomial since
\[ [z^{-k-1}]z^{t_i} R_i^M=[F^M_{i,k+t_i},E^M_{i,0}]=0 . \]
Thus $Y$ is a current representation.

Choose $b\in\N^n$ such that $E^Y_{i,k+b_i}=0$ for all $i,k$. For each $c$ with $Y_c\ne0$, let $J_c$ be the space $Y_c$ with degrees decreased by $b\cdot c$, weight $g+t+b$, unchanged power sums and zero raising and lowering. By Lemma~\ref{large} we can enlarge $b$ so that all $J_c$ admit presentations. The bound in that lemma is independent of the overall degree shift on one charge.

By Corollary~\ref{cor:rc-induction} and Lemma~\ref{oneside} there is a surjection
\[ \bigoplus_c P_b J_c\longrightarrow Y,\qquad x\otimes y\longmapsto E^Y(x)y . \]
The shifted raising operators kill $Y$, which proves the balancing relation. On $1\otimes J_c$ the map preserves degrees by \eqref{shift} and intertwines $H,F$ by \eqref{vac}. Commuting these operators through raising words by \eqref{mixed} gives equivariance on the whole domain. The kernel is invariant and graded, so $Y$ has a presentation. By transpose, so does $Y^\dagger$.

Apply the induction formula a second time. The map
\[ P_tY^\dagger\longrightarrow M^\dagger,\qquad x\otimes y\longmapsto E^{M^\dagger}(x)y \]
is balanced because $E^{Y^\dagger}=0$ and $E^{M^\dagger}_{i,k+t_i}=(F^M_{i,k+t_i})^{\tr}=0$. On $1\otimes Y^\dagger_d$ the degree is $-s-t\cdot d+t\cdot d=-s$. On this subspace the lowering operators are the transposes of the original raising operators. As in the first step the map is an intertwining surjection. Passing to the quotient by its kernel and transposing gives a presentation of $M$.

By definition the category of presentations includes all current intertwiners. Its forgetful functor on finite-dimensional objects is now fully faithful and essentially surjective. The associated graded formula of Theorem~\ref{intersection} makes this subcategory closed under fusion and gives \eqref{shift}. Proposition~\ref{prop:rc-product} therefore yields the claimed monoidal structure on $\Rep$.
\end{proof}

\section{Examples of specialization}\label{sec:rc-examples}

\subsection*{A source and a sink}
We return to the quiver with one vertex and no arrows, omitting the color index on operators. Let $u$ and $v$ be the parameters of a source $P_1$ and a sink $L(1)$, respectively. In charge one, generation allows us to normalize the incoming map to one by a change of basis. The remaining coordinate is the outgoing map. The tautological line has root $u$, and the equivariant cohomology is $S=\CC[u,v]$.

In the order $P_1L(1)$, generation forces the line at the original vertex to occur before the source frame, so the outgoing map vanishes on the flag variety. The pushforward contributes the Euler factor $v-u$. In the order $L(1)P_1$ the same line can occur between the frames, leaving the outgoing map unrestricted.

Choose $1$ at charge zero and the indicated generator at charge one. The last two columns give the coefficients of the two operators from Section~\ref{geom}, including their signs.
\begin{center}
\begin{tabular}{lccc}
\toprule
Order & Charge-one image and generator & $E_0:0\to1$ & $F_0:1\to0$\\
\midrule
$P_1 L(1)$ & $(u-v)S,\ u-v$ & $1$ & $u-v$\\
$L(1)P_1$ & $S,\ 1$ & $u-v$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
When the source comes first, the fiber $(u-v)S/(u,v)(u-v)S$ is a line of corrected degree one. It maps to zero in $S/(u,v)$. When the sink comes first, the generator at charge one has corrected degree $-1$. Setting $u=v=0$ in the table leaves only $E_0$ on $P_1 L(1)$ and only $F_0$ on $L(1)P_1$. Thus the order of the frames determines which of the two lines is a subrepresentation.

\subsection*{Three frames}
Take a source, a sink and another source, in that order, each with one arrow and with respective parameters $u,v,w$. In charge one the moduli space is a line bundle over the projective line parametrizing one-dimensional quotients of the sum of the two source lines. Its equivariant cohomology is $S[x]/((x-u)(x-w))$, where $S=\CC[u,v,w]$ and $x$ is the tautological root. Inserting the line at the original vertex in each of the four possible positions gives the ideal
\[ (x-v,x-u)=S(x-v)\oplus S(x-u). \]
The four generators before simplification are $x-v$, $(x-u)(x-v)$, $x-u$ and zero, up to signs. Multiplication by $x$ preserves the $S$-span of $x-v,x-u$ by the quadratic relation. These two classes are independent since their determinant in the ambient basis $1,x$ is $u-v$.

Order the two summands by the source carrying charge one, first the source at $u$ and then the one at $w$. The split coordinates of a class $f$ are
\[ \left(\frac{f(u)}{u-v},\frac{f(w)}{w-u}\right) . \]
Both groupings of the frames give this formula by \eqref{cross}. On the ordered generators $x-v,x-u$ the matrix is lower unitriangular with off-diagonal entry $(w-v)/(w-u)$. Along $u=0,\ v=\lambda w$, with $\lambda\ne0,1$, this entry is $1-\lambda$. Thus normalized restriction has no limit as $(u,v,w)\to(0,0,0)$, whereas the free flag image has a two-dimensional fiber there. Taking the image in ordinary cohomology would give only the span of $x$.

\section{The algebra of currents}\label{sec:rc-algebra}

\subsection{Induction and restriction}

We work in the category of presented objects from Section~\ref{descent}, so that sources of infinite total dimension are allowed. For $b\in\N^n$ define the \emph{induction} and \emph{restriction} functors by $\Ind_b M=P_bM$ and $\Res_b M=L(b)M$. By Section~\ref{cut}, restriction adds $b$ to the weight, subtracts $b\cdot d$ from the degree at charge $d$, and replaces $E_{i,k}$ by $E_{i,k+b_i}$. The power sums and lowering operators are unchanged. By transpose, right multiplication by $L(b)$ shifts the lowering indices instead and adds $b\cdot d$ to the degree.

\begin{prop}\label{prop:rc-adjunction}
The functor $\Ind_b$ is left adjoint to $\Res_b$. Right multiplication by $P_b$ is right adjoint to right multiplication by $L(b)$. Both adjunctions restrict to $\Rep$ when $P_b$ is finite dimensional.
\end{prop}
\begin{proof}
By Corollary~\ref{cor:rc-induction} and Lemma~\ref{oneside}, a map $\Ind_b M\to N$ is determined by its restriction to $1\otimes M$. The balancing relation and \eqref{vac} on these generators are precisely the conditions for a map $M\to\Res_b N$. In fact induction increases the degree of $1\otimes M_d$ by $b\cdot d$, and restriction decreases it by the same amount.

Conversely a map $\lambda:M\to\Res_b N$ extends to $x\otimes v\mapsto E^N(x)\lambda(v)$. This is well defined by the balancing relation. Commuting lowering operators and power sums through raising words proves equivariance. The two constructions are inverse and natural. Taking graded transposes gives the right adjunction.
\end{proof}

\begin{lem}\label{lem:rc-single}
Suppose $J$ is a finite-dimensional representation concentrated in one weight and a single charge $c$, and let $M$ be a presented object. Then $JM$ has underlying space $J\otimes M$ with the shift \eqref{shift}. Its power sums are the sums of the two actions, and for each polynomial $f$ we have
\[ F_i(f)=1\otimes F_i^M(f),\qquad E_i(f)=E_i^M(f R_i^J), \]
where $R_i^J$ is a polynomial with coefficients acting on $J$. On $MJ$ the corresponding formulas are $E_i(f)=E_i^M(f)\otimes1$ and $F_i(f)=F_i^M(fR_i^J)$.
\end{lem}
\begin{proof}
The mixed relation on $J$ forces all coefficients of negative powers of $z$ in $R_i^J(z)$ to vanish. Give $J,M$ parameters $u,v$, respectively. In each charge the associated graded of Theorem~\ref{intersection} is concentrated at filtration index $|c|$, with first charge $c$. The map to this one graded piece identifies the family with its shifted tensor space. Over $u\ne v$ this identification is normalized restriction by triangularity. Since the raising and lowering operators on $J$ vanish and $R_i^J(z-u)$ is polynomial, \eqref{coproduct} has polynomial entries in $u,v$. These identities of bundle maps extend to the origin. Transposition gives the formulas for $MJ$.
\end{proof}

\subsection{Triangular decomposition}

Fix $g\in\ZZ^n$. We regard the \emph{current algebra} with charge idempotents as a graded $\CC$-linear category $\mathcal Y_g$. Its objects are the charges $d\in\ZZ^n$. Its morphisms are linear combinations of paths in the generators of Definition~\ref{def:cat}, modulo the stated relations. We compose from right to left. Each coefficient of \eqref{R} is a polynomial in finitely many power sums, so no completion is needed. Write $\mathcal P=\CC[H_{i,r}:1\le i\le n,\ r>0]$ for the polynomial algebra on formal power sums.

\begin{thm}[Triangular decomposition]\label{thm:rc-pbw}
For any $d,d'\in\ZZ^n$, multiplication gives a vector space isomorphism
\[ \bigoplus_{\substack{\alpha,\beta\in\N^n\\\beta-\alpha=d'-d}}\HH_\beta\otimes\mathcal P\otimes(\HH^{\opp})_\alpha \ \xrightarrow{\ \sim\ }\ \mathcal Y_g(d,d') . \]
Every nonzero morphism acts nontrivially on some $P_bJP_t$ of weight $g$, where $J$ is finite dimensional and supported in a single charge. If all elementary sources $P_{e_i}$ are finite dimensional, finite-dimensional current representations separate the morphisms of $\mathcal Y_g$.
\end{thm}
\begin{proof}
We move lowering operators to the right and raising operators to the left. A mixed commutator removes two modes, and commuting a mode past a power sum produces a correction term with one fewer power sum. Induction in lexicographic order on the number of modes, the number of power sums and the number of inversions proves spanning.

Let a nonzero element of the direct sum be given. Choose a componentwise minimal lowering charge $\alpha$ in its support and write $c=d-\alpha$, $\beta=d'-c$. Grade $\mathcal P$ by assigning $H_{i,r}$ polynomial degree $r$. Choose $D$ at least as large as the polynomial degrees of all middle factors in a finite expression for the element. Let $J$ be the regular module of $\mathcal P$ truncated above polynomial degree $D$, with cohomological degree twice the polynomial degree. Give $J$ charge $c$, weight $g+b+t$ and zero raising and lowering operators. For sufficiently large $b,t\in\N^n$ all entries of $g+b+t+Bc$ are at least $D$, and $J$ has a presentation by Lemma~\ref{large}.

We act on $1\otimes 1_J\otimes P_t(\alpha)$ inside $P_b(JP_t)$, where $1_J$ is the constant polynomial and the first factor is the vacuum. By \eqref{vac} and Lemma~\ref{lem:rc-single}, lowering acts on the last factor alone. Any term acting nontrivially has lowering charge at most $\alpha$, hence exactly $\alpha$ by minimality. A lowering word of this charge gives a functional on $P_t(\alpha)$. By Proposition~\ref{source} it is adjoint to applying the reversed raising word to the vacuum. The quotient map in \eqref{quotient} is injective on any fixed finite-dimensional subspace of $\HH_\alpha$ for sufficiently large $t$, since nonzero terms in its defining ideal have polynomial degree at least $\min_i t_i$. Thus the map from the lowering factor to $P_t(\alpha)^*$ is injective on the span used here, including when $\alpha=0$.

The power sums now act on $1_J$, so evaluation recovers the middle polynomial. After applying the raising factor, project onto the part of first charge $\beta$ in the induction basis. By \eqref{induction} this gives the action of the raising element on the vacuum of $P_b$. In the reduction to Hall lifts, any term whose right factor has positive total charge in the shifted algebra has smaller total charge in the first factor. As before, evaluation on the vacuum is injective on the finite span for sufficiently large $b$.

We have obtained an element of $P_b(\beta)\otimes J\otimes P_t(\alpha)^*$ by applying three injective linear maps to the chosen tensor component. Their tensor product is injective, proving both independence and separation. Finally $P_bP_t\simeq P_{b+t}$ by two applications of \eqref{induction}, since $\sigma_b\sigma_t=\sigma_{b+t}$ and the other operators agree on the vacuum and hence on raising words. Thus finite dimensionality of the elementary sources suffices.
\end{proof}

\begin{cor}\label{cor:rc-geometric-halves}
The algebra generated by raising correspondences on the sum of all one-source representations is $\HH$, and the algebra of lowering correspondences is $\HH^{\opp}$.
\end{cor}
\begin{proof}
The polynomial degree bound in the proof of Theorem~\ref{thm:rc-pbw} shows that evaluation on a suitable source vacuum is injective on any given finite-dimensional subspace of $\HH$. The perfect pairings of Proposition~\ref{source} give the assertion for lowering.
\end{proof}

\subsection{Verma modules and the vacuum quotient}

For $c\in\ZZ^n$, the \emph{Verma module} $\Delta_g(c)$ is the $\mathcal Y_g$-module generated by a vector $v$ of charge $c$ and degree zero with defining relations $F_{i,k}v=H_{i,r}v=0$ for all $i,k,r$. Here individual charge spaces may be infinite dimensional. Let $\iota$ be the anti-involution of $\mathcal Y_g$ that fixes the power sums and interchanges raising and lowering operators. By Section~\ref{sec:rc-def}, the defining relations are preserved when we reverse paths and interchange these operators.

\begin{prop}\label{prop:rc-verma}
The map $x\mapsto E(x)v$ identifies $\HH$ with $\Delta_g(c)$ as a left Hall module. There is a unique bilinear form with $(v,v)=1$, distinct charges orthogonal, and $(xu,w)=(u,\iota(x)w)$ whenever both sides are defined. It is symmetric, pairs opposite degrees and has radical equal to the unique maximal graded submodule.
\end{prop}
\begin{proof}
By Theorem~\ref{thm:rc-pbw}, the relations on $v$ annihilate precisely the span of ordered tensors with a nonconstant middle monomial or nonzero lowering charge. The rightmost generator of each such monomial annihilates $v$. Conversely, appending a lowering mode to an ordered tensor preserves the order. On appending a power sum and commuting it to the middle, every term either still has a lowering mode or contains that power sum in the middle. Thus the raising algebra acts freely on $v$. In particular the charge-$c$ space is a line.

For $xv,yv$ of equal charge, define $(xv,yv)$ to be the coefficient of $v$ in $\iota(x)yv$. This coefficient is independent of the lift of $xv$, since a raising operator on the left cannot produce a vector of charge $c$, and every power sum annihilates the charge-$c$ space. The formula gives contravariance and uniqueness. The constant term in the triangular decomposition is invariant under $\iota$, giving symmetry. The coefficient can be nonzero only in total degree zero.

The radical is a proper graded submodule by contravariance and normalization. A graded submodule not contained in it has a charge-homogeneous vector pairing nontrivially with some raising word on $v$. Applying the adjoint lowering word gives a nonzero multiple of $v$, since the result lies in the vacuum charge. Such a submodule is the whole module.
\end{proof}

\subsection{Comparison with quiver Yangians}

Use the vertex order $1<\cdots<n$. On a vector of charge $d$ define
\[ \widetilde E_{i,k}=(-1)^{\sum_{j<i}d_j} E_{i,k},\qquad \widetilde F_{i,k}=(-1)^{1+\sum_{j\le i}d_j} F_{i,k},\qquad \Psi_i(z)=(-1)^{d_i}R_i(z). \]
To see how the first sign changes the Hall product, set $\chi(\alpha,\beta)=(-1)^{\sum_{i>j}\alpha_i\beta_j}$. For $x\in\HH_\alpha$ define $\widetilde E(x)|_{M_d}=\chi(\alpha,d)E(x)|_{M_d}$. Bimultiplicativity gives
\[ \widetilde E(x)\widetilde E(y)=\chi(\alpha,\beta)\widetilde E(xy)\qquad(y\in\HH_\beta). \]
In the symmetric coordinates of Section~\ref{sec:rc-def} the twisted product is the signed spherical product of \cite[(1.3)--(1.4)]{Xing} at zero arrow weights. The symmetric generator $(-x_{i,1})^k$ goes to $u_{i,k}$ under our substitution. Since our quiver is finite, ordered and loopless, \cite[Theorem~A]{Xing} over $\CC$ identifies this algebra with the restricted positive half of the quiver Yangian at these weights. For the mixed relation, direct substitution gives
\[ \widetilde F_{i,l}\widetilde E_{j,k}+\widetilde E_{j,k}\widetilde F_{i,l}=\delta_{ij}[z^{-k-l-1}]\Psi_i(z). \]
This anticommutator relates our conventions to the shifted current presentations in \cite{GLY}. Divide each $\Psi_i(z)$ by its signed leading monomial and take the formal logarithm. The coefficients of $z^{-r}$ form the column vector $-BH_r/r$, with $H_r=(H_{j,r})_j$. Thus the series recover all power sums for invertible $B$. When $B$ is singular, the missing directions already affect extensions of the unit (Section~\ref{sec:rc-homological}). The identification with the restricted Yangian concerns only the positive half.

\section{Simple current representations}\label{sec:current-simples}

Throughout this section we allow auxiliary representations and take the graded transpose separately in each charge. We call a charge $d$ \emph{occupied} if its charge space is nonzero. The set of occupied charges is the \emph{support}.

For $a,b\in\N^n$, recall that the sink $L(a)$ has weight $a$ and the source $P_b$ has weight $-b$. Their vacua are the distinguished vectors of charge and degree zero. In charge $d$ the two orders of the product give $q^{a\cdot d}P_b(d)$ for $P_bL(a)$ and $q^{-a\cdot d}P_b(d)$ for $L(a)P_b$. Right multiplication by $L(a)$ increases the lowering indices in color $i$ by $a_i$, whereas left multiplication increases the raising indices by $a_i$. We use this difference to construct the simple representations.

\begin{thm}[Classification of simple objects]\label{prop:current-simple}
For $g=a-b$ there is a unique intertwiner
\[ \theta_{a,b}\colon P_b L(a)\longrightarrow L(a)P_b \]
sending the vacuum of $P_bL(a)$ to that of $L(a)P_b$. Its image $S_g$ is simple and depends up to isomorphism only on $g$. Every finite-dimensional simple is a grading shift and a charge translate of exactly one $S_g$ of finite total dimension.
\end{thm}
\begin{proof}
By \eqref{induction}, the vacuum generates $P_bL(a)$ under raising, with defining relations $E_{i,k+b_i}1=0$ for $k\ge0$. Indeed the last factor of each nonempty Hall word is a single mode, so these modes generate $\HH_+$ as a left ideal. The same relations hold on the vacuum of $L(a)P_b$, since $E_{i,k+a_i+b_i}1=0$ in $P_b$. Thus there is a unique $\HH$-module map sending one vacuum to the other. It preserves degree because the vacua have the same degree and the products have the same weight. The power sums and lowering operators kill both vacua. Commuting them through raising words proves that the map intertwines them as well.

By Proposition~\ref{pairprop}, $L(a)P_b$ is the graded transpose of $P_bL(a)$. A nonzero vector of fixed charge in $L(a)P_b$ pairs nontrivially with some raising word on the vacuum of $P_bL(a)$. The adjoint lowering word therefore carries the vector to a nonzero multiple of the vacuum. Every nonzero subrepresentation of $L(a)P_b$ consequently contains the subrepresentation generated by the vacuum. This proves simplicity of the image.

The defining relations of the vacuum make the image a simple quotient of $\Delta_g(0)$. Proposition~\ref{prop:rc-verma} proves that this quotient depends only on $g$.

For a finite-dimensional simple of weight $w$, choose an occupied charge $c$ minimizing $|c|$ and a nonzero vector of highest degree in the charge space at $c$. All lowering modes and power sums kill it. By simplicity this vector generates the representation. By Theorem~\ref{thm:rc-pbw} its images under raising words span the representation. Hence every occupied charge belongs to $c+\N^n$ and the space in charge $c$ is a line. Left multiplication by $D_{-c}$ takes weight $w$ to $g=w+Bc$, subtracts $c$ from each charge and adds the same degree shift $-w\cdot c$ everywhere. After normalizing the degree at charge zero we obtain the simple quotient above. This also proves uniqueness.
\end{proof}

In particular $P_b=S_{-b}$ and $L(a)=S_a$. Each $S_g$ is isomorphic to its graded transpose. Indeed by finite dimensionality in each charge, taking annihilators shows that the transpose is simple, and it has the same least charge and vacuum degree. For shifts and charge translates of the $S_g$, the weight, least charge and vacuum degree determine the isomorphism class.

\subsection*{The geometric realization}
For $d\in\N^n$ let $X_{a,b}(d)$ be the smooth moduli space of representations generated by a framing line, with $b_i$ arrows from the line to $i$ and $a_i$ arrows in the reverse direction. We quotient by changes of basis only at the original vertices. Define the following integer, which is the complex dimension when the space is nonempty.
\[ D_{a,b}(d)=h(d,d)+(a+b)\cdot d-\sum_i d_i^2 . \]
We assign zero cohomology to the empty space. We write $c_{B,g}(d)=\sum_s q^s\dim (S_g)_{d,s}$ for the graded dimension of the charge-$d$ space of $S_g$.

\begin{thm}[Cohomology of a framed quiver]\label{prop:current-thom}
For $a-b=g$ the space $(S_g)_{d,s}$ is isomorphic to
\[ \im\bigl(H_c^{D_{a,b}(d)+s}(X_{a,b}(d))\longrightarrow H^{D_{a,b}(d)+s}(X_{a,b}(d))\bigr). \]
\end{thm}
\begin{proof}
Write $X=X_{0,b}(d)$ and let $\VV_i$ be its tautological bundle at vertex $i$. Generation is independent of the arrows into the framing line. Hence $X_{a,b}(d)$ is the total space of the bundle $\bigoplus_i(\VV_i^*)^{\oplus a_i}$ over $X$, of rank $a\cdot d$.

Under the identifications of the two products with $P_b$ as charge-graded spaces, $\theta_{a,b}$ sends a raising word applied to the vacuum to the vector obtained by increasing every index of color $i$ by $a_i$ before applying the word. By the line correspondence of Section~\ref{geom}, this amounts to multiplication by $\prod_i c_{d_i}(\VV_i)^{a_i}$, where $c_j$ denotes the $j$-th Chern class. Indeed each inserted line contributes its first Chern class to the power $a_i$. Their product is the pullback of the indicated class on the final space, so the projection formula applies to each word. The multiplier is $(-1)^{a\cdot d}$ times the Euler class of the bundle above.

Proposition~\ref{source} identifies $P_b(d)$ with the image of $H_c^*(X)\to H^*(X)$. Under the Thom isomorphism on compactly supported cohomology and restriction to the zero section on ordinary cohomology, the map for the total space is the map for $X$ followed by multiplication by this Euler class. To check the grading, let $r=a\cdot d$. A class in degree $D_{0,b}(d)+s-r$ on $X$ has corrected degree $s$ in $P_bL(a)$. Multiplication by the Euler class takes it to degree $D_{0,b}(d)+s+r=D_{a,b}(d)+s$, as required.
\end{proof}

Thus the graded image in Theorem~\ref{prop:current-thom} depends on the framing only through $a-b$. For the related statement about images of multiplication by Euler classes on perverse cohomology, see \cite[Proposition~4.2]{Fei} with the arrows reversed.

\section{Finiteness and supports of simple representations}\label{sec:rc-finite}

Fix $g\in\ZZ^n$ and let $v_0$ be the vacuum of $S_g$. Write $V_d=(S_g)_d$, taking $V_d=0$ outside $\N^n$, and set $\gamma_i(d)=g_i+(Bd)_i$. We first compute the spaces $V_d$ from the current relations. Then we give a criterion for finite dimensionality and describe the support geometrically for acyclic quivers.

\subsection*{The contravariant form}
By Proposition~\ref{prop:rc-verma} and Theorem~\ref{prop:current-simple}, the contravariant form on $\Delta_g(0)$ descends to a perfect symmetric form on each $V_d$, pairing opposite degrees. It is characterized by
\[ (E_{i,k}u,v)=(u,F_{i,k}v),\qquad (H_{i,r}u,v)=(u,H_{i,r}v),\qquad (v_0,v_0)=1 . \]
To evaluate the form on two raising words, we move the adjoint of the first word through the second using \eqref{mixed} and evaluate on the vacuum. On the free span of raising words of charge $d$, the radical is precisely the space of linear relations among their values on $v_0$. Indeed, these vectors span $V_d$, and the form on $V_d$ is nondegenerate.

For each $d\in\N^n$ we can bound the indices of the words needed in this calculation. Define $\ell(0)=0$ and for $d\ne0$ let
\[ \ell(d)=\min_{i:\,d_i>0}\bigl(\ell(d-e_i)+1+\gamma_i(d-e_i)\bigr). \]
This is the minimum formal degree among raising words of charge $d$ with all indices zero. A word whose indices sum to $k$ has degree at least $\ell(d)+2k$. Any vector of degree greater than $-\ell(d)$ pairs trivially with every word. Hence words with $k>-\ell(d)$ act by zero on $v_0$. Let $G_g(d)$ be the \emph{Gram matrix} on the remaining words, taking the empty matrix when there are none. Then
\[ \dim V_d=\operatorname{rank}G_g(d). \]
The submatrix pairing words of degree $s$ with words of degree $-s$ has rank equal to the dimension in degree $s$. All entries can be computed over $\QQ$, since each coefficient of \eqref{R} uses only finitely many power sums.

\subsection*{Recursion by total charge}
We can reduce the size of the calculation by choosing a basis at each \emph{level} $m=|d|$ before passing to the next. For a formal variable $u$, define $\Lambda_{i,t}$ by
\[ \sum_{t\ge0}\Lambda_{i,t}u^t=\exp\left(-\sum_{j=1}^n\sum_{r\ge1}B_{ij}H_{j,r}u^r/r\right),\qquad \Lambda_{i,t}=0\ \text{for }t<0 . \]
For an occupied charge $d$ let $T(d)$ be the largest degree in $V_d$. At any positive level we represent a vector $v$ by the column $(F_{i,l}v)_{i,l}$ of its images under the lowering operators.

\begin{prop}\label{prop:rc-recursion}
Suppose that for all charge spaces through level $m$ we know bases obtained by applying raising words to $v_0$, as well as the matrices of the currents between these spaces. For a basis vector $v\in V_d$ of degree $s$ at level $m$, the column of $E_{j,k}v$ has entries
\begin{equation}\label{eq:rc-column}
 F_{i,l}E_{j,k}v=E_{j,k}F_{i,l}v+
 \delta_{ij}\eps_i(d)\Lambda_{i,k+l+1+\gamma_i(d)}v .
\end{equation}
For each color $j$ it suffices to consider the union of the following two finite sets.
\begin{enumerate}
\item The indices $k$ such that $E_{j,k}$ is nonzero on a basis vector occurring in some $F_{i,l}v$.
\item The indices $0\le k\le \lfloor(T(d)-s)/2\rfloor-1-\gamma_j(d)$.
\end{enumerate}
For each charge and degree at level $m+1$, a maximal linearly independent family of these columns, taken over all predecessor charges, determines a basis.
\end{prop}
\begin{proof}
The joint lowering map $v\mapsto(F_{i,l}v)_{i,l}$ is injective at positive levels, since a vector in its kernel pairs trivially with every nonempty raising word. Equation~\eqref{eq:rc-column} is the mixed commutator. Its first term uses only the known matrices. In the second term $\Lambda_{i,t}$ has degree $2t$, so $0\le 2t\le T(d)-s$ is necessary for a nonzero contribution. This gives the stated bound on $k$ and a finite bound on $l$ for each $k$. Only finitely many $l$ occur in the first term by the preceding step.

Generation by the vacuum implies that the columns span the image of the joint lowering map. We express each column in the chosen basis to recover the raising matrices. The chosen columns themselves give the lowering matrices. To apply $H_{i,r}$ to a basis vector, we sum over all ways of increasing one index of color $i$ in its word by $r$. We evaluate the resulting words using the raising matrices. On a new basis vector of charge $d'$ and degree $s'$ we need only consider $2r\le T(d')-s'$. This proves the recursion starting from the vacuum.
\end{proof}

\begin{thm}[Finiteness criterion]\label{thm:rc-finite}
For each weight $g$ the following are equivalent.
\begin{enumerate}
\item $S_g$ is finite dimensional.
\item For some $m\ge1$, all $G_g(d)$ with $|d|=m$ have rank zero.
\item The recursion of Proposition~\ref{prop:rc-recursion} reaches an empty level.
\end{enumerate}
Every $S_g$ is finite dimensional if and only if the $n$ elementary sources $P_{e_i}=S_{-e_i}$ are finite dimensional. More generally, let $b_i=\max(0,-g_i)$. If $P_{e_i}$ is finite dimensional whenever $b_i>0$, then
\[ \dim S_g\le\prod_{i:\,b_i>0}(\dim P_{e_i})^{b_i},\qquad \max_{V_d\ne0}|d|\le\sum_{i:\,b_i>0} b_i\max_{P_{e_i}(d)\ne0}|d| . \]
Both bounds are equalities for $g=-b$. We use the empty product $1$ and the empty sum $0$.
\end{thm}
\begin{proof}
A raising word of length $k$ passes through every level from $0$ to $k$. Since these words generate $S_g$, an empty level forces all subsequent levels to be empty. Each level is finite dimensional, so the Gram formula and the recursion give the equivalences.

The isomorphism $P_bP_c\simeq P_{b+c}$ used in the proof of Theorem~\ref{thm:rc-pbw} is given explicitly as a map of left $\HH$-modules by
\[ \HH\otimes_{\sigma_b,\HH}\bigl(\HH/\HH\sigma_c(\HH_+)\bigr)\longrightarrow\HH/\HH\sigma_{b+c}(\HH_+),\qquad x\otimes y\longmapsto x\sigma_b(y), \]
with inverse $x\mapsto x\otimes1$. Indeed $\sigma_b\sigma_c=\sigma_{b+c}$, so the defining ideal on the right maps to zero by the balancing relation. The two maps preserve the vacuum and intertwine the other currents by commuting them through raising words. The product filtration therefore gives
\[ \dim P_{b+c}(d)=\sum_{d'+d''=d}\dim P_b(d')\dim P_c(d'') . \]
This formula holds charge by charge even for infinite-dimensional sources. For finite-dimensional factors, total dimensions multiply and maximal levels add, proving both equalities for $P_b$. By Theorem~\ref{prop:current-simple}, $S_g$ is the image of a map from $P_bL(g+b)$, whose charge spaces have the same dimensions as those of $P_b$. This proves the bounds and the criterion for all $S_g$ to be finite dimensional.
\end{proof}

An empty level proves finite dimensionality. To prove that infinitely many levels are occupied we can sometimes use the following lower bound along a single color.

\begin{lem}\label{lem:rc-string}
If $V_d\ne0$ and $m=-\gamma_i(d)>0$, fix all coordinates other than $i$ and let $a$ be the least occupied $i$-coordinate on this line. Then every $i$-coordinate from $a$ through $a+m$ occurs. At $a+t$ the dimension is at least $\binom mt$.
\end{lem}
\begin{proof}
At the least coordinate $a$, choose a nonzero vector $v$ of largest degree. All power sums and all $F_{i,l}$ kill it. Since $B_{ii}=0$, the exponent $\gamma_i$ is constant along this line, and the power sums in the exponential for color $i$ commute with every $E_{i,k}$. On a vector of charge $d'$ obtained by applying a raising word of color $i$ to $v$, the commutator $[F_{i,l},E_{i,k}]$ acts by $\eps_i(d')\delta_{k+l,m-1}$.

For $0\le t\le m$, apply to $v$ the products of $t$ raising modes with strictly increasing indices from $\{0,\ldots,m-1\}$. To isolate one such product, apply the $t$ lowering modes with indices $m-1-k$ as $k$ ranges over the indices in that product. The commutator formula gives $\pm v$ for that product and zero for all the others. This proves the dimension bound.
\end{proof}

\begin{example}[Directed cycles]\label{ex:rc-cycles}
Consider a directed cycle of length $n\ge3$ with one arrow at each step. For a single framing arrow to $i$, a generated representation of total dimension $m>0$ has a basis given by the first $m$ successive path vectors from the frame. Indeed the first linear dependence would make the preceding span invariant under every arrow. Thus there is only one possible charge at level $m$. Number the basis vectors from $1$ to $m$. The image of the last vector is an arbitrary linear combination of the vectors numbered $m+1-jn$ for $1\le j\le\lfloor m/n\rfloor$, all at the next vertex of the cycle. These coordinates identify the moduli space with $\CC^{\lfloor m/n\rfloor}$. The same formula gives a point at $m=0$.

The map from compactly supported to ordinary cohomology of affine space vanishes in positive complex dimension. By Theorem~\ref{prop:current-thom}, $P_{e_i}$ has a one-dimensional space concentrated in degree zero at each level from $0$ to $n-1$ and vanishes at all higher levels. Thus $\dim P_{e_i}=n$ and every $S_g$ is finite dimensional.

Now take a directed triangle $1\to2\to3\to1$ with four arrows on each side, and $g=-e_1$. Starting from the vacuum, successively use Lemma~\ref{lem:rc-string} in colors $1,2,3,1,2,3,\ldots$, replacing the $i$-coordinate at each step by $a+m$ in the notation of the lemma. The first new coordinate is $1$, and the second is at least $4$. If the last two values are $u,v$ with $v\ge2u$, the next color has $-\gamma_i(d)=4(v-u)-g_i\ge2v$. The lemma supplies a coordinate at least $2v$ with the others fixed. This constructs infinitely many occupied charges of $S_{-e_1}$.
\end{example}

\subsection*{Support for an acyclic quiver}
Suppose that $Q$ is acyclic. For $c\in\N^n$ let $M_c$ be the direct sum of the vertex projectives with multiplicities $c_i$. At $j$ it has a basis consisting of $c_i$ copies of each path from $i$ to $j$, including paths of length zero. The arrow maps append the corresponding arrow. These representations are finite dimensional.

Write $g=a-b$ with $a,b\in\N^n$. Following \cite{DF}, choose a \emph{general} morphism $f:M_a\to M_b$, meaning one in a suitable nonempty Zariski open subset of the morphism space, and let $U=\operatorname{coker} f$.

When $a$ and $b$ have disjoint supports, the support criterion below also follows from \cite[Theorem~9.1]{Fei} by duality on the opposite quiver. There the quotient by the annihilator of the Euler class is identified with the monodromy invariants in the cohomology of a quiver Grassmannian. We give a direct proof for arbitrary $a,b$.

\begin{thm}\label{thm:rc-acyclic}
The support of $S_g$ is the set of dimension vectors of quotients of $U$. In particular $S_g$ is finite dimensional with greatest charge $p=(\dim U_i)_i$ in the componentwise order, and its charge space at $p$ is a line in degree zero.
\end{thm}
\begin{proof}
For each charge $d$, the variety $X=X_{0,b}(d)$ parametrizes quotients of $M_b$ of dimension vector $d$. Evaluation on paths gives the quotient map, and the length-zero paths recover the framing. Thus $X$ is a closed incidence variety of invariant kernels in a product of Grassmannians, hence projective. It is smooth by Section~\ref{geom} and, when nonempty, irreducible as the quotient of an open subset of an affine space. Only finitely many $d$ occur.

Let $\VV_i$ be the quotient bundles on $X$. By the Euler class calculation of Theorem~\ref{prop:current-thom}, $V_d$ is the image of multiplication on $H^*(X)$ by the top Chern class of $\mathcal E=\bigoplus_i\VV_i^{\oplus a_i}$, up to a grading shift. Dualizing the bundle only changes the sign of this class.

A morphism $f$ is specified by the images of the length-zero generators, so composition with the universal quotient gives a section of $\mathcal E$. This linear family spans every fiber. Write $T=\operatorname{Hom}_Q(M_a,M_b)$. The universal zero locus is the kernel bundle of $T\otimes\mathcal O_X\to\mathcal E$, hence smooth of dimension $\dim X+\dim T-\operatorname{rank}\mathcal E$ for nonempty $X$. If its projection to $T$ is not dominant we may avoid the closure of the image. Otherwise apply generic smoothness in characteristic zero \cite[Corollary~III.10.7]{Hart} to this projection. A general section has either empty zero locus or a smooth zero locus of codimension $\operatorname{rank}\mathcal E$. We may impose this condition at every $d$ at once.

By the universal property of the cokernel, a family of quotients lies in the zero locus precisely when it factors through $U$. Its class is the top Chern class by transversality, and a nonempty such locus has nonzero class by integration against a suitable power of an ample class. Hence multiplication has nonzero image exactly when the locus is nonempty.

At $d=p$ the only quotient of $U$ is $U$ itself, giving a single reduced point. Thus $\dim X=\operatorname{rank}\mathcal E=a\cdot p$, and the image is the line spanned by the point class. Its degree is $2\dim X-D_{a,b}(p)=0$.
\end{proof}

We can compute the greatest charge directly. In the path bases assign independent variables to the images of the generators of $M_a$ and extend along paths. Subtracting the ranks of the resulting vertex matrices over the rational function field from the corresponding dimensions of $M_b$ gives $p$. For $a=0$ this reduces to counting paths, and for $b=0$ only the vacuum remains.

\subsection*{Deciding finite dimensionality}

For acyclic $Q$ the calculation above gives the last occupied level $|p|$. For an arbitrary quiver, Theorem~\ref{thm:rc-finite} gives a procedure that terminates precisely when $S_g$ is finite dimensional.

\begin{question}\label{q:rc-decision}
Is there an algorithm that, given a skew-symmetric integral matrix $B$ and a weight $g\in\ZZ^n$, decides whether $S_g$ is finite dimensional?
\end{question}

Equivalently, can we compute for every pair $(B,g)$ an integer $L(B,g)\ge0$ that bounds the last occupied level whenever $S_g$ is finite dimensional? With such a bound we need only test level $L(B,g)+1$. Conversely, a decision algorithm would let us run the recursion to completion in the finite-dimensional case and return zero in the other case.

For the four-arrow triangle in Example~\ref{ex:rc-cycles}, the inequality $v\ge2u$ between successive coordinates is preserved at each application of Lemma~\ref{lem:rc-string}. Whenever $S_g$ is infinite dimensional, can one find a finite system of such inequalities that forces unbounded growth?

\section{Reversing the quiver}\label{sec:rc-reversal}

Write $Q^{\opp}$ for the quiver obtained by reversing all arrows, so its signed arrow matrix is $-B$. Superscripts $B$ and $-B$ will distinguish the two choices of quiver. Define $C_B$ on graded spaces by keeping the weight and degree and changing charge $d$ to $-d$. On a vector of charge $d$ in the original representation, set
\begin{equation}\label{eq:rc-reverse}
 H'_{i,r}=-H_{i,r},\qquad
 E'_{i,k}=(-1)^{h(e_i,d)}F_{i,k},\qquad
 F'_{i,k}=-(-1)^{h(d,e_i)}E_{i,k}.
\end{equation}
These operators have the required degrees since $g+(-B)(-d)=g+Bd$ and $B_{ii}=0$. On morphisms $C_B$ leaves the underlying linear map unchanged.

\begin{prop}\label{prop:rc-reverse}
The formulas \eqref{eq:rc-reverse} define an exact covariant equivalence $C_B:\mathcal R_B\to\mathcal R_{-B}$. For $b\in\N^n$ there are natural isomorphisms
\[ C_B(L(b)M)\simeq C_B(M)L(b),\qquad C_B(M L(b))\simeq L(b)C_B(M) . \]
\end{prop}
\begin{proof}
The power-sum commutators follow by changing the sign of $H$. We suppress mode indices in the sign computations. For distinct colors $i,j$, the two products $F'_i E'_j$ and $E'_j F'_i$ acquire the same extra sign $(-1)^{P_{ji}}$ from the change of the intermediate charge, so they agree. In one color, reversing raising and lowering changes the sign of the commutator, cancelled by the minus sign in $F'_i$. The remaining sign is $(-1)^{(Bd)_i}$, exactly the ratio $\eps_i^{-B}(-d)/\eps_i^B(d)$. The exponentials agree because both $B$ and $H$ change sign.

It remains to verify the Hall relations, including relations of arbitrary length. For a word of colors $i_1,\ldots,i_m$, the alternating polynomial of the reversed word in $\HH_B$ differs from that of the original word in $\HH_{-B}$ by
\[ (-1)^{\sum_{a<b}(\delta_{i_ai_b}+P_{i_b i_a})} . \]
Reversing the word reverses both the order of the roots within each color and the signs of the differences in the product. Each mode index stays attached to its original root. On a vector of charge $d$, the product of the signs in the formulas for $E'$ has exponent
$h(\alpha,d)-\sum_{a<b}P_{i_a i_b}$, where $\alpha=\sum_a e_{i_a}$. Combining the two signs gives an exponent modulo two depending only on $\alpha,d$, since each pair contributes $\delta_{i_ai_b}+P_{i_ai_b}+P_{i_bi_a}$. Thus a raising relation for $Q^{\opp}$ gives a relation among lowering words for $Q$.

For a lowering word we compare its polynomial in $\HH_B$ with the polynomial of the reversed word in $\HH_{-B}$. The sign relating them now has exponent $\sum_{a<b}(\delta_{i_ai_b}+P_{i_a i_b})$, while the product of the signs in the formulas for $F'$ has exponent $m+h(d,\alpha)+\sum_{a<b}P_{i_b i_a}$. Again the sum depends only on $\alpha,d$.

The composite $C_{-B}C_B$ negates both mode families and fixes the power sums. Multiplication by $(-1)^{|d|}$ identifies it with the identity.

In $L(b)M$, Lemma~\ref{lem:rc-single} shifts the raising indices by $b_i$ and the degree at charge $d$ by $-b\cdot d$. Reversal changes the raising shift into a lowering shift, and $-b\cdot d$ is precisely the degree correction for right multiplication by $L(b)$ at charge $-d$. The charge of the sink is zero, so the signs in \eqref{eq:rc-reverse} agree. Thus the identity on underlying spaces gives the first natural isomorphism. Starting with $M L(b)$ exchanges the roles of raising and lowering and reverses both degree corrections, giving the second isomorphism. Neither argument requires a monoidal structure on $C_B$.
\end{proof}

\begin{thm}[Greatest charge]\label{thm:rc-extrema}
If $S_g^B$ is finite dimensional, its support has a greatest charge $p$ in the componentwise order. The charge space at $p$ is a line in degree zero. The simple $S_{g+Bp}^{-B}$ for the opposite quiver is finite dimensional with the same greatest charge $p$, and
\[ c_{B,g}(d)=c_{-B,g+Bp}(p-d) . \]
We take graded dimensions outside the support to be zero. In particular $g\mapsto g+Bp$ gives a bijection between the sets of weights indexing finite-dimensional simples with vacuum of charge and degree zero for the two quivers.
\end{thm}
\begin{proof}
The simple $C_B(S_g^B)$ has a least charge by Theorem~\ref{prop:current-simple}. Its negative $p$ is the greatest charge in the original representation. The space at $p$ is a line. Its degree is zero because graded transpose negates the degree and fixes $S_g^B$ up to isomorphism. Translating the new least charge $-p$ to zero gives weight $g+Bp$ and relative charge $p-d$ with no change of relative degree. This proves the formula. The original least charge zero corresponds to the greatest charge $p$ after reversal and translation. Applying the result with $-B$ gives the inverse.
\end{proof}

In view of Theorem~\ref{prop:current-thom}, this is also a symmetry of the graded images of compactly supported cohomology. Both the quiver and the weight change under the symmetry.

\section{Characters and extremal constituents}\label{sec:rc-characters}

Let $\Gamma=\ZZ^n\oplus\ZZ^n$ and let $\omega$ be the skew form in \eqref{shift}. The \emph{quantum torus} $\mathbb T_\omega$ is the twisted group ring with basis $Z^x$, $x\in\Gamma$, over $\ZZ[q^{\pm1}]$ and multiplication $Z^x Z^y=q^{\omega(x,y)}Z^{x+y}$. For $M\in\Rep$ of weight $g$, define its \emph{character} by
\[ \operatorname{ch} M=\sum_{d,s}q^s\dim M_{d,s}\,Z^{(g,d)} . \]
We extend the character by addition over weights. Graded transpose corresponds to the involution on $\mathbb T_\omega$ which inverts $q$, fixes each basis monomial and reverses multiplication. The Grothendieck group $K_0(\Rep)$ is an algebra over $\ZZ[q^{\pm1}]$ by biexactness of fusion and the action of grading shifts.

Let $\mathcal F_B=\{g\in\ZZ^n:\dim S_g<\infty\}$. For $g\in\mathcal F_B$, write $p(g)$ for the greatest charge from Theorem~\ref{thm:rc-extrema}. Write $\operatorname{supp} M$ for the support of $M$. By a \emph{constituent} we mean a simple factor in a composition series, including its grading shift.

\begin{thm}\label{thm:rc-character}
The character induces an injective algebra homomorphism $K_0(\Rep)\to\mathbb T_\omega$ intertwining graded transpose with the involution. In addition we have the following assertions.
\begin{enumerate}
\item The invertible objects are the shifts of the translation lines $D_c$. For $M$ of weight $g$ we have $D_cM\simeq q^{2g\cdot c}MD_c$.
\item The set $\mathcal F_B$ is an additive submonoid containing $\N^n$. If $g,h\in\mathcal F_B$, then $S_{g+h}$ occurs with multiplicity one and no degree shift in $S_g S_h$. All other constituents have nonzero least charge in $\N^n$. In particular
\[ \operatorname{supp}S_{g+h}\subseteq\operatorname{supp}S_g+\operatorname{supp}S_h,\qquad p(g+h)\le p(g)+p(h). \]
\item For $g,h\in\mathcal F_B$, the space of $S_gS_h$ at charge $p(g)+p(h)$ is a line in degree $\omega((g,p(g)),(h,p(h)))$. Exactly one composition factor contributes at this charge.
\end{enumerate}
\end{thm}
\begin{proof}
Additivity follows from degreewise exactness, and Theorem~\ref{main} gives multiplicativity. Transpose reverses degrees. In a finite relation between the characters of simples shifted to have degree zero at their least charges, fix a weight and choose a minimal element among the least charges of the simples occurring at that weight. By Theorem~\ref{prop:current-simple} only one such simple contributes to that charge, and the coefficient there is one. Its Laurent polynomial coefficient in the relation must therefore vanish. Repeating this argument proves independence. The simple classes give a basis over $\ZZ[q^{\pm1}]$ by finite length and the absence of shift periodicity.

Theorem~\ref{main} also gives $\dim(MN)=\dim M\dim N$. An invertible object must be a line, and for a line of weight $g$ and charge $d$ the mixed relation forces $g+Bd\ge0$. For an invertible line, applying this inequality to its inverse gives $-g-Bd\ge0$. Thus $g=-Bd$, and the inverse of $q^sD_d$ is $q^{-s}D_{-d}$. For $D_cM$ and $MD_c$ the charge and weight translations agree and their degree shifts are $g\cdot c$ and $-g\cdot c$. The rule of Lemma~\ref{lem:rc-single} places the constant sign $\eps_i(c)$ on raising in the first product and on lowering in the second. Rescaling $M_d$ by $\prod_i\eps_i(c)^{d_i}$ identifies them after the indicated shift.

By additivity, a composition series expresses the character as a sum of simple characters with nonnegative multiplicities. At charge zero in $S_g S_h$ only the two vacua contribute. Exactly one constituent therefore has this charge, which must be its least charge, and its degree there is zero. It is $S_{g+h}$. Since $S_a=L(a)$ for $a\ge0$, the assertion about the monoid follows. The support of the product is the Minkowski sum by Theorem~\ref{main}. Its greatest charge has only the decomposition $p(g)+p(h)$, giving the last assertion by the same reasoning.
\end{proof}

Theorem~\ref{prop:current-thom} gives the simple characters. To find the graded composition multiplicities in a product, successively subtract the character of a simple at a minimal charge, weighted by its graded multiplicity. Each step decreases the remaining total dimension.

\subsection*{Finiteness for the opposite quiver}

Theorem~\ref{thm:rc-extrema} identifies $\mathcal F_B$ with $\mathcal F_{-B}$ by a change of weight. We show that if one of these sets is the whole lattice, so is the other. The key is a uniform bound on the variation of the greatest charge between neighboring weights. We first explain how such a bound lets us find a point in the image with all coordinates negative. Closure under addition then gives surjectivity.

\begin{lem}\label{lem:rc-lattice}
Let $T:\ZZ^n\to\ZZ^n$ be an injective Lipschitz map that fixes $\N^n$ pointwise. If its image is closed under addition, then $T$ is surjective.
\end{lem}
\begin{proof}
Let $L$ be a Lipschitz constant for the supremum norm. Extend $T$ to a continuous map $F:\mathbb R^n\to\mathbb R^n$ by interpolation on each unit lattice cube, affine in each coordinate separately. The interpolations agree on common faces, and $F$ is the identity on the nonnegative orthant. For $x$ in a cube and any vertex $v$ of that cube we have
\[ \|F(x)-T(v)\|_\infty\le L . \]
Indeed $F(x)$ is a convex combination of the vertex images, whose pairwise distances are at most $L$. By injectivity only finitely many lattice points map into any bounded set. Thus the inverse image under $F$ of a compact set is closed and lies in finitely many cubes. In particular $F$ is proper.

Extend $F$ by fixing infinity to a continuous map of the one-point compactification $S^n$. Choose $y\in\mathbb R^n$ with every coordinate greater than $L+1$. If $F(x)=y$, every vertex of a cube containing $x$ maps into $\N^n$. Each such vertex is fixed, since its image is fixed and $T$ is injective. Hence $x=y$. The unique preimage of $y$ has local degree $+1$ because $F$ is the identity near $y$. By \cite[Proposition~2.30]{Hatcher} the map of $S^n$ has degree one. It is surjective, since a map missing a point would factor through a contractible space.

Take $x$ with $F(x)=-y$. For any vertex $v$ of a cube containing $x$, every coordinate of $w=T(v)$ is strictly negative. Given $z\in\ZZ^n$, choose an integer $k\ge1$ with $z-kw\in\N^n$. Both $kw$ and $z-kw$ belong to the image of $T$, so $z$ does too.
\end{proof}

\begin{thm}\label{thm:rc-opposite}
All elementary sources for $Q$ are finite dimensional if and only if all elementary sources for the opposite quiver are finite dimensional. In this case the change of weight $g\mapsto g+Bp(g)$ is a bi-Lipschitz bijection of $\ZZ^n$.
\end{thm}
\begin{proof}
Suppose that the elementary sources for $Q$ are finite dimensional. By Theorem~\ref{thm:rc-finite} we have $\mathcal F_B=\ZZ^n$. Theorem~\ref{thm:rc-extrema} gives a bijection $T_B(g)=g+Bp(g)$ from $\ZZ^n$ onto $\mathcal F_{-B}$. It fixes $\N^n$ since $S_a=L(a)$ for $a\ge0$. By Theorem~\ref{thm:rc-character} the image is closed under addition and $p$ is componentwise subadditive. Thus
\[ -p(h-g)\le p(g)-p(h)\le p(g-h) . \]
Choose $C$ bounding $\|p(\pm e_i)\|_\infty$ for all $i$. By subadditivity $\|p(u)\|_\infty\le C\|u\|_1$ for all $u\in\ZZ^n$. Since $\|u\|_1\le n\|u\|_\infty$, both $p$ and $T_B$ are Lipschitz. Lemma~\ref{lem:rc-lattice} gives $\mathcal F_{-B}=\ZZ^n$. Interchanging the quivers proves the converse and gives the same Lipschitz conclusion for the inverse $T_{-B}$.
\end{proof}

\section{Extensions and finite-dimensional quotients}\label{sec:rc-homological}

\subsection{Parity and finite support}

We use Yoneda extensions throughout. For a fixed weight $g$ define
\[ \eta_g(d)=|d|+g\cdot d+h(d,d)\pmod 2 . \]
The difference $\eta_g(d+e_i)-\eta_g(d)$ equals $1+g_i+(Bd)_i$ modulo two. Thus every object splits canonically according to the parity of $s-\eta_g(d)$ on $M_{d,s}$. This decomposition applies to extensions as well as to objects.

For a finite set of bidegrees $\Sigma\subseteq\ZZ^n\times\ZZ$, let $\Rep(g;\Sigma)$ denote the full subcategory of representations $M$ of weight $g$ with $M_{d,s}=0$ for $(d,s)\notin\Sigma$. It is a \emph{Serre subcategory}, meaning that it is closed under subobjects, quotients and extensions. Use vertices $(d,s)\in\Sigma$ and all generating arrows of $\mathcal Y_g$ between them, with source and target degrees as prescribed in Definition~\ref{def:cat}. Impose every relation of $\mathcal Y_g$ at every starting degree, interpreting any path leaving $\Sigma$ as zero. Write $A(g;\Sigma)$ for the resulting path algebra with relations.

\begin{prop}\label{prop:rc-window}
The algebra $A(g;\Sigma)$ is finite dimensional. The category of its finite-dimensional left modules is equivalent to $\Rep(g;\Sigma)$. For fixed finite-dimensional $M,N$ of weight $g$, the natural map
\[ \varinjlim_{\Sigma}\operatorname{Ext}^r_{A(g;\Sigma)}(M,N)\longrightarrow\operatorname{Ext}^r_{\Rep}(M,N) \]
is an isomorphism for every $r\ge0$. Here $\Sigma$ runs over finite sets containing the charge and degree pairs of $M,N$, with transition maps induced by extension by zero. For $r=0,1$ the union of those pairs already suffices.
\end{prop}
\begin{proof}
Only finitely many generating arrows remain since their degrees grow with their indices. To obtain a spanning set of paths of bounded length, apply Theorem~\ref{thm:rc-pbw} before setting the vertex idempotents outside $\Sigma$ to zero. Along each surviving ordered path we first apply lowering modes, then power sums, then raising modes. The numbers of lowering and raising modes are each bounded by the range of total charges in $\Sigma$. The number of power sums is at most half the range of degrees. This proves finite dimensionality. The vertex idempotents recover the decomposition of a module into bidegrees, giving the claimed equivalence.

Project each extension to its weight-$g$ summand. Projection is exact and gives a map of extensions fixing both ends. Projecting every comparison map likewise reduces any zigzag between weight-$g$ extensions to that weight. All middle terms of a fixed extension have their degrees and charges in a common finite set. The same holds for the finitely many objects of a zigzag identifying two extensions. These two observations prove surjectivity and injectivity. In a short exact sequence the bidegrees occurring in the middle term are exactly those occurring in either end term.
\end{proof}

\subsection{Representations supported at a single charge}

At charge $d$ write $\lambda=g+Bd$. A nonzero object concentrated there requires $\lambda\ge0$, by the leading terms of \eqref{R}. For such $\lambda$, let $T(g,d)$ denote the line in degree zero with all operators zero. Recall that $H_r$ is the column of power sums of index $r$, and let $u$ be a formal variable. In $\mathcal P[[u]]$ define
\[ C_i(u)=\exp\left(-\sum_{r>0}(BH_r)_i u^r/r\right),\qquad \mathcal P_\lambda=\mathcal P\big/\big([u^r]C_i(u):r>\lambda_i,\ 1\le i\le n\big). \]

\begin{prop}\label{prop:rc-cartans}
The Serre subcategory generated by the shifts of $T(g,d)$ is equivalent to the category of finite-dimensional graded modules over $\mathcal P_\lambda$. If $B$ is invertible this ring is a polynomial algebra on the coefficients $[u^r]C_i(u)$ for $1\le r\le\lambda_i$, with degrees $2r$. For arbitrary $B$ the ring at $\lambda=0$ is
\[ \operatorname{Sym}\left(\bigoplus_{r\ge1}(\ker B)^*_{2r}\right), \]
where the subscript indicates degree. In particular on the subcategory generated by shifts of the unit, fusion is the ordinary tensor product with each generator $x$ acting as $x\otimes1+1\otimes x$.
\end{prop}
\begin{proof}
At a single charge the relations are exactly those defining $\mathcal P_\lambda$. The degree filtration of a finite-dimensional graded module over this ring has successive quotients annihilated by all positive-degree generators. For invertible $B$ the change from the $H_r$ to the coefficients of the $C_i$ is triangular with invertible diagonal matrices $-B/r$. At $\lambda=0$ take the formal logarithm of $C_i(u)=1$. This imposes exactly $BH_r=0$ for every $r$. For $g=d=0$, Lemma~\ref{lem:rc-single} identifies fusion with the stated tensor product, with no degree shift.
\end{proof}

\begin{thm}\label{thm:rc-extensions}
Let $T=T(g,d)$ and $T'=T(g,d')$ be lines of the same weight, and set $\lambda=g+Bd$. For $s\in\ZZ$ we have
\[
\operatorname{Ext}^1_{\Rep}(T,q^s T')\simeq
\begin{cases}
 \{v\in\CC^n:(Bv)_i=0\text{ if }\lambda_i<r\},
       &d'=d,\quad s=2r,\ r>0,\\
 \CC,& d'=d\pm e_i,\quad s=1+\lambda_i,\\
 0,&\text{otherwise}.
\end{cases}
\]
Lines of different weights have no extensions. In particular
$\operatorname{Ext}^1_{\Rep}(\mathbf1,q^{2r}\mathbf1)\simeq\ker B$ for every $r>0$.
\end{thm}
\begin{proof}
Choose a splitting of the extension as a sequence of bigraded vector spaces. Each current generator maps the chosen lift of $T$ into $q^sT'$ and annihilates $q^sT'$. Thus all products of two current generators vanish. The relation $[H_{i,1},E_{i,k}]=E_{i,k+1}$ and its lowering analogue force every mode of positive index to vanish. A mode of index zero can act nontrivially precisely in the second case, since $B_{ii}=0$ and the series on both lines have no negative powers. There are no linear relations in either Hall algebra among its single modes.

When $d'=d$, a power sum $H_{i,r}$ can act nontrivially only if $s=2r>0$. In this case write $v_i$ for the matrix entry of $H_{i,r}$ from the lift of $T$ to $q^sT'$. The corresponding entry of $[u^r]C_i(u)$ is $-(Bv)_i/r$, where $v=(v_i)_i$. The relations in Proposition~\ref{prop:rc-cartans} give exactly the first case. In both cases the matrix entries are independent of the lift and add under Baer sum. Decomposition by weight proves the remaining assertion.
\end{proof}

\subsection{Self-extensions of a simple}

The power sums on a lift of the vacuum determine a self-extension, even when the simple has many occupied charges. For $r\ge1$ define
\[ W_r(g)=\{v\in\CC^n:(Bv)_i=0\text{ for every }i\text{ with }|g_i|<r\}. \]

\begin{thm}\label{thm:rc-self}
Suppose $S_g$ is finite dimensional. A nonsplit extension of $S_g$ by $q^s S_g$ can occur only for $s=2r$ with $r$ a positive integer. For these shifts the action of the power sums on a lift of the vacuum gives natural inclusions
\[ \ker B\ \subseteq\ \operatorname{Ext}^1_{\Rep}(S_g,q^{2r} S_g)\ \subseteq\ W_r(g). \]
Thus the extension space is $\ker B$ for $r>\max_i |g_i|$. The second inclusion is an equality for every $r>0$ if $g\ge0$ or $g\le0$.
\end{thm}
\begin{proof}
\emph{The vacuum map.} In an extension of $S_g$ by $q^sS_g$, let $\widetilde u$ be a homogeneous lift of the quotient vacuum and let $u'$ be the vacuum of the submodule. All lowering modes annihilate $\widetilde u$. If every power sum does too, the submodule generated by $\widetilde u$ has only the line $\CC\widetilde u$ at charge zero by triangular decomposition. Its intersection with the given simple submodule is therefore zero. It maps onto the simple quotient, so the extension splits.

A nonsplit extension consequently requires $s=2r>0$. Write $H_{j,r}\widetilde u=v_j u'$. The entries of $v=(v_j)_j\in\CC^n$ are independent of the lift and add under Baer sum. The splitting argument gives an injective linear map from the extension space to $\CC^n$. If $v\in\ker B$, use the direct sum action and add to $H_{j,r}$ the map $v_j\id$ from the quotient copy into the shifted copy. These additions commute with all generators and leave \eqref{R} unchanged, proving the first inclusion.

\emph{The upper bound.} Let $m_i=\max(0,-g_i)$ and $m=(m_i)_i$. By the presentation of $P_m$ and Theorem~\ref{prop:current-simple}, $E_{i,k}$ annihilates the vacuum of $S_g$ for $k\ge m_i$. By transposition $F_{i,l}$ vanishes on $(S_g)_{e_i}$ for $l\ge m_i$. Therefore $F_{i,l}E_{i,k}\widetilde u=0$ for $k,l\ge m_i$, since $E_{i,k}\widetilde u$ lies in the submodule and $F_{i,l}$ annihilates this vector. If $r>|g_i|$, choose $k,l\ge m_i$ with $k+l+1=r-g_i$. The mixed commutator on $\widetilde u$ gives $-(Bv)_i u'/r=0$, as claimed.

\emph{Sources and sinks.} For $g\ge0$ equality follows from Theorem~\ref{thm:rc-extensions}. Now suppose $g=-b\le0$. We construct a family of sources with arbitrary monic framing polynomials of degrees $b_i$. Take independent parameters $y_{i,j}$ for $1\le j\le b_i$. We form a product in a fixed order, with one source $P_{e_i}$ for each parameter $y_{i,j}$. For a polynomial $f(z)=\sum_k f_k z^k$, write $u_i(f)=\sum_k f_k u_{i,k}$. Over the parameter ring the resulting $\HH$-module is
\[ \HH\big/\HH\,\sigma_D(\HH_+),\qquad D_i(z)=\prod_{j=1}^{b_i}(z-y_{i,j}),\qquad \sigma_D(u_i(f))=u_i(D_i f), \]
where we have extended scalars on $\HH$. Indeed the equivariant induction formula of Corollary~\ref{cor:rc-induction} composes the shifts by multiplying their polynomials. By Theorem~\ref{flat} the module is free over the parameter ring, with fiber $P_b$ at the origin.

In each charge choose a homogeneous basis of $P_b$ consisting of raising words on the vacuum and apply the same words to the vacuum of the family. These vectors span by the graded Nakayama lemma, since the cokernel is bounded below and vanishes modulo the positive-degree parameters. They form a basis by equality of ranks. In particular every charge absent at the origin is absent throughout the family.

The action matrices in this basis are symmetric in the parameters of each color. Indeed permutations preserve the quotient presentation and fix the chosen words. The vacuum and the mixed series with framing factors $1/D_i(z)$ determine the other actions on these words. By the fundamental theorem of symmetric polynomials the matrices and their identities are defined over the polynomial ring in the coefficients of the $D_i$.

For $v\in W_r(-b)$ take the ring $A=\CC[\xi]/(\xi^2)$ of dual numbers with $\deg\xi=2r$. We can now specialize the coefficients directly, setting
\[ D_i(z)=z^{b_i}+\frac{(Bv)_i}{r}\xi z^{b_i-r}, \]
where we omit the second term for $r>b_i$, in which case $(Bv)_i=0$. Write $H^0$ for the resulting power sums. Replace $H^0_{j,r}$ by $H^0_{j,r}+v_j\xi\,\id$, leaving the other operators unchanged. The resulting series \eqref{R} agrees with the mixed commutator of the specialized family, since
$D_i(z)^{-1}=z^{-b_i}\exp(-(Bv)_i\xi/(rz^r))$.
The power-sum commutators are unchanged. The resulting free $A$-module reduces to $P_b$, and multiplication by $\xi$ identifies $q^{2r}P_b$ with the kernel of reduction. On the lifted vacuum $\widetilde u$ we have $H_{j,r}\widetilde u=v_j\xi\widetilde u$, proving surjectivity.
\end{proof}

\begin{cor}\label{cor:rc-selfdims}
If $B$ is nonsingular and $S_g$ is finite dimensional with $g=\pm b$ for some $b\ge0$, then $\sum_{s\in\ZZ}\dim\operatorname{Ext}^1_{\Rep}(S_g,q^s S_g)=\sum_i b_i$. If $B$ is singular, every simple has nonzero first extensions by infinitely many shifts.
\end{cor}
\begin{proof}
For nonsingular $B$ the dimension of $W_r(\pm b)$ is the number of $i$ with $b_i\ge r$. Sum over $r$. For singular $B$ use the first inclusion in Theorem~\ref{thm:rc-self} and the exact equivalences given by shifts and charge translations.
\end{proof}

\subsection{Self-extensions at mixed weights}

When $g$ has entries of both signs, the second inclusion in Theorem~\ref{thm:rc-self} can be strict. We determine its image by deforming the contravariant form.

Fix $r>0$ and $v\in\CC^n$, and write $A=\CC[\xi]/(\xi^2)$ with $\deg\xi=2r$. Over $A$ take the Verma module of weight $g$ with a vacuum $u$ of charge and degree zero subject to $F_{i,k}u=0$ and $H_{j,l}u=\delta_{lr}v_j\xi u$. By Theorem~\ref{thm:rc-pbw}, this module is free on $u$ over $\HH\otimes_\CC A$. To compute the action on $u$ from the triangular decomposition, we discard every term containing a lowering mode and evaluate the middle polynomial at the prescribed eigenvalues.

The coefficient of $u$ in $\iota(x)yu$ defines the form on $xu,yu$ of equal charge as in Proposition~\ref{prop:rc-verma}. Indeed, the operator $H_{j,l}-\delta_{lr}v_j\xi$ annihilates the charge-zero subspace $Au$. Evaluation of the middle polynomial is invariant under $\iota$, so the form is symmetric. It is $A$-bilinear and has values of degree equal to the sum of the degrees of its arguments.

Assume $\mathcal S=\operatorname{supp} S_g$ is finite and define its \emph{outer boundary} by
\[ \partial\mathcal S=\{d+e_i:d\in\mathcal S,\ d+e_i\notin\mathcal S\} . \]
For each $d\in\mathcal S\cup\partial\mathcal S$, use the function $\ell$ of Section~\ref{sec:rc-finite} and form the Gram matrix on raising words of charge $d$ whose indices sum to at most $r-\ell(d)$. Write this matrix as $G^0_d+\xi G^1_d(v)$. Its first-order term $G^1_d(v)$ is linear in $v$.

\begin{prop}\label{prop:rc-tangent}
Under the vacuum map of Theorem~\ref{thm:rc-self}, the image of $\operatorname{Ext}^1_{\Rep}(S_g,q^{2r}S_g)$ consists of the vectors $v\in\CC^n$ satisfying
\[ x^{\tr}G^1_d(v)y=0\quad\text{for }x,y\in\ker G^0_d,\qquad d\in\mathcal S\cup\partial\mathcal S . \]
For fixed $\mathcal S$ these are finitely many linear conditions, obtained by taking bases of the kernels.
\end{prop}
\begin{proof}
All omitted words pair to zero even over $A$. In fact their degree exceeds $2r-\ell(d)$, while every word has degree at least $\ell(d)$. The only possible degrees of nonzero entries of the form are zero and $2r$.

\emph{Necessity.} In an extension with middle object $M$, let $\xi$ act by projecting to $S_g$, shifting by $2r$ and including the shifted copy in $M$. This map commutes with all currents and has kernel equal to its image. Homogeneous lifts of a basis of $S_g$, together with their images under $\xi$, thus form a basis over $\CC$, so $M$ is free over $A$. A homogeneous lift of the vacuum generates $M$ under the currents over $A$, by reduction modulo $\xi$ and the relation $\xi^2=0$. Thus $M$ is a quotient of the deformed Verma module.

Identify a coefficient vector $y\in\ker G^0_d$ with its linear combination of words. Applied to the lifted vacuum it gives a vector in $\xi M_d$. For $x\in\ker G^0_d$, the adjoint $\iota(x)$ annihilates $(M/\xi M)_d$ by nondegeneracy of the form on $(S_g)_d$. It therefore vanishes on $\xi M_d$ as well. The vacuum coefficient of $\iota(x)y$ is zero in $A$ since the lifted vacuum spans a free $A$-line. Its coefficient of $\xi$ gives the required equation.

\emph{Sufficiency.} Quotient the deformed Verma module by the radical of its $A$-valued form, a submodule by contravariance. For $d\in\mathcal S\cup\partial\mathcal S$, the charge-$d$ space of this quotient is isomorphic to the image of the Gram matrix. Indeed, the pairing defines a map from the free $A$-module on the selected words to its $A$-dual with that matrix. Its kernel is the preimage of the radical because all omitted words pair to zero.

Choose a graded complement of $\ker G^0_d$ and list a basis of the complement before a basis of the kernel. By the stated equations the matrix has the form
\[ \begin{pmatrix} U & \xi V \\ \xi V^{\tr} & 0 \end{pmatrix},\qquad U\bmod\xi\ \text{invertible}. \]
The matrix $U$ is invertible over $A$, and eliminating the off-diagonal blocks leaves the lower right block zero since $\xi^2=0$. The resulting matrix is $\operatorname{diag}(U,0)$. Its image is a free direct summand, so formation of the image commutes with reduction modulo $\xi$. The ordinary Gram calculation now identifies the reduction with $(S_g)_d$ by the images of the same words.

In particular the quotient vanishes on $\partial\mathcal S$. A raising word reaching a charge outside $\mathcal S$ must pass through this boundary at its first exit. Thus the quotient vanishes outside $\mathcal S$. Its reduction is $S_g$, and multiplication by $\xi$ identifies $q^{2r}S_g$ with the kernel of reduction. This gives the desired extension.
\end{proof}

\begin{example}\label{ex:rc-mixed}
For $1\to2$ and $g=(-1,1)$, the simple $S_g$ has a basis consisting of the vacuum $u$ and a vector $w$ at charge $e_1$, both in degree zero. The only nonzero actions of the generators on this basis are $E_{1,0}u=w$ and $F_{1,0}w=u$. Indeed these formulas satisfy the relations and give a simple representation. Here $W_1(g)=\CC^2$.

Set $r=1$. In an extension by $q^2S_g$, take a lifted vacuum $u$ with $H_{j,1}u=v_j\xi u$ and take $w=E_{1,0}u$. Then $F_{1,0}w=u$. The map $F_{1,0}$ identifies the free $A$-module $Aw$ with $Au$. Thus the coefficient of $z^{-2}$ in $R_1(z)$ gives $E_{1,1}u=-v_2\xi w$. The power-sum commutator gives $H_{1,1}w=(v_1-v_2)\xi w$. On $w$ the series $R_2(z)$ has leading exponent zero. All raising and lowering operators of color two vanish, so its coefficient of $z^{-1}$ must vanish. This gives $v_1=v_2$.

Conversely for $v_1=v_2=a$ take the free $A$-module with basis $u,w$. Keep the actions of $E_{1,0}$ and $F_{1,0}$ and set
\[ E_{1,1}u=-a\xi w,\qquad F_{1,1}w=-a\xi u,\qquad H_{1,1}u=a\xi u,\qquad H_{2,1}=a\xi\,\id . \]
All unspecified actions are zero. The series $R_1(z)$ acts by $z^{-1}-a\xi z^{-2}$ on $u$ and by its negative on $w$, while $R_2(z)$ is polynomial on both lines. Their negative-power coefficients give the required mixed commutators. Commuting $H_{1,1}$ with $E_{1,0}$ and $F_{1,0}$ gives $E_{1,1}$ and $-F_{1,1}$, and all other commutators of power sums with modes vanish. Each raising or lowering word of length at least two acts by zero. Hence this extension space is precisely the diagonal line. All other shifts give zero by Theorem~\ref{thm:rc-self}.
\end{example}

\subsection{Projectives in the finite-dimensional category}

Each category $\Rep(g;\Sigma)$ has enough projectives and injectives by Proposition~\ref{prop:rc-window}. We now consider the ambient category.

\begin{thm}\label{thm:rc-projectives}
If $B$ is singular or some $P_{e_i}$ is finite dimensional, the category $\Rep$ has no nonzero projective or injective object.
\end{thm}
\begin{proof}
It suffices to rule out projectivity of a nonzero $M$ in a single weight. If $0\ne v\in\ker B$, choose $r$ so large that $H_{j,r}$ is zero on $M$ for every $j$. On $M\oplus q^{2r}M$ use the direct sum action except for $H_{j,r}$, to which we add $v_j$ times the identity from the first copy to the second. These additions commute with the other operators and leave the series unchanged. This gives a nonsplit extension of $M$ by $q^{2r}M$, since the image of a section of the first projection cannot lie in the common kernel of the $H_{j,r}$.

Suppose next that $P_{e_i}$ is finite dimensional. For $b=m e_i$, the quotient map $P_bL(b)\to\mathbf1$ in Theorem~\ref{prop:current-simple} induces an epimorphism $P_bL(b)M\to M$. Both objects are finite dimensional since $P_b\simeq P_{e_i}^{\,m}$.

Choose an occupied $d$ minimizing $|d|$ and a nonzero $v\in M_d$. Only the vacuum of $P_b$ contributes to the product at $d$, so the epimorphism there is an isomorphism. A section must carry $v$ to $1\otimes v'$ for some $0\ne v'\in (L(b)M)_d$. By the induction basis \eqref{basis} and Lemma~\ref{oneside}, applying the chosen Hall lifts to this vector produces $\dim P_b$ independent vectors. They would all lie in the image of the section. Yet $\dim P_b=(\dim P_{e_i})^m\ge2^m$, since the vacuum of $P_{e_i}$ and its image under $E_{i,0}$ are nonzero and have distinct charges. For large $m$ this exceeds $\dim M$.

Every projective decomposes into projective weight summands. The assertion for injectives follows from transpose.
\end{proof}

\section{Duality and rigidity}\label{sec:current-duals}

A \emph{dual pair} $(U,V)$ consists of two objects with an evaluation $UV\to\mathbf1$ and a coevaluation $\mathbf1\to VU$ satisfying both triangle identities. Thus $U$ is a \emph{left dual} of $V$, and $V$ a \emph{right dual} of $U$. We call a category \emph{rigid} when every object has both duals. This notion of duality is separate from the graded transpose $M^\dagger$, which exists for every $M\in\Rep$. We suppress the associators and the identity morphisms on unchanged factors.

\subsection{Dual pairs and subquotients}

\begin{lem}\label{lem:current-pair}
If $b\in\N^n$ and $P_b$ is finite dimensional, then $(P_b,L(b))$ is a dual pair.
\end{lem}
\begin{proof}
Factor $\theta_{b,b}$ of Theorem~\ref{prop:current-simple} through its image $S_0=\mathbf1$ to obtain the evaluation and coevaluation. Since $P_b$ and $L(b)$ have nonnegative charges, the charge-zero space of any product of these objects identifies canonically with the tensor product of their vacuum lines. Indeed the filtration by the total charge of the first factor in Sections~\ref{cut} and~\ref{descent} has only one step there. On this step fusion of maps agrees with the ordinary tensor product of maps, compatibly with the associator. The evaluation sends the tensor product of the vacua to $1$, and the coevaluation sends $1$ to their tensor product in reverse order. The two triangle composites thus fix the vacua. The vacua generate the two objects, so both composites are identities.
\end{proof}

The next lemma gives a one-sided version of the kernel and cokernel argument for rigid objects in \cite[proof of Proposition~3.3.2]{CEOP}. We include the proof because we will use the two sides separately.

\begin{lem}\label{lem:current-closure}
In an abelian monoidal category with a biexact product, the objects with left duals are closed under taking kernels, cokernels and images of maps between them. The same holds separately for right duals. If all simple objects have both duals, so does every subquotient of a finite-length object having both duals.
\end{lem}
\begin{proof}
Let $f:A\to B$ be a morphism of objects with left duals. Write $K=\ker f$ and $C=\operatorname{coker}({}^{\vee}f)$, where ${}^{\vee}f:{}^{\vee}B\to{}^{\vee}A$ is the morphism induced by $f$ on the left duals. Exactness and adjunction give natural isomorphisms
\begin{align*}
 \operatorname{Hom}(X,KY)
 &\simeq \ker\bigl(\operatorname{Hom}(X,AY)\longrightarrow\operatorname{Hom}(X,BY)\bigr)\\
 &\simeq \ker\bigl(\operatorname{Hom}({}^{\vee}A X,Y)\longrightarrow
                 \operatorname{Hom}({}^{\vee}B X,Y)\bigr)
 \simeq \operatorname{Hom}(CX,Y).
\end{align*}
These isomorphisms commute with tensoring a morphism on the right by an identity. The original duality isomorphisms have this property, and the factorizations through kernels and cokernels are unique. In particular the unit at $X$ corresponds to $\id_{CX}$, obtained by tensoring $\id_C$ with $\id_X$ on the right. The counit at $Y$ likewise corresponds to $\id_{KY}$. Thus both transformations are obtained by right tensoring their components at $\mathbf1$. The adjunction identities at $\mathbf1$ give the triangle identities for the dual pair $(C,K)$. Reversing the product proves the assertion for kernels of maps between objects with right duals.

Apply the right-dual assertion for kernels to ${}^{\vee}f$. The objects ${}^{\vee}A,{}^{\vee}B$ have right duals $A,B$ by definition. The right dual map of ${}^{\vee}f$ identifies with $f$, so $\ker({}^{\vee}f)$ is a left dual of $\operatorname{coker} f$. Interchanging left and right gives the dual statement. Images are kernels of cokernel maps.

Now let $A'\subset A$, with $A$ of finite length and having both duals. Lift a composition series of $A/A'$ to a filtration from $A'$ to $A$. Each term below $A$ is the kernel of a surjection from the next larger term onto a simple object. Thus $A'$ has both duals. The cokernel assertion gives the claim for all subquotients.
\end{proof}

\begin{prop}\label{prop:current-rigid-test}
Suppose each $P_{e_i}$ is finite dimensional and each $P_{e_i}$ and $L(e_i)$ has both duals. Then $\Rep$ is rigid.
\end{prop}
\begin{proof}
We have $P_bP_c\simeq P_{b+c}$ by the proof of Theorem~\ref{thm:rc-finite}, and $L(a)L(a')\simeq L(a+a')$ by Lemma~\ref{lem:rc-single}. Translation lines are invertible. Thus every product of sources, sinks and translation lines is finite dimensional and has both duals. Theorem~\ref{prop:current-simple} and Lemma~\ref{lem:current-closure} give both duals for every simple. By the presentation theorem of Section~\ref{all} each finite-dimensional representation is a subquotient of a finite sum of shifts of such products. Finite sums and shifts preserve dualizability, so another application of Lemma~\ref{lem:current-closure} completes the proof.
\end{proof}

\subsection{A finiteness criterion for rigidity}

For $b\in\N^n$ write $Q_b=C_{-B}(P_b^{-B})$ whenever the source for the opposite quiver is finite dimensional. This representation has weight $-b$, greatest charge zero and a line of degree zero at that charge.

\begin{thm}[Rigidity criterion]\label{thm:rc-rigid}
The line $L(b)$ has a left dual precisely when $P_b^B$ is finite dimensional, in which case its left dual is $P_b^B$. It has a right dual precisely when $P_b^{-B}$ is finite dimensional, in which case its right dual is $Q_b$. In particular
\[ \mathcal R_B\text{ is rigid}\quad\Longleftrightarrow\quad\dim P_{e_i}^B<\infty\quad\text{for every }i. \]
\end{thm}
\begin{proof}
\emph{Necessary conditions for the duals of $L(b)$.} The coevaluation of any left dual $D$ gives a nonzero map $\mathbf1\to L(b)D$. By Proposition~\ref{prop:rc-adjunction} this gives a nonzero map $P_b^B\to D$, using the adjunction on presented objects. It is injective by simplicity. The coevaluation of any right dual $D'$ gives a nonzero map $\mathbf1\to D'L(b)$. Apply Proposition~\ref{prop:rc-reverse} and the same argument in the opposite quiver to obtain an injection $P_b^{-B}\to C_B(D')$.

\emph{Construction of the duals.} Lemma~\ref{lem:current-pair} gives the left dual when $P_b^B$ is finite dimensional. When $P_b^{-B}$ is finite dimensional, apply $C_{-B}$ to the maps of that lemma for the opposite quiver. By the formulas for sinks in Proposition~\ref{prop:rc-reverse}, we obtain nonzero maps $e:L(b)Q_b\to\mathbf1$ and $\eta:\mathbf1\to Q_bL(b)$.

Write $L=L(b)$ and $U=Q_b$. By exactness and simplicity of the unit, $L\eta$ is injective and $eL$ is surjective. As $L$ is a line of charge zero, the filtration in Theorem~\ref{main} gives $\dim(LUL)_0=\dim U_0=1$. The two maps are therefore isomorphisms at charge zero, so their composite is a nonzero scalar on $L$. Rescale $\eta$ so that this scalar is one. The composite $(Ue)(\eta U)$ in the second triangle identity acts by a scalar on the simple object $U$. We have
\[ e\,(LUe)(L\eta U)=e\,(eLU)(L\eta U)=e . \]
The first equality holds because we can evaluate disjoint pairs in either order. The second uses the triangle identity on $L$. Since $e\ne0$, the second scalar is also one.

\emph{Rigidity of the category.} If $\Rep$ is rigid, the left duals of $L(e_i)$ give the required finiteness. Conversely suppose the elementary sources for $Q$ are finite dimensional. Theorem~\ref{thm:rc-opposite} gives the same conclusion for the opposite quiver. By Theorem~\ref{thm:rc-finite} every source in either orientation is now finite dimensional. Every $P_b^B$ has a right dual, every $Q_b$ has a left dual, and the lines $L(a)$ have both.

For right duals, realize $S_g^B$ for $g=a-b$ as the image of $P_b^BL(a)\to L(a)P_b^B$. The source and target of this map have right duals, so its image does by Lemma~\ref{lem:current-closure}. Charge translations and shifts preserve dualizability because they are products with invertible objects.

For left duals, apply the exact functor $C_{-B}$ to the map with image $S_{a-b}^{-B}$ in Theorem~\ref{prop:current-simple}. By Proposition~\ref{prop:rc-reverse} the resulting simple is the image of $L(a)Q_b\to Q_bL(a)$. Both objects have left duals, so Lemma~\ref{lem:current-closure} gives a left dual of the image. By Theorem~\ref{thm:rc-extrema} these simples account for all simple objects up to shifts and charge translations. In particular every $P_{e_i}^B$ has both duals. Proposition~\ref{prop:current-rigid-test} completes the proof.
\end{proof}

\begin{cor}\label{cor:rc-examples}
The category is rigid for an acyclic quiver and for a directed cycle with one arrow at each step. For the directed triangle with four arrows at each step no elementary sink has a left or a right dual.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:rc-rigid} together with Theorem~\ref{thm:rc-acyclic} and Example~\ref{ex:rc-cycles} in both orientations, permuting vertices in the two cyclic cases.
\end{proof}

In the rigid cases Theorem~\ref{thm:rc-projectives} rules out all nonzero projectives and injectives. In the four-arrow example the induction functors of Proposition~\ref{prop:rc-adjunction} still exist on presented objects, even though each $\Ind_{e_i}$ sends the unit to an infinite-dimensional representation.

\section{Rational intertwiners, heads and socles}\label{sec:rc-r}

Let $M,N\in\Rep$. Translating the two factors independently gives two families $M(u)N(v)$ and $N(v)M(u)$ over $\CC[u,v]$. We will identify these families away from the diagonal $u=v$ by an explicit rational intertwiner. For nonzero $M,N$, setting $v=0$ and taking the leading Laurent coefficient at $u=0$ gives a homogeneous intertwiner from $MN$ to $NM$. We use this morphism to describe simple subobjects and quotients and to determine the maps between the two products. For quiver Hecke modules compare \cite[Lemma~3.1, Theorem~3.2, Proposition~3.8 and Corollary~3.9]{KKKO}. Here we obtain the required inclusions of subobjects by comparing two filtrations on a triple product.

\subsection*{The multiplier in split coordinates}

We work one weight at a time and extend the construction by direct sums. Suppose $M,N$ have weights $g,h$, respectively. With $u,v$ of degree two as in \eqref{translate}, write $t=u-v$ and invert $t$.

On $M_d\otimes N_e$ we use formal lists of roots $X_i,Y_j$ centered at $u,v$. The following convention gives meaning to products over these lists even for negative charges. For $r>0$, the power sums of $x-u$ over $X_i$ and of $y-v$ over $Y_j$ stand for the original operators $H^M_{i,r}$ and $H^N_{j,r}$. The zeroth power sums stand for $d_i,e_j$. For instance, if $m\in\ZZ$, then
\[ \prod_{x\in X_i}(x-v)^m=t^{m d_i}\exp\left(m\sum_{r\ge1}\frac{(-1)^{r-1}H^M_{i,r}}{r t^r}\right). \]
For the product of $(x-y)^m$ over $X_i,Y_j$, first extract the scalar $t^{m d_i e_j}$. Expand the sum of the logarithms $m\log(1+((x-u)-(y-v))/t)$ by the binomial theorem, substitute the power sums and exponentiate. A constant sign in a product over all pairs of roots occurs with exponent $d_i e_j$. All expansions terminate because the power sums commute and have strictly positive degrees on finite-dimensional spaces.

Define an invertible operator on this summand by
\begin{equation}\label{eq:rc-mult}
 C_{M,N}=
 \prod_{i,\ x\in X_i}(x-v)^{h_i}
 \prod_{j,\ y\in Y_j}(y-u)^{-g_j}
 \prod_{i,j}\prod_{x\in X_i,\ y\in Y_j}
       (-1)^{\delta_{ij}+P_{ji}}(x-y)^{B_{ij}} .
\end{equation}
Let $\tau$ interchange the two tensor factors. We write $s$ for normalized restriction and for the maps it induces on subquotients as in Proposition~\ref{prop:rc-product}.

\begin{prop}[Rational intertwiners]\label{prop:rc-interchange}
The formula
\[ \mathbf R_{M,N}(u,v)=s_{N(v),M(u)}^{-1}\,\tau C_{M,N}\,s_{M(u),N(v)}\colon M(u)N(v)\longrightarrow N(v)M(u) \]
defines a natural isomorphism of degree zero over $\CC[u,v,t^{-1}]$, with inverse $\mathbf R_{N,M}(v,u)$. These intertwiners satisfy the Yang--Baxter equation. For a third object $V$, translate $M$ by $u$ and both $N,V$ by $v$. Write $1_X$ for the identity of $X$ and use $\otimes$ for fusion of morphisms. Suppressing associators and parameters, we have
\begin{equation}\label{eq:rc-block}
\begin{aligned}
 \mathbf R_{M,NV}&=(1_N\otimes\mathbf R_{M,V})
                         (\mathbf R_{M,N}\otimes1_V),\\
 \mathbf R_{NV,M}&=(\mathbf R_{N,M}\otimes1_V)
                         (1_N\otimes\mathbf R_{V,M}).
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
\emph{Intertwining.} The degree of \eqref{eq:rc-mult} is $2\omega((g,d),(h,e))$. This compensates for the sign change in \eqref{shift} when we reverse the factors. The operator commutes with the total power sums. Adding a root $x$ of color $i$ to the first factor multiplies it by $R_i^{N(v)}(x)$. Adding $y$ of color $j$ to the second multiplies it by $R_j^{M(u)}(y)^{-1}$. For the latter identity we use
\[ (-1)^{\delta_{ij}+P_{ji}}(x-y)^{B_{ij}}=(-1)^{\delta_{ij}+P_{ij}}(y-x)^{-B_{ji}} . \]
These substitutions follow from \eqref{mixed} as operator identities. Moving the centered power sum of index $r$ past $E_i^u$ adds $(z-u)^r$, and moving it past $F_i^u$ subtracts the same power. For every polynomial $f$ we have
\[ E_i^u((z-u)^k f(z))=E_i(z^k f(z+u))=0 \qquad(k\gg0), \]
with a bound independent of $f$ by finite dimensionality and the degrees of the original modes. The same holds for $F_i^u$ and at the other center. We may thus truncate every substitution in centered variables, including the expansions of inverse factors. The identities hold for signed charges as well, since adding a root increases the zeroth power sum by one.

The two factors just computed are exactly those needed to interchange the raising terms in \eqref{coproduct}. Removing a root gives inverse factors and interchanges the lowering terms. This proves the intertwining assertion. Naturality follows from the power-sum formula and naturality of normalized restriction. The sign identity above also shows that the multipliers for the two orders are inverse to each other after permuting the tensor factors.

\emph{Three factors.} When three parameters are distinct, refinement gives common split coordinates. The two ways of reversing the three factors use the multiplier for each pair exactly once. They agree because all multipliers commute, which proves the Yang--Baxter equation. It remains to justify grouping two factors at the same parameter. We give the details for $N,V$ with respective weights $h,k$. By simultaneous translation take the centers of $M,N,V$ to be $t,0,\eta$, respectively, and work over $\CC[t,t^{-1}][[\eta]]$.

First consider the right sides of \eqref{eq:rc-block} with these three centers. Before setting $\eta=0$, fuse each intertwiner with the identity on the remaining factor. Proposition~\ref{prop:rc-product} applies because the source and target of each intertwiner have the same framing factor. The only inverted differences are $t$ and $t-\eta$, both units in the completed ring. These composites are therefore regular at $\eta=0$.

For the left sides we use normalized restriction only for the cut separating $M$ from $G=N(0)V(\eta)$. In the logarithmic expansions we use the power sums of $G$ centered at zero. At a root $x$ of color $i$ in $M$, the framing factor of $G$ is $x^{h_i}(x-\eta)^{k_i}$, expanded about $\eta=0$. The intertwiner in the opposite direction uses its reciprocal. To see convergence, choose a homogeneous basis of $G$ over $\CC[\eta]$ by lifting a homogeneous basis at zero. The lifts form a basis by the graded Nakayama lemma and equality of ranks, since $G$ is finite locally free and bounded below in degree. Let $D$ be the difference between the largest and smallest basis degrees. A product of power sums of total index $r$ has degree $2r$, so every entry belongs to
\[ \eta^{\max(0,\lceil r-D/2\rceil)}\CC[\eta] . \]
The centered power sums on $M$ have bounded total index in every nonzero product. Thus only finitely many terms contribute modulo any fixed power of $\eta$.

After inverting $\eta$ we may compare term by term in the split coordinates for $G$. The change of basis and its inverse have bounded pole orders in $\eta$ because $G$ has finite rank. The power sum of index $r>0$ and color $j$ becomes
\[ H^N_{j,r}\otimes1+1\otimes\sum_{l=0}^r\binom rl\eta^{r-l}H^V_{j,l} . \]
By the binomial theorem the logarithms now add over the two lists of roots, with respective centers zero and $\eta$. The scalar signs multiply by additivity of charges. Hence the multiplier for $M,G$ is the product of the multipliers for $M,N$ and $M,V$, and refinement identifies the two sides of each formula over the Laurent series ring. Both sides are regular, so equality holds before inverting $\eta$. Reduction modulo $\eta$ gives precisely \eqref{eq:rc-block}.
\end{proof}

\subsection*{The leading map}

We now set $u=t$ and $v=0$. For nonzero $M,N$ let $a(M,N)$ be the least integer such that $t^{a(M,N)}\mathbf R_{M,N}(t,0)$ is regular at zero. This integer exists since both families are finite free over $\CC[t]$ and the map is an isomorphism for $t\ne0$. The integer $a(M,N)$ may be negative. Define the \emph{leading map}
\[ r_{M,N}=\left.t^{a(M,N)}\mathbf R_{M,N}(t,0)\right|_{t=0}\colon q^{2a(M,N)}MN\longrightarrow NM . \]
This morphism is nonzero by minimality. As a map $MN\to NM$ it has degree $2a(M,N)$. Common translation of both parameters preserves the construction, by \eqref{translate} and the difference formulas for the split coordinates. Hence translating the second factor instead of the first changes the leading map by at most a sign.

For $M=S_g,N=S_h$ the intertwiner sends the tensor product of the vacua to their tensor product in reverse order. Thus $a(M,N)\ge0$. In general the inverse identity gives
\[ a(M,N)+a(N,M)\ge0 . \]
Equality holds exactly when $r_{M,N}$ is an isomorphism. Indeed the composite of the two regularized maps is $\pm t^{a(M,N)+a(N,M)}\id$. A negative power is impossible. A positive power makes the composite vanish at $t=0$, which excludes invertibility of either leading map since the other is nonzero.

Call a simple $M$ \emph{real} if $MM$ is simple. In this case $r_{M,M}$ is a nonzero scalar multiple of the identity and $a(M,M)=0$. Indeed a nonzero homogeneous endomorphism of a finite-dimensional graded simple is invertible, so has degree zero. Schur's lemma then applies.

For any object $X$ of finite length, let $\operatorname{soc}(X)$ denote its \emph{socle}, the largest semisimple subobject, and $\operatorname{hd}(X)$ its \emph{head}, the largest semisimple quotient.

A \emph{homogeneous intertwiner} of degree $s$ from $X$ to $Y$ is a morphism $q^sX\to Y$ in $\Rep$. In particular it preserves charge.

\begin{thm}[Head, socle and intertwiners]\label{thm:rc-head}
Let $M,N$ be finite-dimensional simples with $M$ real. Both products have simple head and simple socle. More precisely,
\begin{align*}
 \im r_{M,N}&=\operatorname{soc}(NM)\simeq q^{2a(M,N)}\operatorname{hd}(MN),\\
 \im r_{N,M}&=\operatorname{soc}(MN)\simeq q^{2a(N,M)}\operatorname{hd}(NM).
\end{align*}
Every homogeneous intertwiner $MN\to NM$ is a scalar multiple of $r_{M,N}$, and likewise in the reverse direction. Every homogeneous endomorphism of either product is scalar.
\end{thm}
\begin{proof}
We first show how to cancel an outer factor in an inclusion of subobjects of a triple product. The argument uses the two extreme steps of the filtration in Theorem~\ref{main}. We suppress degree shifts and incorporate the signs for charge translations from Section~\ref{duality} into the tensor product coordinates.

\emph{Extreme charges.} For any object $U$ write $U[j]=\bigoplus_{|d|=j}U_d$. If $U$ is simple, let $\lambda_U,\mu_U$ be the least and greatest $j$ with $U[j]\ne0$. By Theorems~\ref{prop:current-simple} and~\ref{thm:rc-extrema}, $U^- = U[\lambda_U]$ and $U^+ = U[\mu_U]$ are lines. Choose generators $u_-,u_+$. Raising words on $u_-$ span $U$, and lowering words on $u_+$ span $U$ by applying the same assertion to $C_B(U)$ in Proposition~\ref{prop:rc-reverse}. Applying these facts to $U^\dagger$ shows that the lowering words mapping $U_d$ into $U^-$ separate the vectors of $U_d$, as do the raising words mapping $U_d$ into $U^+$. In particular the common kernels of the lowering and raising modes are $U^-$ and $U^+$, respectively.

For any objects $U,V$ filter $UV$ by the total charge of $U$, writing $\mathrm{Fil}_j(U,V)$ for the step with first total charge at most $j$. Then
\[ \operatorname{gr}_j(UV)=U[j]\otimes V . \]
Each $E_{i,k}$ raises the filtration by at most one and induces $E_{i,k}^U\otimes1$ from $\operatorname{gr}_j(UV)$ to $\operatorname{gr}_{j+1}(UV)$. Each $F_{i,k}$ preserves the filtration and induces $1\otimes F_{i,k}^V$ on the associated graded. Indeed these assertions hold in split coordinates by \eqref{coproduct}. The filtration and its graded pieces are bundles by Theorem~\ref{intersection} and Proposition~\ref{prop:rc-product}. The inclusions and induced maps therefore extend from separated parameters by regularity.

For simple $U$, write
\[ i_{U,V}:U^-\otimes V\longrightarrow UV,\qquad p_{U,V}:UV\longrightarrow U^+\otimes V \]
for inclusion of the first step and projection onto the last graded piece. Assume now that $U,V$ are both simple. The vector $i_{U,V}(u_-\otimes v_+)$ generates $UV$. Indeed, its images under lowering words span the first step. The raising operators then generate the entire associated graded space from this step.

For every nonzero subobject $T\subseteq UV$, $p_{U,V}(T)$ contains $u_+\otimes v_-$. To see this, give $T$ the induced filtration. Its associated graded is stable under raising in $U$ and lowering in $V$. In a nonzero vector of $\operatorname{gr}_j T$ choose a nonzero component of charge $d$ in the first factor. Since raising words from $d$ to the greatest charge span $U_d^*$ after identifying $U^+$ with $\CC$, some such word takes the component to a nonzero vector in $U^+\otimes V$. It annihilates all components with a different charge in the first factor, since only one charge of $U$ has total $\mu_U$. Lowering in $V$ now gives the required line.

\begin{samepage}
\emph{Two cuts of three factors.} Let $W$ also be simple. On $UVW$ write $G_j=\mathrm{Fil}_j(UV,W)$ and let $\pi_j:G_j\to (UV)[j]\otimes W$ be the graded projection. For $\alpha=\lambda_U+\mu_V$ and $\beta=\mu_U+\lambda_V$ we have
\begin{align*}
 \im i_{U,VW}&\subseteq G_\alpha,&
 \pi_\alpha i_{U,VW}&=(i_{U,V}\otimes1_W)(1_{U^-}\otimes p_{V,W}),\\
 p_{U,VW}(G_{\beta-1})&=0,&
 p_{U,VW}|_{G_\beta}&=(1_{U^+}\otimes i_{V,W})(p_{U,V}\otimes1_W)\pi_\beta .
\end{align*}
\end{samepage}
\noindent In the last formula $p_{U,V}$ sends $(UV)[\beta]$ into $U^+\otimes V^-$. To verify these identities, give the three objects independent parameters. At pairwise distinct parameters, refinement identifies the cuts with the filtrations on $U\otimes V\otimes W$ by the first total charge and by the sum of the first two total charges. This identification respects the diagonal signs for charge translations by multiplicativity of $\eps$ in both variables. If the first total charge is $\lambda_U$, their sum is at most $\alpha$, with equality precisely when the second is $\mu_V$. If the first is $\mu_U$, their sum is at least $\beta$, with equality precisely when the second is $\lambda_V$. This proves the formulas there. Both filtrations and the maps to their graded pieces are defined over the full parameter space by the associator construction in Proposition~\ref{prop:rc-product}. The inclusions follow by vanishing in the corresponding quotient bundles, and the identities of bundle maps remain valid when the parameters coincide. The split coordinates themselves need not have a limit, as the example with three frames in Section~\ref{sec:rc-examples} illustrates.

\emph{Cancellation.} For subobjects $X\subseteq UV$ and $Y\subseteq VW$ we deduce
\begin{align*}
 UY\subseteq XW,\quad Y\ne0&\quad\Longrightarrow\quad X=UV,\\
 XW\subseteq UY,\quad X\ne0&\quad\Longrightarrow\quad Y=VW .
\end{align*}
Indeed all inclusions obtained by tensoring are strict for the filtration at that cut, since their associated graded maps are injective. If $Y\ne0$, choose $y\in Y$ with $p_{V,W}(y)=v_+\otimes w_-$. Then $i_{U,VW}(u_-\otimes y)$ belongs to $UY$. If $UY\subseteq XW$, its projection under $\pi_\alpha$ belongs to $X[\alpha]\otimes W$ and equals $i_{U,V}(u_-\otimes v_+)\otimes w_-$. Thus $X$ contains a generator of $UV$.

If $X\ne0$, choose $x\in X[\beta]$ with $p_{U,V}(x)=u_+\otimes v_-$. Lift $x\otimes w_+$ to $G_\beta\cap XW$ under $\pi_\beta$. If $XW\subseteq UY$, applying $p_{U,VW}$ gives $u_+\otimes i_{V,W}(v_-\otimes w_+)\in U^+\otimes Y$. Hence $Y=VW$.

\emph{The leading maps.} Write $r=r_{M,N}$. For $0\ne T\subseteq NM$, naturality implies that $\mathbf R_{M,NM}(t,0)$ maps $M(t)T$ into $TM(t)$ for $t\ne0$. Multiply by $t^{a(M,N)}$ and use the first formula of \eqref{eq:rc-block}. Since $\mathbf R_{M,M}(t,0)$ is regular at zero, so is the resulting composite. The composite with the projection to the locally free quotient by $TM(t)$ vanishes for $t\ne0$, hence also at zero. Since $r_{M,M}$ is a nonzero scalar multiple of the identity, we obtain
\[ (r\otimes1_M)(MT)\subseteq TM . \]
By exactness $MT\subseteq r^{-1}(T)M$. Apply the first implication with $(U,V,W)=(M,N,M)$. We get $r^{-1}(T)=MN$, so every nonzero $T$ contains $\im r$. This proves the socle assertion.

For $K\subsetneq MN$ the same argument with $\mathbf R_{M,MN}$ gives
\[ M r(K)=(1_M\otimes r)(MK)\subseteq KM . \]
The first implication forces $r(K)=0$. Thus every proper subobject lies in $\ker r$, proving the head assertion with the stated degree shift.

For $r'=r_{N,M}$, use the second formula of \eqref{eq:rc-block}. For $0\ne T\subseteq MN$ and $K\subsetneq NM$ the corresponding inclusions are $TM\subseteq M(r')^{-1}(T)$ and $r'(K)M\subseteq MK$. The second implication gives $(r')^{-1}(T)=NM$ and $r'(K)=0$. Translating the other factor changes the leading map by at most a sign, so the shift is $2a(N,M)$.

\emph{Uniqueness.} Let $f:MN\to NM$ and $f':NM\to MN$ be homogeneous intertwiners, with shifts suppressed. Apply naturality to $f$ in the second argument of $\mathbf R_{M,-}(t,0)$ and to $f'$ in the first argument of $\mathbf R_{-,M}(0,t)$. By \eqref{eq:rc-block}, specialization as above gives
\begin{align*}
 (f\otimes1_M)(1_M\otimes r)&=(r\otimes1_M)(1_M\otimes f),\\
 (1_M\otimes f')(r'\otimes1_M)&=(1_M\otimes r')(f'\otimes1_M).
\end{align*}
The scalar from $r_{M,M}$ cancels in each identity. In the second identity translating the other factor also contributes the same sign on both sides.

Set $K=\ker r$ and $K'=\ker r'$. Restricting the two identities to $MK$ and $K'M$, respectively, gives
\[ M f(K)\subseteq KM,\qquad f'(K')M\subseteq MK' . \]
Since $K,K'$ are proper, the two implications proved above force $f(K)=f'(K')=0$. Each nonzero map thus factors through the simple head and has image the simple socle. Schur's lemma gives uniqueness up to scalar, since a finite-dimensional simple admits no nonzero period under grading shift.

Finally let $h$ be a homogeneous endomorphism of $MN$. Its action on the simple head is scalar, and is zero in nonzero degree. After subtracting the scalar multiple of the identity we have $rh=0$. Naturality now gives
\[ (h\otimes1_M)(1_M\otimes r)=(1_M\otimes r)(1_M\otimes h)=0 . \]
Thus $M\im r\subseteq(\ker h)M$, forcing $h=0$. For an endomorphism $h'$ of $NM$ acting trivially on its head, naturality of $\mathbf R_{-,M}(0,t)$ gives $(\im r')M\subseteq M\ker h'$, with the same conclusion.
\end{proof}

\begin{cor}\label{cor:rc-defect}
Let $M,N$ be finite-dimensional simples. If either product is simple, so is the other. If $M$ is real, the following conditions are equivalent.
\begin{enumerate}
\item $MN$ is simple.
\item $MN$ and $NM$ are isomorphic up to a grading shift.
\item The head and socle of $MN$ are isomorphic up to a grading shift.
\item $a(M,N)+a(N,M)=0$.
\end{enumerate}
\end{cor}
\begin{proof}
If either product is simple, both leading maps are isomorphisms up to shifts since $\dim MN=\dim NM$. This gives all the stated conditions by the inverse identity after Proposition~\ref{prop:rc-interchange}.

Assume $M$ is real. By Theorem~\ref{thm:rc-head}, every homogeneous isomorphism in (ii) is a scalar multiple of $r_{M,N}$, whose image is simple. In (iii) the composite from $MN$ through its head to its socle gives a nonzero homogeneous endomorphism of $MN$. It is scalar, so the socle is the whole product. Finally (iv) makes $r_{M,N}$ invertible, giving (ii).
\end{proof}

\subsection*{Fusion with a sink line}

For a sink $L(a)$, $a\in\N^n$, we can compute the leading map and its image explicitly. Let $S_h$ be finite dimensional. In charge $d$ define
\[ C_d(u)=\prod_{i,\ x\in X_i}(x+u)^{a_i}, \]
where $X_i$ are the centered roots of $S_h$. The expression is polynomial in $u$. Indeed $S_h$ is the image of the map in Theorem~\ref{prop:current-simple}, inside the product of a sink and a source. Let $\VV_i$ be the rank-$d_i$ tautological bundle on the moduli space for that source. The operator $H_{i,r}$ acts by multiplication by the $r$-th power sum of its Chern roots, so the factor of color $i$ is $C_{\VV_i^*}(u)^{a_i}$ in the notation of Section~\ref{geom}. Its coefficients are polynomials in the power sums and preserve the image.

\begin{prop}\label{prop:rc-sink}
The intertwiner $\mathbf R_{S_h,L(a)}(u,0)$ is regular at zero. Under the identifications of both charge-$d$ spaces with $(S_h)_d$ up to grading shifts, its leading map is $C_d(0)$. The image of the leading map is $S_{h+a}$, the simple head of $S_h L(a)$ and the simple socle of $L(a)S_h$. The following conditions are equivalent.
\begin{enumerate}
\item Either product is simple.
\item Both products are simple and isomorphic.
\item $a\cdot d=0$ for every $d\in\operatorname{supp} S_h$.
\end{enumerate}
\end{prop}
\begin{proof}
With a sink on either side there is only one possible charge distribution, so the split coordinates agree with the identifications in Lemma~\ref{lem:rc-single}. Formula \eqref{eq:rc-mult} therefore reduces to $C_d(u)$. Since $C_0(u)=1$, the specialization at $u=0$ is nonzero.

The line $L(a)$ is real, so Theorem~\ref{thm:rc-head} identifies this image with the simple head and socle in the indicated orders. It contains the vacuum in charge and degree zero, and all charges are nonnegative. Theorem~\ref{prop:current-simple} therefore identifies it with $S_{h+a}$.

By Corollary~\ref{cor:rc-defect} and simplicity of the image, either product is simple exactly when the leading map is invertible. On a nonzero charge space of $S_h$ the operator $C_d(0)$ is the identity if $a\cdot d=0$ and nilpotent otherwise, since in the latter case it has positive degree. This proves the equivalence.
\end{proof}

\begin{example}\label{ex:rc-nonrigid}
On the triangle $1\to2\to3\to1$ with four arrows at each step, take $M=L(e_1)$. This line is real and has neither dual by Corollary~\ref{cor:rc-examples}. Set $g=(-1,4,0)$ and $N=S_g$. It has a basis $\xi,\zeta$ in degree zero at charges $0,e_1$, with $E_{1,0}\xi=\zeta$, $F_{1,0}\zeta=\xi$ and all other modes and power sums zero. Indeed $g+Bd$ is $(-1,4,0)$ or $(-1,0,4)$. Thus $[F_{1,0},E_{1,0}]$ acts by $1$ on $\xi$ and by $-1$ on $\zeta$, as required by \eqref{mixed}. All other commutators in \eqref{mixed} vanish. Products of two raising modes or two lowering modes vanish, so the Hall relations hold. Either basis vector generates the representation, so it is simple.

In $MN$ only the lowering map survives, and $\zeta$ has degree $-1$. In $NM$ only the raising map survives, and $\zeta$ has degree $1$. Thus the two orders give the same pattern as in Section~\ref{sec:rc-examples}. By Proposition~\ref{prop:rc-sink}, $r_{N,M}$ identifies the vacuum lines. By Theorem~\ref{thm:rc-head}, $r_{M,N}$ maps the line of charge $e_1$ in $MN$ isomorphically onto the corresponding line in $NM$, increasing the degree by two. In particular $a(N,M)=0$ and $a(M,N)=1$.
\end{example}

\section{Representations and extensions in rank one}\label{sec:rc-rankone}

Consider the quiver with one vertex and no arrows. Write $\mathcal R(w)$ for the category at weight $w\in\ZZ$ and $k\in\ZZ$ for the charge. The modes of low index generate a finite-dimensional Clifford algebra that determines the dimensions of the simple objects. We separate its action from that of a positively graded algebra and use the latter to compute the dimensions of all graded extension groups between simples.

\subsection*{Separating the low modes}

We suppress the vertex index and change the sign of the lowering operators on even charges. Set
\[ e_a=E_a,\qquad f_a|_{M_k}=(-1)^{k-1}F_a|_{M_k},\qquad \ell=\max(0,-w),\qquad c=1+|w| . \]
The spherical Hall algebra in one color is the exterior algebra on the modes. Indeed, interchanging two indices reverses the sign of a product, and the products with strictly increasing indices give linearly independent alternants. Since the current series is $(-1)^kz^w$, the relations become
\begin{align*}
 e_a e_b+e_b e_a&=f_a f_b+f_b f_a=0,&
 f_a e_b+e_b f_a&=\delta_{a+b,\ell-1},\\
 [H_r,e_a]&=e_{a+r},&
 [H_r,f_a]&=-f_{a+r}.
\end{align*}
The indices $a,b$ are nonnegative, $r>0$, and the $H_r$ commute. We call the modes of indices less than $\ell$ the \emph{low modes}. The anticommutator gives a nondegenerate pairing between the spans of the low raising and lowering modes.

Let $A_c$ be the unital associative algebra on generators $x_a,y_a$ for $a\ge0$ and $t_r$ for $r>0$. All $x_a,y_a$ anticommute with one another and square to zero. The $t_r$ commute with one another and satisfy
\[ [t_r,x_a]=x_{a+r},\qquad [t_r,y_a]=-y_{a+r}. \]
We grade $A_c$ by charge and degree. The respective bidegrees of $x_a,y_a,t_r$ are $(1,c+2a)$, $(-1,c+2a)$ and $(0,2r)$.

\begin{thm}\label{thm:rc-rank-normal}
The category $\mathcal R(w)$ is equivalent, as an abelian category, to the category of finite-dimensional bigraded left $A_c$-modules with morphisms preserving both gradings. The equivalence sends $M$ to
\[ V=\bigcap_{0\le a<\ell}\ker f_a,\qquad x_a=e_{\ell+a}|_V,\quad y_a=f_{\ell+a}|_V,\quad t_r=(H_r-\mathcal Q_r)|_V , \]
where $\mathcal Q_r=0$ if $\ell=0$. For $\ell>0$ we set
\[ \mathcal Q_r=\sum_{\substack{a,b\ge0\\a+b=\ell+r-1}}e_a f_b . \]
Let $L$ have basis $u_a$ of bidegree $(1,2a+1-\ell)$ for $0\le a<\ell$. Then $M\simeq\bigwedge L\otimes V$ naturally as bigraded vector spaces.
\end{thm}
\begin{proof}
For $\ell=0$ the assertion follows from the relations. Assume $\ell>0$. In the action of the Clifford algebra of the low modes on $\bigwedge L$, $e_a$ acts by exterior multiplication by $u_a$ and $f_a$ by contraction with the dual basis vector $u_{\ell-1-a}^*$. These operators generate all matrix units. Indeed, $e_a f_{\ell-1-a}$ projects onto the span of wedges containing $u_a$. Products of these projections and their complements isolate any basis wedge, which the modes then carry to any other. Ordering the low modes bounds the dimension of their algebra by $2^{2\ell}$, so this is the full matrix algebra. Consequently the map
\[ u_{a_1}\wedge\cdots\wedge u_{a_j}\otimes v\longmapsto e_{a_1}\cdots e_{a_j}v \]
identifies $\bigwedge L\otimes V$ with $M$. The higher modes anticommute with all low modes. Thus they preserve $V$ and act on exterior degree $j$ by $(-1)^j$ times their action on $V$.

Each $\mathcal Q_r$ has degree $2r$ and charge zero. The Clifford relations give, with $\mathbf1_{a<\ell}$ the indicator of the stated inequality,
\[ [\mathcal Q_r,e_a]=\mathbf 1_{a<\ell}\,e_{a+r},\qquad [\mathcal Q_r,f_a]=-\mathbf 1_{a<\ell}\,f_{a+r}. \]
Hence $J_r=H_r-\mathcal Q_r$ commutes with the low modes and has the required commutators with the higher ones. To verify that the $J_r$ commute, fix $r,s>0$, let $N=\ell+r+s-1$ and write $Z_i=e_i f_{N-i}$. Then
\begin{align*}
 [H_r,\mathcal Q_s]&=\sum_{i=r}^{N}Z_i-\sum_{i=0}^{N-r}Z_i,\\
 [\mathcal Q_r,\mathcal Q_s]&=\sum_{i=r}^{r+\ell-1}Z_i-\sum_{i=s}^{s+\ell-1}Z_i
             =[H_r,\mathcal Q_s]-[H_s,\mathcal Q_r].
\end{align*}
Consequently $[J_r,J_s]=0$.

Conversely, start with a finite-dimensional bigraded $A_c$-module $V$. On $\bigwedge L\otimes V$ use the low and higher modes just described and set $H_r=1\otimes t_r+\mathcal Q_r$. The formulas for the commutators of $\mathcal Q_r$ give the required action of $H_r$ on both families of modes. The two identities above use only these commutators and the Clifford relations, so they give $[H_r,H_s]=[J_r,J_s]=0$. The description in terms of matrix units shows that the two constructions are inverse up to natural isomorphism. The common kernel defining $V$ is the image of the projection onto the empty wedge, which proves exactness.
\end{proof}

\subsection*{Simples and blocks}

Write $S_{w,k}$ for the object corresponding to the line of charge $k$ and degree zero with all $A_c$-generators acting by zero. The object $S_{w,k}$ has dimension $2^\ell$ and least charge $k$. We call an indecomposable direct summand of the abelian category a \emph{block}.

\begin{prop}\label{prop:rc-rank-blocks}
The simple objects of $\mathcal R(w)$ are precisely the $q^d S_{w,k}$, for $d,k\in\ZZ$, without repetitions. We have
\[
 \dim_{\CC}\operatorname{Ext}^1_{\mathcal R(w)}(S_{w,k},q^d S_{w,k'})=
 \begin{cases}
  1 & k'=k,\quad d\in 2\ZZ_{>0},\\
  1 & |k'-k|=1,\quad d=c,\\
  0 & \text{otherwise}.
 \end{cases}
\]
There are exactly two blocks at each weight. The block of $q^d S_{w,k}$ is determined by $(d-ck)\bmod 2$.
\end{prop}
\begin{proof}
All generators of $A_c$ have strictly positive degree. In a finite-dimensional simple module any homogeneous line of highest degree is therefore the entire module. In an extension of two such lines, each generator maps a homogeneous lift of the quotient line into the submodule and annihilates the submodule. All products of two generators vanish. The commutator relations therefore force $x_a=y_a=0$ for $a>0$ and impose no further conditions. The independent actions of $t_r,x_0,y_0$ give the stated dimensions. Changing a homogeneous lift does not alter these actions.

The generators preserve degree minus $c$ times charge modulo two. Thus every module splits functorially into its two parity submodules. Within either parity class the undirected graph of nonzero first extensions is connected. The extensions arising from $x_0$ and $t_1$ connect vertices whose bidegrees differ by $(1,c)$ and $(0,2)$, respectively. Thus neither summand admits a further block decomposition.
\end{proof}

\subsection*{Higher extensions}

Using the equivalence in Theorem~\ref{thm:rc-rank-normal}, we compute the dimensions of the higher extension groups. We record them in a generating series, with $u$ for homological degree, $v$ for the change in charge and $t$ for the grading shift.

\begin{thm}\label{thm:rc-rank-ext}
For each $w,k$ the series
\[ \sum_{\substack{n\ge0\\m,d\in\ZZ}}\dim_{\CC}\operatorname{Ext}^n_{\mathcal R(w)}(S_{w,k},q^d S_{w,k+m})\,u^n v^m t^d \]
equals
\begin{equation}\label{eq:rc-rank-ext}
 \sum_{a,b\ge0}(ut^c)^{a+b}v^{a-b}
 \frac{\displaystyle\prod_{j>\max(a,b)}(1+ut^{2j})}
      {\displaystyle\prod_{j=1}^{\min(a,b)}(1-t^{2j})}.
\end{equation}
In particular, only nonnegative grading shifts occur and every coefficient of $t^d$ is a Laurent polynomial in $v$ with polynomial coefficients in $u$.
\end{thm}
\begin{proof}
\emph{A free resolution.} By Theorem~\ref{thm:rc-rank-normal} and invariance under charge shifts of $A_c$-modules, it suffices to resolve the trivial module in bidegree $(0,0)$. Let $U$ be the span of the $x_a,y_a$ and $T$ the span of the $t_r$. Each $t_r$ acts on $U$ by its prescribed commutator, extended by derivations to the exterior and symmetric algebras of $U$. These derivations commute. Multiplication identifies $A_c$ as a vector space with $\bigwedge U\otimes\operatorname{Sym}T$. The relations show that ordered monomials span. To see their linear independence, represent $U$ on this space by left exterior multiplication and each $t_r$ by its derivation on the first factor plus multiplication on the second. Ordered monomials acting on $1\otimes1$ give a basis.

We adapt the graded Lie algebra resolution of May \cite[Theorem~5]{May} to the semidirect product of $T$ with the abelian ideal $U$. For the signs in this construction we give $t_r$ degree $2r$ and $x_a,y_a$ degree $2a+1$, independently of the internal grading. In characteristic zero we identify divided powers with symmetric powers by symmetrization. We give the differential and verify exactness in the present setting. Take the free left $A_c$-modules
\[ C_{j,p}=A_c\otimes\operatorname{Sym}^j U\otimes\bigwedge^p T \]
in homological degree $j+p$. Use the differential $d_U+(-1)^j d_T$. On the first two factors, with a hat denoting omission, set
\[ d_U(a\otimes z_1\cdots z_j)=\sum_i a z_i\otimes z_1\cdots\widehat z_i\cdots z_j,\qquad z_i\in U . \]
For $d_T$, remove the $i$-th factor $t_r$ of a wedge in $T$, with sign $(-1)^{i-1}$, and replace $a\otimes b$ in the first two factors by
\[ a t_r\otimes b-a\otimes(t_r\cdot b). \]
The two differentials square to zero by anticommutation in $U$ and commutation of the $T$-actions, respectively. They commute before insertion of $(-1)^j$, since moving $t_r$ past $z_i$ contributes exactly $t_r\cdot z_i$. Both preserve the bidegree.

Augment this complex by the trivial module. Filter by the number of generators in the coefficient from $A_c$ plus $j+p$. The associated graded algebra is $\bigwedge U\otimes\operatorname{Sym}T$ with the factors commuting, by the ordered basis. The derivation term in $d_T$ lowers the filtration index, so it vanishes on the associated graded complex. This gives the tensor product of the exterior and polynomial Koszul resolutions.

For the exterior resolution, write $R_i$ for right wedge multiplication by the $i$-th basis vector and $\iota_i$ for contraction from the right by its dual. Thus $R_i\iota_l+\iota_lR_i=\delta_{il}$. Write $m_i,\partial_i$ for multiplication and differentiation in the symmetric algebra. Since $d_U=\sum_i R_i\otimes\partial_i$, its anticommutator with $\sum_i\iota_i\otimes m_i$ is $\sum_i(R_i\iota_i\otimes1+1\otimes m_i\partial_i)$, the total exterior and symmetric degree. Thus, in total degree $D>0$, the operator $D^{-1}\sum_i\iota_i\otimes m_i$ is a contracting homotopy.

The polynomial resolution is the tensor product of the two-term resolutions for the individual variables. All calculations use finitely many variables at a time. The filtration is finite in each internal degree since all generators have positive degree. Exactness of the associated graded complex proves exactness of the augmented complex.

\emph{Passage to finite-dimensional modules.} The resolution has infinite-dimensional terms, whereas the Yoneda extensions we seek are represented by sequences of finite-dimensional modules. For a fixed $d$, truncate each module to the interval $[\min(0,d),\max(0,d)]$ by taking the submodule in degrees at least the lower bound and quotienting by the submodule in degrees above the upper bound. This exact operation fixes the two simple modules. The inclusion of the submodule and the projection onto its quotient connect each extension to its truncation by maps of extensions that fix both ends. Conversely, truncation preserves equivalence of extensions. Hence it suffices to compute Yoneda extensions in this interval.

In each homological degree the truncated resolution is finite dimensional, since all generators have positive internal degree and only finitely many occur below any fixed bound. Its terms are projective in the category of modules supported in this interval. Indeed, the truncation of a free summand generated in the interval represents evaluation in the bidegree of its generator. The other generators have degree above the interval, since their degrees are nonnegative, so their summands vanish. For $d<0$ no generator can map to degree $d$, proving the asserted vanishing.

\emph{The remaining Koszul complex.} We apply degree- and charge-preserving $\operatorname{Hom}$ into the trivial line of bidegree $(m,d)$. The terms involving right multiplication by $z_i$ or $t_r$ then vanish. The resulting complex is, up to signs, the dual in the indicated bidegree of the Koszul complex for the commuting actions of $T$ on $\operatorname{Sym}^j U$. Fix $a$ factors of type $x$ and $b$ of type $y$, so $j=a+b$. The charge is $a-b$ and the initial degree is $c(a+b)$. Write $\mathfrak S_a$ for the symmetric group on $a$ letters. Ignoring the initial degree, we identify this summand of $\operatorname{Sym}^j U$ with
\[ P_{a,b}=\CC[X_1,\ldots,X_a]^{\mathfrak S_a}\otimes\CC[Y_1,\ldots,Y_b]^{\mathfrak S_b} , \]
where each variable has degree two. We send the monomial $x_{i_1}\cdots x_{i_a}y_{l_1}\cdots y_{l_b}$ to the average of $X_1^{i_1}\cdots X_a^{i_a}Y_1^{l_1}\cdots Y_b^{l_b}$ over $\mathfrak S_a\times\mathfrak S_b$. Multiplication by the $r$-th power sum $p_r(X)$ increases one exponent $i_s$ by $r$ and sums over all $s$, counting repeated exponents separately. The same holds for $Y$. Thus $t_r$ acts by multiplication by $p_r(X)-p_r(Y)$.

Suppose $a\ge b$. The first $a$ differences, together with the first $b$ power sums in $Y$, are polynomial coordinates by Newton's identities. Every later difference belongs to the ideal of these first $a$ differences. Indeed, in the quotient the elementary symmetric functions of $X$ equal those of the list obtained by appending $a-b$ zeros to $Y$, so all power sums agree.

Subtracting homogeneous polynomial combinations of the first $a$ Koszul generators from the later ones therefore makes their differentials zero. This triangular change of basis is invertible and finite in each degree. The first $a$ differences form a regular sequence, leaving the polynomial ring on the first $b$ power sums in $Y$, together with one exterior generator of homological degree one and internal degree $2r$ for each $r>a$. Exchanging $X,Y$ handles $b>a$. Taking dimensions and including the original homological degree $a+b$ gives \eqref{eq:rc-rank-ext}.
\end{proof}

\subsection*{Representation type}

\begin{prop}\label{prop:rc-rank-wild}
Each block of $\mathcal R(w)$ is \emph{strictly wild}, in the sense that it admits a fully faithful exact functor from finite-dimensional modules over the free associative algebra on two generators.
\end{prop}
\begin{proof}
Let $V$ be a finite-dimensional space with endomorphisms $A_1,A_2$. Define an $A_c$-module concentrated at charge zero with one copy of $V$ in each of the degrees $0,2,4,6,8$. Set $x_a=y_a=0$. The only possibly nonzero components of $t_r$ go from degrees $0,2$ to degrees $4,6,8$, with $2r$ the difference in degrees. Take the maps from degree zero to all three degrees to be identities. From degree two take the three maps in order to be $\id_V,A_1,A_2$. All pairwise products of the $t_r$ vanish. The four identity maps force a morphism to act by a single linear map on the five copies, and the other two maps require precisely that it intertwine $A_1,A_2$. The construction is exact degree by degree. Shifting by one realizes the other block.
\end{proof}

\begin{cor}\label{cor:rc-wild}
For every nonempty quiver $Q$ there is a weight $g$ for which the full subcategory of representations of weight $g$ supported at charge zero is strictly wild. If $B$ is singular, the Serre subcategory generated by the shifts of the unit is strictly wild.
\end{cor}
\begin{proof}
In the preceding construction only $t_1,\ldots,t_4$ occur, and their pairwise products vanish. Take charge zero and weight $g$ with all entries at least four. Set all raising and lowering operators to zero and let $H_{j,r}=v_j t_r$ for a fixed nonzero vector $v\in\CC^n$. Every $C_i(u)$ of Proposition~\ref{prop:rc-cartans} has degree at most four. Thus these operators define a representation. Since some $v_j\ne0$, the morphisms between any two such representations are exactly the degree-preserving maps intertwining the $t_r$. For singular $B$ choose $0\ne v\in\ker B$. All $C_i(u)$ then equal one, so we may use $g=0$. Filtering by degree shows that all composition factors are shifts of the unit.
\end{proof}

\subsection*{Blocks and extensions in higher rank}

In rank one the parity decomposition of Section~\ref{sec:rc-homological} gives the blocks at each weight (Proposition~\ref{prop:rc-rank-blocks}). In higher rank, Proposition~\ref{prop:rc-window} reduces the computation of first extensions to a finite-dimensional algebra for each pair of simples. Theorem~\ref{thm:rc-extensions} gives the answer for lines. For general simples, \eqref{R} couples the power sums at different vertices, and strings of different colors can intersect.

\begin{question}\label{q:rc-blocks}
For a connected quiver with at least two vertices, which simples of the same weight and parity lie in the same block? Can one compute the graded extension groups between simples in each block together with their Yoneda products?
\end{question}

\section*{Notation}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}llr@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$P,B$ & Arrow multiplicities and signed arrow counts & \ref{sec:rc-def}\\
$g,d,s$ & Weight, charge and degree & \ref{sec:rc-def}\\
$\HH,\Rep$ & Spherical Hall algebra and current category & \ref{sec:rc-def}\\
$E_{i,k},F_{i,k},H_{i,r}$ & Raising operators, lowering operators and power sums & \ref{sec:rc-def}\\
$R_i(z),\omega$ & Mixed commutator series and degree shift in fusion & \ref{sec:rc-def}\\
$M^\dagger,MN$ & Graded transpose and ordered fusion & \ref{sec:rc-def}\\
$X_W(d)$ & Moduli space of representations generated by the frames & \ref{geom}\\
$\mathcal M_W,V_W$ & Flag image in equivariant cohomology and its specialization & \ref{geom}\\
$P_b,L(a)$ & Source representation and sink line & \ref{one}\\
$s_{U,V},\mathrm{Fil}_p$ & Normalized restriction and prefix filtration & \ref{cut}\\
$D_c$ & Invertible line translating charge by $c$ & \ref{duality}\\
$\mathcal Y_g,\mathcal P$ & Current algebra with charge idempotents and power-sum algebra & \ref{sec:rc-algebra}\\
$\Delta_g(c)$ & Verma module of vacuum charge $c$ & \ref{sec:rc-algebra}\\
$S_g,c_{B,g}(d)$ & Simple with vacuum at charge zero and graded dimension at $d$ & \ref{sec:current-simples}\\
$\gamma_i(d),G_g(d)$ & Exponent $g_i+(Bd)_i$ and Gram matrix on raising words & \ref{sec:rc-finite}\\
$C_B$ & Equivalence reversing the arrows and negating charges & \ref{sec:rc-reversal}\\
$\mathcal F_B,p(g)$ & Weights of finite-dimensional simples and greatest charge & \ref{sec:rc-characters}\\
$\eta_g(d),A(g;\Sigma)$ & Parity correction and algebra for a finite set of bidegrees & \ref{sec:rc-homological}\\
$T(g,d),\mathcal P_\lambda$ & Line and algebra for representations of charge $d$ & \ref{sec:rc-homological}\\
$Q_b$ & Right dual of $L(b)$ when it exists & \ref{sec:current-duals}\\
$\mathbf R_{M,N},a(M,N),r_{M,N}$ & Intertwiner, pole order and leading map & \ref{sec:rc-r}\\
$\mathcal R(w),S_{w,k}$ & Rank-one category at weight $w$ and simple of least charge $k$ & \ref{sec:rc-rankone}\\
$A_c$ & Bigraded algebra for the one-vertex category & \ref{sec:rc-rankone}\\
\bottomrule
\end{tabular}
\end{center}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.3 Astra to explore proof arguments, draft the paper, and revise the exposition. 
The author takes full responsibility for the mathematical content.

\end{document}